\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm,headheight=14pt]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks,bookmarksnumbered,hypertexnames=false,pdfencoding=auto]{hyperref}
\hypersetup{
  pdftitle={Critical percolation on tori in dimensions d > 6 and the multiplicative coalescent scaling limit},
  pdfauthor={Yiheng Fang},
  pdfsubject={Nearest-neighbor bond percolation in dimensions d > 6},
  pdfkeywords={triangle condition, critical window, multiplicative coalescent, finite-size scaling}
}
\numberwithin{equation}{section}
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}
\theoremstyle{plain}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\allowdisplaybreaks[2]
\title{Critical percolation on tori in dimensions \(d>6\)\\
and the multiplicative coalescent scaling limit}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
For nearest-neighbor bond percolation on \(\mathbb Z^d\), \(d>6\), we prove that the critical triangle is finite if and only if the critical two-point function satisfies \(\tau_c(x)=O((1+|x|)^{2-d})\).
The main step is a variance estimate for spatial averages in a size-biased cluster.
Under the triangle condition, consider the torus of side \(n\) and volume \(V=n^d\), and put \(S=V^{1/3}\).
At \(p=p_c(1+\theta/S)\) the ranked component sizes divided by \(S^2\) converge to a rescaled multiplicative coalescent in the Skorokhod \(J_1\) topology on compact intervals of \(\theta\).
Let \(D_n(w,\theta)\) be the number of connected ordered pairs at displacement \(w\), divided by \(S\).
Among prescribed displacements tending to infinity, \(D_n(w,\cdot)-S^2\tau_c(w)\) tracks the squared norm of the mass vector in expected uniform distance exactly when \(S(1+|w|)^{4-d}\to0\).
Subtracting the additional term \(p_c\theta S\,\partial_p^-\tau_{p_c}(w)\) yields convergence of the increments for every growing displacement.
For subcritical lattice susceptibility \(s\) with \(n^2=o(s)\) and \(s=o(S)\), the normalized weighted errors in the product approximation for contacts vanish in mean and in probability precisely when \(V L_d(n)=o(s^4)\), where \(L_7(n)=n\), \(L_8(n)=\log n\) and \(L_d(n)=1\) for \(d\ge9\).
The torus results apply unconditionally for \(d\ge11\).
\end{abstract}



\clearpage
\tableofcontents
\clearpage

\section{Introduction and results}\label{sec:intro}

How much of the fluctuation in critical cluster sizes can one observe at a single spatial displacement?
On a torus of volume \(V\), every configuration with components \(A\) satisfies
\[
   \frac1V\sum_w\sum_u \mathbf 1_{\{u\leftrightarrow u+w\}}
      =\frac1V\sum_A |A|^2 .
\]
The right side fluctuates on the scale \(V^{1/3}\) in the high-dimensional critical window.
We show that the same random process appears in the inner sum at any prescribed displacement beyond a sharp distance scale, once one subtracts the contribution of the infinite lattice.
At shorter growing distances a second lattice term, linear in the window parameter, recovers the increments of that process.

The link between these spatial observations and the mass process is the evolution of contacts.
Each bond joining two distinct components is a possible merger.
The number of such bonds determines the merger rate, while the number of pairs between the same components at a given displacement determines the jump of the spatial count.
We compare both quantities to products of masses and identify the subcritical scale down to which these comparisons hold.
Our only critical input on the lattice is finiteness of the triangle diagram.
In particular, we impose no smallness condition on its excess over one.

\subsection{The lattice hypothesis}

Fix an integer \(d>6\). On \(\mathbb{Z}^d\) and on \(\mathbb{T}_{n,d}=(\mathbb{Z}/n\mathbb{Z})^d\), \(n\ge3\), join sites differing by a signed coordinate unit vector by an undirected bond.
Each bond is open independently with probability \(p\). Write \(C(x)\) for the open component of \(x\) and \(x\leftrightarrow y\) for open connectivity.
On the lattice let
\[
   p_c=\inf\{p:P_p(|C(0)|=\infty)>0\},\qquad
   \tau_p(x)=P_p(0\leftrightarrow x),\qquad \tau_c=\tau_{p_c}.
\]
Write \(s=\chi(p)=\sum_x\tau_p(x)\) for the lattice susceptibility when \(p<p_c\). We use counting measure in discrete convolutions and Euclidean length unless otherwise indicated.
A bond cylinder is a bounded function of finitely many bond states. A subscript on such a function denotes translation of its support and arguments.
The critical triangle condition is
\begin{equation*}\tag{T}\label{eq:T}
   T_c(0)<\infty,\qquad T_c=\tau_c^{*3}.
\end{equation*}

\begin{theorem}[Triangle condition and spatial decay]\label{th:lattice}
For nearest-neighbor percolation as above, \eqref{eq:T} is equivalent to
\begin{equation*}\tag{A}\label{eq:A}
   \tau_c(x)\le C(1+|x|)^{2-d}\quad\text{for all }x\in\mathbb{Z}^d.
\end{equation*}
Under either condition there exist \(D_*,b>0\) such that, as \(p\uparrow p_c\),
\begin{equation}\label{eq:diffusivity}
   s^{-2}\sum_x |x|^2\tau_p(x)=D_*+O(s^{-b}).
\end{equation}
Put \(a=D_* /(2d)\) and \(c_d=\Gamma_{\mathrm{Eu}}(d/2-1)/(4\pi^{d/2}a)\), with \(\Gamma_{\mathrm{Eu}}\) Euler's gamma function.
Then \(\tau_c(x)\sim c_d|x|^{2-d}\). For fixed bounded bond cylinders \(f,g\) and their translates,
\[
   E_{p_c}[f_0 g_x\mid 0\leftrightarrow x]\longrightarrow \pi(f)\pi(g)
   \qquad (|x|\to\infty),
\]
where \(\pi(f)=\lim_{p\uparrow p_c}s^{-1} E_p[|C(0)|f_0]\).
\end{theorem}

The direction from~\eqref{eq:A} to~\eqref{eq:T} follows by convolution.
For the converse, the difficulty is to recover the scale of a long connection from a hypothesis that gives no rate of decay for the tail of the triangle sum.
We obtain that scale by following a uniformly chosen vertex of a size-biased cluster as the susceptibility increases.
The spatial and marked local limits~\eqref{eq:local-limit} and~\eqref{eq:endpoints} hold uniformly up to criticality.

\subsection{The component process}

Put \(V=n^d\) and \(S=V^{1/3}\). The mass of a torus component \(A\) is \(X_A=|A|/S^2\). Let \(\mathbf{X}(p)\) be the decreasing list of masses padded with zeros. We equip the cone \(\ell^2_\downarrow\) of nonnegative nonincreasing square-summable sequences with the \(\ell^2\) metric.
Give the bonds independent uniform labels on \([0,1]\) and open each bond when its label is at most \(p\). For \(\theta\in\mathbb{R}\) write
\[
   p_\theta=p_c(1+\theta/S),\qquad \mathbf{X}_n(\theta)=\mathbf{X}(p_\theta).
\]
Throughout the statements, \(I=[\theta_-,\theta_+]\) is any fixed nondegenerate compact interval.
The probabilities in this window belong to \((0,1)\) for all sufficiently large \(n\).

For standard Brownian motion \(B\) from zero, let \(\Gamma(\lambda)\) rank the lengths of the excursions above the past minimum of \(B(v)+\lambda v-v^2/2\), \(v\ge0\). For distinct components write \(P_{AB}=X_AX_B\), let \(N_{AB}\) count undirected bonds joining them, and put \(H_{AB}(w)=|\{u\in A:u+w\in B\}|\). All sums over \(A\ne B\) are ordered.

\begin{theorem}[Masses and merger rates]\label{th:masses}
Assume~\eqref{eq:T}. The limits
\[
   C_\chi=\lim_{p\uparrow p_c}(p_c-p)s,\qquad
   \rho=\lim_{p\uparrow p_c}s^{-3}E_p|C(0)|^2
\]
exist in \((0,\infty)\). For each fixed \(\theta\),
\begin{equation*}\tag{M}\label{eq:M}
   \mathbf{X}_n(\theta)\xrightarrow{\mathrm{law}}
   \rho^{-1/3}\Gamma\!\left(\rho^{-2/3}p_c\theta/C_\chi\right)
   \quad\text{in }\ell^2_\downarrow .
\end{equation*}
In the label coupling,
\begin{equation*}\tag{P}\label{eq:P}
   \mathbf{X}_n\Longrightarrow\mathcal{X}
   \quad\text{in }D(I,\ell^2_\downarrow)\text{ with the Skorokhod }J_1\text{ topology}.
\end{equation*}
The limit is the Markov multiplicative coalescent with marginals~\eqref{eq:M} and pair rates \((p_c/C_\chi)xy\) per unit \(\theta\) for masses \(x,y\).

With \(\kappa=(1-p_c)/C_\chi\), for each \(D>0\),
\begin{equation*}\tag{C}\label{eq:C}
   E\sup_{|p-p_c|\le D/S}
    \sum_{A\ne B} P_{AB}\left|N_{AB}/S-\kappa P_{AB}\right|\longrightarrow0.
\end{equation*}
There is a coupling of the torus partition with a partition starting from the same blocks at \(\theta_-\) and merging at product rates in the clock~\eqref{eq:clock-window}.
For their first connection times \(T_{uv},T'_{uv}\) on \(I\),
\begin{equation*}\tag{P1}\label{eq:P1}
   S^{-4}\sum_{u,v}\mathbf{1}_{\{T_{uv}\ne T'_{uv}\}}\xrightarrow{P}0.
\end{equation*}
Both times are taken in the same clock, with its initial value for pairs already connected and \(+\infty\) for pairs still separate at the end.
\end{theorem}

The Brownian representation specifies one marginal at a time.
We construct the transitions of the limiting process in Section~\ref{sec:trajectories-2}.
The coupling in~\eqref{eq:P1} compares the histories of labelled vertices, including pairs whose components merge before the end of the observation interval.
The estimate~\eqref{eq:C} also holds with the smaller weights \((1\wedge X_A)(1\wedge X_B)\).
Section~\ref{sec:propagation-2} gives the corresponding estimates for a single bond direction and for a prescribed displacement tending to infinity.

\subsection{The random plateau}

Use a shortest lift for each torus displacement \(w\). Set
\[
   D_n(w,\theta)=\frac{1}{S}\sum_{u\in\mathbb{T}_{n,d}}
               \mathbf{1}_{\{u\leftrightarrow u+w\text{ at }p_\theta\}},\qquad
   Q_n(\theta)=\|\mathbf{X}_n(\theta)\|_2^2,\qquad
   F(\theta)=E\|\mathcal{X}(\theta)\|_2^2 .
\]
Thus \(V^{-1}\sum_w D_n(w,\theta)=Q_n(\theta)\) identically. We write \(\tau_{\mathbb{T},p}(w)=P_{\mathbb{T},p}(0\leftrightarrow w)\).

\begin{theorem}[The plateau throughout the window]\label{th:plateau}
Assume~\eqref{eq:T}. For a deterministic sequence \(|w|=|w_n|\to\infty\),
\begin{equation*}\tag{W}\label{eq:W}
   E\sup_{\theta\in I}\left|D_n(w,\theta)-S^2\tau_c(w)-Q_n(\theta)\right|\longrightarrow0
\end{equation*}
if and only if \(S(1+|w|)^{4-d}\to0\). For arbitrary displacements,
\[
   \sup_{w\in\mathbb{T}_{n,d}}
   \frac{E\sup_{\theta\in I}|D_n(w,\theta)-S^2\tau_c(w)-Q_n(\theta)|}
   {1+S^2\tau_c(w)}\longrightarrow0 .
\]
Consequently, uniformly in \(w\) and \(\theta\in I\),
\begin{equation*}\tag{W1}\label{eq:W1}
   \tau_{\mathbb{T},p_\theta}(w)=\tau_c(w)+S^{-2}F(\theta)
                   +o\big(\tau_c(w)+S^{-2}\big).
\end{equation*}
The error is \(o(S^{-2})\) when \(S(1+|w|)^{4-d}\to0\). The derivatives of \(E Q_n\) converge uniformly on \(I\) to the continuous function
\begin{equation*}\tag{W2}\label{eq:W2}
   F'(\theta)=\frac{p_c}{C_\chi}\,E\left[\|\mathcal{X}(\theta)\|_2^4
                                     -\sum_i\mathcal{X}_i(\theta)^4\right].
\end{equation*}
Under the same displacement condition, the derivatives of \(E D_n(w,\cdot)\) have this limit as well.

If \(|w|/S^{2/(d-2)}\to r\in(0,\infty]\), then \((\mathbf{X}_n,D_n(w,\cdot))\) converges jointly in \(J_1\) to
\[
   \left(\mathcal{X},\ c_d r^{2-d}+\|\mathcal{X}\|_2^2\right),
   \qquad \infty^{2-d}=0 .
\]
Any fixed finite number of such displacements can be included with the same limiting mass path.
\end{theorem}

The scale \(S^{2/(d-2)}\) comes from balancing the critical lattice two-point function against \(S^{-2}\). The smaller scale \(S^{1/(d-4)}\) in~\eqref{eq:W} comes from the derivative of the lattice two-point function.
At this scale its change over the window is comparable to the plateau itself.

\begin{theorem}[First lattice correction]\label{th:correction}
Assume~\eqref{eq:T}. The left derivative \(L_c(w)=\lim_{p\uparrow p_c}\partial_p\tau_p(w)\) exists at every site and satisfies
\begin{equation*}\tag{L}\label{eq:L}
   L_c(w)\sim \frac{\Gamma_{\mathrm{Eu}}(d/2-2)}
                      {16\pi^{d/2}a^2 C_\chi}|w|^{4-d}
   \qquad (|w|\to\infty).
\end{equation*}
Put
\[
   Z_n(w,\theta)=D_n(w,\theta)-S^2\tau_c(w)-p_c\theta S L_c(w)-Q_n(\theta).
\]
For every deterministic \(|w|\to\infty\),
\begin{equation*}\tag{W3}\label{eq:W3}
   \sup_{\theta\in I}\left(|E Z_n(w,\theta)|
                   +\left|\frac{d}{d\theta}E Z_n(w,\theta)\right|\right)\to0,
\end{equation*}
\begin{equation*}\tag{W4}\label{eq:W4}
   \sup_{\theta\in I} E\left|
   \sum_{A\ne B}\frac{N_{AB}}S
            \left|\frac{H_{AB}(w)}S-P_{AB}\right|
                  -(1-p_\theta) S L_c(w)\right|\to0.
\end{equation*}
The latter conclusion holds also with \(E\sup_{\theta\in I}\) as in~\eqref{eq:W4plus}. With \(r=1+|w|\) define
\[
   b_d(w)=\begin{cases}
   r^{-4},& d=7,\\
   r^{-6}\log(2r),& d=8,\\
   r^{2-d},& d\ge9 .
   \end{cases}
\]
If \(S b_d(w)\to0\), then
\begin{equation*}\tag{W5}\label{eq:W5}
   E\sup_{\theta\in I}|Z_n(w,\theta)|\to0.
\end{equation*}
For every deterministic sequence with \(|w|\to\infty\), without a restriction on \(S b_d(w)\),
\begin{equation*}\tag{W6}\label{eq:W6}
   E\sup_{\theta,\theta'\in I}
          |Z_n(w,\theta)-Z_n(w,\theta')|\longrightarrow0.
\end{equation*}
\end{theorem}

In particular, for any deterministic \(t_0\in I\), the process
\[
 \big(\mathbf{X}_n(t),\ D_n(w,t)-D_n(w,t_0)-p_c(t-t_0)S L_c(w)\big)_{t\in I}
\]
converges jointly in \(J_1\) to
\(\big(\mathcal{X}(t),\|\mathcal{X}(t)\|_2^2-\|\mathcal{X}(t_0)\|_2^2\big)_{t\in I}\). The coefficient in~\eqref{eq:W3}--\eqref{eq:W6} is the exact derivative.
Its equivalent in~\eqref{eq:L} can be substituted when \(S r^{4-d}\) stays bounded.
For slower growth, the relative error in that equivalent is multiplied by a diverging factor.

\subsection{Contacts at a subcritical entrance}

The estimate~\eqref{eq:C} describes every fixed scaling window.
To go farther below criticality, take a deterministic \(p=p(n)<p_c\) with \(n^2=o(s)\) and \(s=o(S)\). The characteristic lattice length then exceeds the side of the torus, while the susceptibility is still below the window scale.
Set
\[
   L_d(n)=\begin{cases}
   n,&d=7,\\
   \log n,&d=8,\\
   1,&d\ge9 .
   \end{cases}
\]

\begin{theorem}[Sharp entrance criterion]\label{th:entrance}
Assume~\eqref{eq:T} and the preceding hypotheses on \(s=\chi(p)\). For each choice
\[
   (Z_{AB},c)\in\left\{
   \left(\frac{N_{AB}}{S},\kappa\right),\,
   \left(\frac{H_{AB}(e)}{S},\frac{\kappa}{2d}\right),\,
   \left(\frac{H_{AB}(w_n)}{S},1\right)\right\},
\]
where \(e\) is any fixed signed coordinate unit and \(|w_n|\to\infty\), the three conditions below are equivalent.
\begin{equation*}\tag{E}\label{eq:E}
   \begin{aligned}
   &V L_d(n)=o(s^4),\\
   &E\sum_{A\ne B} P_{AB}|Z_{AB}-cP_{AB}|=o((s/S)^2),\\
   &E\sum_{A\ne B} P_{AB}|Z_{AB}-cP_{AB}|^2=o((s/S)^6).
   \end{aligned}
\end{equation*}
Each of the two error estimates is also equivalent to its version in probability, with the expectation removed and the little-oh interpreted in probability.
\end{theorem}

For \(d=7\) the condition already follows from \(n^2=o(s)\). For \(d=8\) and \(s=n^2(\log n)^\alpha\), \(\alpha>0\), the threshold is \(\alpha>1/4\). Pairs of contacts at a succession of distances contribute the logarithm.
We show that this effect survives taking the first absolute moment.
Proposition~\ref{prop:persistence} also gives, with probability bounded away from zero, a lower bound of order \(\sqrt{L_d(n)/S}\) on the first weighted absolute error simultaneously throughout a fixed window.

\subsection{Scope and related work}

Fitzner and van der Hofstad \cite[Corollary~1.3 and Theorem~1.4 of the extended version]{FvH} establish the triangle condition and sharp spatial asymptotics for nearest neighbors in \(d\ge11\).
The results above thus apply unconditionally in every such dimension.
In \(7\le d\le10\) we retain hypothesis~\eqref{eq:T}.
Graham \cite[Theorem~1]{Graham} reports a proof in dimension ten in a recent unreviewed preprint. The arguments here are independent of the numerical estimates in that work.

\medskip\noindent\textbf{Lattice estimates.}\enspace Blanc-Renaudie \cite[Theorems~1.1 and 1.5--1.7]{BR} gives a finite initialization criterion for sharp critical asymptotics, together with quantitative susceptibility, gyration radius and local limit results.
Once~\eqref{eq:A} holds with a fixed constant, monotonicity supplies his initialization at arbitrarily large finite susceptibility.
Our main lattice step is the implication from~\eqref{eq:T} to~\eqref{eq:A}.
We derive the local limit directly to keep track of the distribution of marks and the constants in the torus comparison.

The critical specialization of~\eqref{eq:endpoints} is the two-blob estimate of Blanc-Renaudie and Hutchcroft \cite[condition (B) and Theorem~1.11]{BH}.
As observed by Gu, Hutchcroft and Li \cite[Remark~2.6]{GHL}, sharp two-point asymptotics imply this critical property by results of Chatterjee, Chinmay, Hanson and Sosoe \cite{CCHS}.
For every fixed \(0<p_*<p_c\), our estimate is uniform over \(p_*\le p\le p_c\) with additive error \(o(|x|^{2-d})\). Blanc-Renaudie and Hutchcroft \cite[Theorem~1.15]{BH} obtain~\eqref{eq:L} under sharp spatial asymptotics and the critical two-blob property.
We verify both inputs and also give a direct proof identifying their pivotal coefficient as \(p_c/C_\chi\).

\medskip\noindent\textbf{Torus limits.}\enspace The location of the scaling window is the subject of Open Problem~13.5 in Heydenreich and van der Hofstad \cite{HvH}.
For sufficiently high nearest-neighbor dimensions, Blanc-Renaudie and Nachmias \cite[Theorems~1.1 and 1.5, Remark~1.2]{BN} already prove~\eqref{eq:M}.
Their constants are \(C_1=C_\chi\) and \(C_2=\rho\), so their shift is \(C_\chi\rho^{2/3}\lambda/S\) and their mass multiplier is \(\rho^{1/3}\). Their Theorem~2.1, equation~(2.4), gives the susceptibility profile in that regime at an auxiliary parameter \(p_c+C_\chi\rho^{2/3}\lambda/S+o(S^{-1})\).
The auxiliary parameters at \(\lambda-\epsilon\) and \(\lambda+\epsilon\) bracket \(p_c+C_\chi\rho^{2/3}\lambda/S\) eventually for each \(\epsilon>0\). Monotonicity and continuity of the profile then give the same limit at this last parameter.
We explain in Section~\ref{sec:propagation-3} how their contact bounds imply~\eqref{eq:C} in their range.
Together with the one-time limit and the window moment estimates, this also gives~\eqref{eq:P} by our coupling argument.

Hutchcroft, Michta and Slade \cite{HMS} proved near-critical bounds and identified the order of the torus plateau.
Formula~\eqref{eq:W1} gives the nearest-neighbor percolation case under~\eqref{eq:T} of the two-point prediction in Liu, Park and Slade \cite[Conjecture~4, (42) in the preprint version]{LPS}.
In their notation, taking \(p\) as the parameter, the window and susceptibility multipliers are \(C_\chi\rho^{2/3}\) and \(\rho^{-2/3}\), respectively.
Indeed, for \(f(\lambda)=E\|\Gamma(\lambda)\|_2^2\),
\[
   F(\theta)=\rho^{-2/3} f(\rho^{-2/3}p_c\theta/C_\chi),
   \qquad E Q_n(\theta)=\chi_{\mathbb{T}}(p_\theta)/S .
\]
The second identity, together with the convergence of \(E Q_n\), gives their susceptibility assertion \cite[(41) in the preprint version]{LPS}.
Finiteness and continuity follow from~\eqref{eq:78a} and Section~\ref{sec:counts-4}.
Positivity follows because a Brownian path with this drift almost surely has a positive excursion, for instance by absolute continuity with respect to Brownian motion on a bounded interval.
The random plateau in~\eqref{eq:W} and the shorter-distance correction in~\eqref{eq:W6} concern a single coupled realization.

\subsection{Proof strategy}

\noindent\textbf{From the triangle to a length scale.}\enspace
Write \(h_s=\widehat{\tau_p}/s\) and \(G=\tau_p^{*4}(0)\).
An opening that merges two components contributes a negative squared difference of their local averages to the evolution of a centered second moment.
To bound this difference from below we compare the two components with independent size-biased clusters. The cost of the comparison depends on \(G/s\).
In Sections~\ref{sec:preliminaries}--\ref{sec:gap} we show that \(G/s\to0\) and obtain the correlation gap~\eqref{eq:gap}.
The gap and a comparison across susceptibilities give
\[
   \partial_{\log s}h_s=h_s^2-h_s+o(1)
\]
uniformly in frequency. We first use this equation backwards, doubling the frequency between successive time intervals.
It confines each positive level set of \(h_s\) to a ball of radius \(O(s^{-a})\) for every \(0<a<1/2\).
Since \(d>6\), we can take \(ad>3\). A differential inequality for the Fourier moments then gives \(G/s=O(s^{-b})\) for some \(b>0\).
Only at this point do we use the quantitative part of Proposition~\ref{prop:factorization}.
It fixes the spatial scale at \(\sqrt{s}\), allowing the real-space integration in Section~\ref{sec:pointwise}.
Appendix~\ref{sec:chains} extends the merger identity to chains of distinct clusters.

\medskip\noindent\textbf{From marked vertices to merger rates.}\enspace
Sections~\ref{sec:amplitudes}--\ref{sec:marks} identify the amplitudes and the laws near two marked vertices.
A third mark supplies a factor of the component size.
After projection onto the torus, the displacement of the first two marks is nearly uniform even in the square norm of the density.
This gives an upper bound on a contact second moment. Its leading term cancels against a mixed moment in Section~\ref{sec:contacts}.
Conditioning on just two entrance components then propagates the error bound up to their merger.
Lemma~\ref{lem:switch} compares the two partition processes by changing one merger at a time and using the same future product clocks.
Sections~\ref{sec:entrance-law} and~\ref{sec:trajectories} identify the entrance law and pass to paths.

\medskip\noindent\textbf{Jumps and the lattice correction.}\enspace
A merger of \(A,B\) increases \(D_n\) by \((H_{AB}(w)+H_{BA}(w))/S\) and \(Q_n\) by \(2P_{AB}\).
The rate of the merger is proportional to \(N_{AB}/S\).
Consequently the error in comparing these jumps involves two contacts in the same pair of components.
In Section~\ref{sec:correction} we separate the pairs of contacts that are close to one another.
Their contribution has an asymptotically constant rate over the window.
Two subcritical observations determine its mean, and a separate variance estimate shows that the rate concentrates even when the initial count need not concentrate.

\medskip\noindent\textbf{The entrance threshold.}\enspace
The upper bound in Section~\ref{sec:propagation-5} depends on the sum of squares of a two-fold convolution.
In dimension eight the spatial bound on this convolution is of order \(r^{-4}\), so every dyadic annulus can contribute a constant to the sum.
Section~\ref{sec:lower-bound} shows that contributions on this scale persist on distinct clusters.
We transfer the resulting excess of contacts to the required density by changing measure only on the bonds exposed in two cluster explorations.
This gives a lower bound in probability for the first absolute error itself.

\section{Susceptibility, cluster tails and the marked law}\label{sec:preliminaries}

Except in Corollary~\ref{cor:integral}, we assume~\eqref{eq:T} throughout the proofs.
Until Section~\ref{sec:projection} probabilities and convolutions are on the lattice unless explicitly specified.
A path of length zero is allowed at every undeleted vertex.
Deleting a set \(F\) means taking its induced complement.
Write \(C_F(x)\) for the resulting cluster, empty when \(x\in F\), and \(\tau^F(x,y)\) for its connectivity.
Constants \(c,C\) can change from line to line.
Estimates near \(p_c\) are uniform unless otherwise indicated.

We use the van den Berg--Kesten inequality (BK) \cite{BK} for increasing events specified by open witnesses.
The probability of pairwise edge-disjoint witnesses is at most the product of the event probabilities.
This applies to any finite number of events by iteration and to infinite graphs by exhaustion of finite witnesses.
Unequal parameters are allowed.
We also use Harris's inequality \cite{Harris} for positive association.
Forcing \(m\) specified bonds open changes the law by a density bounded by \(p^{-m}\). Revealing a finite cluster and its incident edges leaves independent bonds off its vertices, as is seen by conditioning on each possible cluster and closed boundary.

Counting simple paths shows \(p_c>0\), and~\eqref{eq:T} implies \(p_c<1\). We recall the finite-set argument for sharpness of Duminil-Copin and Tassion \cite{DCT}.

For a finite \(S\ni0\), put
\[
   \Phi_p(S)=p\sum_{x\in S,\ y\notin S,\ |x-y|=1}
                  \mathbb{P}_p(0\leftrightarrow x\text{ inside }S).
\]
If \(\Phi_p(S)<1\), splitting at first exit and using BK gives exponential decay of the probability of reaching distance \(r\). In fact with \(L=1+\max_{x\in S}|x|\) it is at most \(\Phi_p(S)\) times the probability of reaching \(r-L\) for \(r>L\). The bound persists locally by continuity.

Conversely, if all these \(\Phi_p(S)\ge1\) at some \(0<p<1\), the same holds for all \(q\ge p\). In a finite cube with boundary vertices as target, let \(F(q)\) be the probability of reaching the boundary from zero.
On failure expose the boundary clusters, leaving \(S\) of vertices disconnected from the boundary.
Conditional on the realized set \(S\) containing zero, the edges inside that set are fresh.
Closed pivotal edges are precisely exits from \(S\) whose inside endpoints connect to zero inside.
Differentiating the finite product (each pivotal contributes one, or a closed pivotal contributes \(1/(1-q)\) in expectation) gives \(F'(q)\ge (1-F(q))/(q(1-q))\). In particular \(F(q)\ge1-e^{-(q-p)}\) for \(p<q<1\). Increasing the cube proves \(p_c\le p\).

Thus every \(p<p_c\) has exponential decay.
Also \(s(p)\uparrow\infty\), since if the limit were finite, finite-path approximation and monotone convergence would give \(\sum_x\tau_c(x)<\infty\), so some large cube would have \(\Phi_{p_c}<1\), contradicting the definition of \(p_c\) by continuity.

\subsection{Susceptibility as a time parameter}

Put \(\Delta=2d\), let \(J\) be the uniform probability on signed unit vectors and use \(t=-\Delta\log(1-p)\). Thus bonds open at rate \(1/\Delta\). A dot denotes \(d/dt\). Work from a fixed \(p_*>0\) below \(p_c\) to \(p_c\). Write
\[
   \tau=\tau_p,\quad T=\tau^{*3},\quad G=\tau^{*4}(0),\quad
   R=\dot s/s^2,\quad u=\log s.
\]
We use \(s\) and \(u\) as time variables, put \(s_*=\chi(p_*)\), and write \(p(s)\) for the inverse of \(\chi\) below criticality.
Strict increase follows, for example, by connecting isolated neighboring vertices in the increasing coupling.
Put \(t_c=-\Delta\log(1-p_c)\).

We will prove below that for \(p\le p_c\) and \(m\ge1\),
\begin{equation}\label{eq:size-tail}
         P_p(|C(0)|\ge m)\le C m^{-1/2},\qquad
         E_p[|C(0)|\,\mathbf{1}_{\{|C(0)|\le m\}}]\le C\sqrt m .
\end{equation}

The upper bound in~\eqref{eq:size-tail} is due to Barsky and Aizenman \cite{BarskyAizenman}.
We include a derivation since the same deletion estimates will be used to compare contact laws.

For \(A=C(0)\) let \(\mu=\mu_s\) be the law tilted by \(|A|/s\), on the entire rooted percolation sample.
Given this sample take \(X\) uniform on \(A\). Its law is \(P_s(x)=\tau(x)/s\). Rerooting at \(X\) and translating back preserves \(\mu\), by interchanging the two roots in the sum over connected pairs.
For \(k\in[-\pi,\pi]^d\), set
\begin{equation}\label{eq:phase}
   \phi_A(k)=|A|^{-1}\sum_{x\in A}e^{ik\cdot x},\qquad
   h_s(k)=\widehat P_s(k)=E_\mu|\phi_A(k)|^2\in[0,1].
\end{equation}
The last equality follows by rerooting.
The Fourier transform uses the positive sign in the exponent.
Fourier integrals use probability Haar measure.
Since \(\widehat\tau\ge0\), \(\tau^{*4}(x)\le G\). We will use \(T_c(z)\to0\) at infinity, a conclusion proved in greater generality by Kozma \cite{Kozma}.
To see this, write \(g_p=\widehat\tau_p\). For \(p\le q<p_c\),
\[
   \int |g_q-g_p|^3
   \le \int(g_q^3-g_p^3)-3\int g_p^2(g_q-g_p).
\]
Indeed for \(a,b\ge0\), \(a^3-b^3-3b^2(a-b)=(a-b)^2(a+2b)\ge|a-b|^3\). The integral \(\int g_p^2(g_q-g_p)=\sum_x\tau_p^{*2}(x)(\tau_q(x)-\tau_p(x))\) is nonnegative.
Hence \(g_p\) converges in \(L^3\), and its powers of orders one through three converge in \(L^1\) by H\"older.
Their Fourier coefficients converge uniformly, and by monotone convergence in space the limits are the indicated convolutions.
Each approximant vanishes at infinity by summability.
Here \(\int g_p^3=\tau_p^{*3}(0)\uparrow T_c(0)\), and \(\sum_x\tau_c(x)^2\le T_c(0)\).

\subsection{A uniform size tail}

Give each vertex an independent green bit with success probability \(1-e^{-h}\), \(h>0\). For \(p_*\le p<p_c\) put \(w_1(a)=a,\ w_2(a)=1-e^{-ha}\), \(Z_1=s,\ Z_2=M=E_p w_2(|C(0)|)\). For \(i=1,2\) and \(F\subset F'\),
\begin{equation}\label{eq:G1}
   \begin{aligned}
   E_p[w_i(|C_F(x)|)\mathbf{1}_{\{y\in C_F(x)\}}]&\le Z_i\,\tau^{*2}(y-x),\\
   E_p[w_i(|C_F(x)|)-w_i(|C_{F'}(x)|)]&\le Z_i\sum_{y\in F'\setminus F}\tau(y-x).
   \end{aligned}
\end{equation}
For \(i=1\) split a tree to \(y\) and a free mark at its branch point in the first estimate.
Split a lost connection at a deleted vertex in the second.
For \(i=2\) use the event of reaching some green vertex in place of the free mark.
Only its arm uses a green bit.
Apply BK and sum the branch point where present.

For roots \(x_1,\ldots,x_k\) and a choice of one weight per root, write \(q_i(F,x_i)\) for the expectation of the chosen weight divided by its \(Z\), and \(F^{(k)}\) for the expectation of the product of those normalized weights on distinct nonempty clusters off \(F\). Then
\begin{equation}\label{eq:G2}
   \prod_i q_i(F,x_i)-\sum_{i<j}T_c(x_i-x_j)
         \le F^{(k)}\le \prod_i q_i(F,x_i).
\end{equation}
Expose the first cluster and iterate in its complement.
In the lower bound, replacing the remaining single-root factors by their values before this exposure costs at most the sum of their individual losses, since they are in \([0,1]\). Applying the second and then the first inequality in~\eqref{eq:G1} bounds each integrated loss by the corresponding triangle.
This proves~\eqref{eq:G2} by induction.
Green events in disjoint clusters have the stated product of conditional probabilities given the bonds.

We need a uniform positive lower bound for \(F^{(3)}\) off \(\{0\}\) at \(e_1,e_2,e_3\) with weights \(w_1,w_2,w_2\). We construct three finite paths using only square summability of \(\tau_c\). Start path \(i\) at \(v_{i,1}=e_i\), and take independent steps uniform on the \(d\) coordinate directions with positive sign on coordinate \(i\) and negative sign on every other coordinate.
Denote the successive vertices by \(v_{i,j}\). The paths are simple and disjoint since coordinate \(i\) is strictly positive on path \(i\) and nonpositive on the others.
Let
\[
   F_R=\{0\}\cup\{v_{i,j}:1\le i\le3,\ 1\le j<R\}.
\]
The largest atom of \(m\) random steps is at most \(C_d m^{-(d-1)/2}\). Indeed the multinomial probability is maximal at counts differing by at most one, and Stirling's bounds give the estimate there.
Hence the expectation of \(\tau_c\) at such a displacement plus any independent shift is at most \(C m^{-\alpha}\), \(\alpha=(d-1)/4>1\), by Cauchy--Schwarz.
For each \(i\) we obtain
\[
   E_{\mathrm{paths}}\sum_{z\in F_R}\tau_c(v_{i,R+l}-z)
   \le C\sum_{m\ge l+1}m^{-\alpha}+C R(R+l-1)^{-\alpha}.
\]
The first term uses increments along the same path and the second uses independence from the other paths.
Choose \(l\) large and then \(R\) arbitrarily large.
With probability bounded away from zero all three sums are below \(1/2\), by Markov's inequality.
Moreover the three vertices \(v_{i,R}\) have pairwise separations tending to infinity in probability, since each positive coordinate grows linearly in probability.
Fix a realization with all three bounds and with separations large enough for the following argument.

By~\eqref{eq:G1}, \(q_i(F_R,v_{i,R+l})\ge1/2\). Forcing the last \(l\) steps open in the complement gives \(q_i(F_R,v_{i,R})\ge p_*^l/2\) by monotonicity.
Since \(T_c\) vanishes at infinity, \eqref{eq:G2} now gives a lower bound of \((p_*^l/2)^3/2\) at those three roots.
Off 0 prescribe the path segments from \(e_i\) to \(v_{i,R}\) open and all other edges incident to \(F_R\setminus\{0\}\) closed.
This costs a fixed positive probability uniformly over the prescribed parameter interval and leaves the exterior product law unchanged.
Distinct exterior clusters remain distinct and the weights can only increase.
This proves the required lower bound.

Prescribe exactly the three edges from 0 to \(e_1,e_2,e_3\) open among the incident edges at 0.
Count a free mark in the first branch and require green hits in each of the other branches, with the three exterior clusters distinct.
The expected count is at least \(c s M^2\). Translate the free mark to the origin and sum over the translated centers, which preserves expectation by translation invariance.
In the finite open component contract each connected piece left after removing all bridges.
The resulting graph is a tree, since an edge in a cycle cannot be a bridge.
Root it at the piece containing the free mark and prune it to the routes to green pieces.
Each counted center is a distinct singleton piece with at least two children in this tree, since its three incident open edges are bridges.
There is at most one count at each center, as the directions were fixed.
The number of such pieces is at most the number of green vertices, by counting children in the pruned tree.
Thus
\begin{equation}\label{eq:G3}
   c s M^2\le (1-e^{-h})s,\qquad M\le C\sqrt h.
\end{equation}
Taking \(h=1/m\), integrating the resulting tail and using monotonicity give~\eqref{eq:size-tail}, also at \(p_c\) by a limit through finite witnesses.
In particular all critical clusters are almost surely finite.

\subsection{The two-cluster measure}

For \(z\ne0\) use the finite measure
\begin{equation}\label{eq:4}
   E_{\nu_z}H=s^{-2}E[\mathbf{1}_{\{A\ne B\}}|A||B|H(A,B)],\qquad B=C(z),
   \qquad \nu=\sum_e J(e)\nu_e .
\end{equation}
Subscripts on expectations may thus denote integration against a measure with mass less than one.
Given \(A\) and its open subgraph, the outside is fresh.
In particular both root marginals in~\eqref{eq:4}, translated to their own origins and restricted to their rooted open clusters, are dominated by \(\mu\). A three-arm tree and BK give
\begin{equation}\label{eq:5}
                   \mu(y\in A)\le \tau^{*2}(y).
\end{equation}
Indeed connect \(0,y,X\), split at a branch vertex and sum over \(X\). Empty arms are allowed throughout.

We use the following exact derivative. For any nonnegative test \(W\) on displacements, with equality in the extended sense by monotone approximation,
\begin{equation}\label{eq:6}
         \sum_x W(x)\dot\tau(x)=
         \sum_e J(e)E\left[\mathbf{1}_{\{A\ne C(e)\}}
            \sum_{v\in A,w\in C(e)} W(w-v)\right].
\end{equation}
An opening adds the two ordered sets of cross pairs.
Translating the first root to zero and summing over the two edge orientations gives~\eqref{eq:6}.
In particular \(\nu(1)=R\le1\) and
\begin{equation}\label{eq:7}
                       0\le\dot\tau\le J*\tau^{*2}.
\end{equation}
For~\eqref{eq:7} expose \(A\) and bound each outside connection by the unrestricted one.

All differentiations used below can first be done with spatial averages in free finite boxes.
For clarity, divide sums over clusters or ordered pairs by the number of sites of the box and let the boxes exhaust the lattice.
Each contribution per site can be rooted at an incident edge or vertex, or at the middle cluster for two consecutive mergers.
On a compact subcritical interval all these contributions for fixed local radius are bounded in absolute value by polynomials in the sizes and radii of clusters meeting a fixed finite set and their neighbors, with integrable bounds uniform in the box.
Indeed clusters are dominated in radius by the infinite-lattice law at the upper endpoint, whose exponential radius tail also bounds all polynomial moments of size.

For sums over neighbors of a random cluster one may first condition on its radius being at most \(m\), bound by a sum over the deterministic ball of radius \(m+1\), then use Cauchy--Schwarz and the exponential tail on radius shells.
This applies also to polynomial displacement weights.

Truncating radii gives cylinder functions away from the boundary, with the boundary proportion tending to zero.
Integrating each finite-box derivative identity on an arbitrary compact time interval and passing to the limit justifies the identities, or their integrated forms, by dominated convergence.
The same truncation gives continuity.
We take local tests fixed when differentiating, even when the choice of test later depends on the final time.

\subsection{A shifted comparison}

For fixed \(z=j e_1\), \(j\ge1\), a nonnegative function \(W\) satisfies
\begin{equation}\label{eq:8}
   E\left[\mathbf{1}_{\{A\ne C(z)\}}\sum_{v\in A,w\in C(z)} W(w-v)\right]
                    \le C_j\sum_x W(x)\dot\tau(x).
\end{equation}
Along the straight path take the last vertex of \(A\), then the first subsequent vertex of \(C(z)\). Open the intervening edges except the last edge of this segment.
The two enlarged clusters are distinct and adjacent, and contain the original clusters in order.
For fixed endpoints of the segment this changes only a fixed finite list of bits.
The pushforward of the restricted sample law has density at most \(p_*^{-j}\) with respect to the original law, by conditioning on the unchanged bits.
Sum over the at most \((j+1)^2\) choices and translate the last edge.
This proves~\eqref{eq:8} by~\eqref{eq:6}.

To compare the left side with the product of two independent clusters, expose \(A\). A fresh connection \(z\leftrightarrow w\) lost on deleting \(A\) must visit a site \(y\in A\). Its probability is bounded by \(\sum_{y\in A}\tau(z-y)\tau(w-y)\) by BK. Together with the tree for \(0,v,y\), the loss in the weighted pair sum is at most
\begin{equation}\label{eq:9}
   \sum_{v,w,y,a} W(w-v)\tau(a)\tau(v-a)\tau(y-a)\tau(z-y)\tau(w-y).
\end{equation}
For \(W=1\) this is \(s^2T(z)\). Thus \(1-T_c(z)\le\nu_z(1)\le1\), and choosing one fixed sufficiently large \(j\) in~\eqref{eq:8} gives
\begin{equation}\label{eq:10}
                                0<r\le R\le1 .
\end{equation}
For \(W(x)=\tau^{*2}(x-z)\) the independent pair sum is \(G\). In~\eqref{eq:9} the sum over \(v,w\) with their two factors is at most \(G\), leaving \(T(z)\). By~\eqref{eq:8} we obtain
\[
              (1-T_c(z))G\le (C_j/3)\,\dot T(z).
\]
Here the test in~\eqref{eq:8} is evaluated at the current time. The derivative on the right differentiates all three identical convolution factors. Consequently
\begin{equation}\label{eq:integrability}
                     \int^{t_c}G\,dt<\infty,\qquad G/s\longrightarrow0.
\end{equation}
For the second assertion use monotonicity of \(G\) and \(t_c-t\ge1/s\) from~\eqref{eq:10}.

By~\eqref{eq:6} and~\eqref{eq:10}, \(ds/dt=Rs^2\), so \(t_c-t\asymp 1/s\). An additional consequence is that the expected number of vertices reachable at criticality by at most \(j\) open edges is at most \(C(1+j)\). For \(j\ge2\) thin critical edges independently by a factor \(1-1/j\). Each selected witnessing path survives with probability at least \(1/4\). Apply the susceptibility bound at this thinned parameter.

\section{The contact marginal and the cost of a deletion}\label{sec:deletion}

For a cluster \(B\) put \(d_B(x)=\sum_{y\in B}J(x-y)\), \(\chi^B(x)=\sum_v \tau^B(x,v)\), and define the following quantities, with \(e_s\) the nonnegative square root.
\[
   F_B=\sum_x d_B(x)\chi^B(x),\qquad
   g_B=F_B/(s|B|),\qquad
   e_s^2=E_\mu(g_A-R)^2 .
\]
Thus \(0\le g_B\le1\). If \(H(A)\) depends only on the open cluster and is translation invariant, then
\begin{equation}\label{eq:12}
                 E_\nu H(A)=E_\mu[g_A H(A)].
\end{equation}
To see this, condition on the cluster and reroot its first vertex uniformly. In particular \(E_\mu g_A=R\).

The merger identity and the two error diagrams in the proof below are due to Graham \cite[Proposition~1]{Graham}.
In our clock his diagram \((J^{*2}*\tau^{*4})(0)\) is bounded by \(G\). We retain the conditional variance in the square, giving the positive term in~\eqref{eq:variance}.
Its integrability controls the integrating factors in Section~\ref{sec:gap}.

\begin{lemma}[Integrated contact variance]\label{lem:variance}
One has \(\int_{\log s_*}^\infty e_{\exp u}^2\,du<\infty\), and \(R\) has a strictly positive limit \(R_\infty\).
\end{lemma}

\begin{proof}
Write \(\langle\sum\rangle\) for expected cluster sums per site, \(m_A=|A|\), and \(r_{AB}=\sum_{v\in A,w\in B}J(w-v)\). Combining the contributions gained and lost on a merger gives
\[
  \begin{aligned}
   \dot s&=\left\langle\sum_{A\ne B}m_A m_B r_{AB}\right\rangle,\\
   \ddot s&=2\left\langle\sum_{A,B,C\ \mathrm{distinct}}m_A m_C r_{AB}r_{BC}\right\rangle
           -\left\langle\sum_{A\ne B}m_A m_B r_{AB}^2\right\rangle .
  \end{aligned}
\]
All sums are ordered.
Indeed merging \(A,B\) loses the two terms for that pair and gains \(2m_C(m_A r_{BC}+m_B r_{AC})\) for each other cluster.
Exposing the middle \(B\), the first sum without its factor 2 is bounded below by
\(\langle\sum_B F_B^2\rangle-s^2 G\). In fact for outer contact sites \(x,z\) the error from requiring two distinct outside clusters is bounded by \(s^2T(z-x)\) by~\eqref{eq:9} in the exterior, majorized by unrestricted functions.
Summing \(d_B(x)d_B(z)\) uses one connection between the two inner contact sites in \(B\), giving at most \(s^2(J^{*2}*\tau^{*4})(0)\). For the negative sum use two disjoint three-arm trees with one free target each.
Summing each target costs at most \(s\tau^{*2}\) of the displacement between the two contacts in that cluster.
Summing the contacts gives the same upper bound \(s^2G\). Since \(\langle\sum_B F_B^2\rangle=s^3 E_\mu g_A^2\), we have
\begin{equation}\label{eq:variance}
                              \dot R\ge 2s e_s^2-3G .
\end{equation}
Indeed \(R=\dot s/s^2\), so the term \(-2sR^2\) in its derivative centers the square. Integrating gives
\[
  2\int_{u_*}^{u} e_{\exp v}^2\,dv
    \le 2\int_{t_*}^t s e_s^2\,dt'
    \le R(t)-R(t_*)+3\int_{t_*}^t G\,dt'.
\]
Here \(t_*=-\Delta\log(1-p_*)\), \(u_*=\log s_*\), \(du=Rs\,dt\) and~\eqref{eq:10} holds.
The right side is bounded by~\eqref{eq:integrability}.
Since \(R\le1\) and \(\int(\dot R)_-dt\le3\int G\,dt<\infty\), its positive variation is finite as well.
Thus \(R\) has a limit at least \(r>0\). The estimate on \(e_s\) so far controls an integral.
The phase estimates below will use it only through integrating factors and integrals over time intervals of bounded length.
\end{proof}

\subsection{Averages of local observations}

A local test of radius \(L\ge1\) will mean a translate \(a_x\) of a fixed complex function, of modulus at most 2, of the open connected subgraph of \(x\) \emph{within} the box \(x+[-L,L]^d\). This subgraph includes its open internal edges.
Such a test is determined by the full open cluster of \(x\). Modifying a single bond changes at most \(C L^d\) tests.
Using absolute coordinates, define the phase average and its second moment by
\begin{equation}\label{eq:14}
                  b_A=|A|^{-1}\sum_{x\in A} e^{ik\cdot x}a_x,\qquad
                  \mathcal{V}=E_\mu|b_A|^2.
\end{equation}
A translation multiplies \(b_A\) by a phase.
When comparing two clusters at 0 and \(z\), the independent product law below uses \(\mu\) at each of these roots, with the phase \(e^{ik\cdot z}\) included in the second average.

\begin{lemma}[Comparison of averages]\label{lem:averages}
In the product law of two independent size-biased clusters \(A,B\) rooted at \(0,z\), let \(B^-\) be the cluster of \(z\) in the second sample after deleting the sites of \(A\). Put \(q=|B^-|/|B|\), with \(b_{B^-}=0\) when empty.
For bounded measurable \(H\),
\begin{equation}\label{eq:comparison}
  \begin{aligned}
   E_{\nu_z}H(b_A,b_B)&=E_{\mathrm{prod}}[qH(b_A,b_{B^-})],\\
   E_{\mathrm{prod}}(1-q)&\le T_c(z),\\
   E_{\mathrm{prod}}[q|b_{B^-}-b_B|]&\le C\epsilon_L(s),
   \qquad \epsilon_L(s)=(G/s)^{1/3}+L^d/s .
  \end{aligned}
\end{equation}
The bound is uniform in \(z\ne0\), test and frequency.
\end{lemma}

\begin{proof}
Undo the size tilt on \(B\), then condition on \(A\). The law outside \(A\) is fresh, proving the identity.
The next assertion follows from~\eqref{eq:9}.
In the rest of the proof use \(A\sim\mu\) and an independent \emph{ordinary} second sample.
The difference between the two averages is at most
\[
   C\left(\frac{|B|-|B^-|}{|B|}
       +\frac{|B^-\cap N_L(A)|}{|B|}\right)
\]
where \(N_L(A)\) is the sup-norm \(L\)-neighborhood. In the expectation weighted by \(|B^-|/s\), the second term costs at most
\[
         Cs^{-1}\sum_{\|w\|_\infty\le L}\sum_y \tau(z-y)\tau^{*2}(y+w)
                   \le C L^d/s
\]
by~\eqref{eq:5} and \(T(x)\le T(0)\).

The key estimate for the first term is
\begin{equation}\label{eq:16}
                    E[|B^-| (|B|-|B^-|)]\le s^2 G .
\end{equation}
For \(v\in B^-\), take a simple path from \(z\) to \(v\) avoiding \(A\). For \(w\in B\setminus B^-\), take the last visit \(a\) to that path along a simple path from \(z\) to \(w\). The suffix from \(a\) must hit \(A\) at some \(y\), since otherwise \(w\) survives.
The four edge-disjoint pieces cost at most
\(\tau(z-a)\tau(v-a)\tau(y-a)\tau(w-y)\) by BK. Summing over \(v,w,a,y\) with~\eqref{eq:5} proves~\eqref{eq:16}.
On \(|B|\le \eta s^2\) use~\eqref{eq:size-tail}, and above this cutoff use~\eqref{eq:16}.
The cost is at most \(C\sqrt\eta+CG/(\eta s)\). Taking \(\eta=(G/s)^{2/3}\) proves~\eqref{eq:comparison}.
\end{proof}

The comparison also works for the radial projection \(b^K\) of \(b\in\mathbb C\) to the disk of radius \(K\sqrt{\mathcal{V}}\). It is 1-Lipschitz and fixes zero.
We need an inequality in the other direction for squared differences at a fixed displacement.

\begin{lemma}[Comparison at a fixed displacement]\label{lem:shift}
For \(z=j e_1\) as in~\eqref{eq:8} and every \(K\ge1\),
\begin{equation}\label{eq:17}
   E_{\nu_z}|b_A^K-b_B^K|^2\le C_j E_\nu |b_A^K-b_B^K|^2
                           +C_j \epsilon_L(s).
\end{equation}
\end{lemma}

\begin{proof}
Use the same modification as in~\eqref{eq:8}.
It adds to \(A\) at most the union of the original path-site clusters other than \(A,B\). Denote the sum of their sizes, allowing repetitions, by \(U\). Cluster \(B\) is unchanged.
For the enlarged cluster the change of its average is bounded by \(C_j\min(1,(U+L^d)/|A|)\). This holds also after projection, with the same deterministic \(\mathcal{V}\). For the \(L^d\) term the weighted cost in~\eqref{eq:4} is at most \(C_j L^d/s\). On \(|A|\le \eta s^2\) the \(U\) term costs at most \(C_j\sqrt\eta\) by the marginal bound and~\eqref{eq:size-tail}.
Above this cutoff use
\[
                     E[\mathbf{1}_{\{A\ne B\}}|A||B|U]\le (j+1)s^3 ,
\]
by BK on three distinct clusters with one free mark in each.
The cost is at most \(C_j/(\eta s)\). Take \(\eta=s^{-2/3}\) and use \(G\ge1\). Squared differences on the disk of modulus at most 2 change by at most a constant times the change of the averages.
For each pair of segment endpoints the restricted pushforward before weighting has density at most \(p_*^{-j}\), because only the fixed intervening bonds are forced.
For the modified pair the weight \(|A||B|\) can only increase on enlargement.
The density bound and translations in~\eqref{eq:8} now give~\eqref{eq:17}, since both unprojected averages acquire the same unit complex phase and radial projection commutes with multiplication by that phase.
In particular the comparison constant is independent of \(K\).
\end{proof}

\section{A gap for the variance of local averages}\label{sec:gap}

For the test in~\eqref{eq:14} put \(Q=\operatorname{Re} E_\nu b_A\overline{b_B}\). The loss in this correlation supplies the dissipative term when two clusters merge.

\begin{lemma}[Correlation gap]\label{lem:gap}
For every \(\lambda>0\),
\begin{equation}\label{eq:18}
               Q-R\mathcal{V}\le (\lambda+C_\lambda e_s)\mathcal{V}+C_\lambda\epsilon_L(s).
\end{equation}
For each \(\delta>0\), if either \(k=0\) and \(E_\mu b_A=0\), or \(h_s(k)\le1-\delta\), then for some \(c_\delta>0\)
\begin{equation}\label{eq:gap}
               Q-R\mathcal{V}\le (-c_\delta+C_\delta e_s)\mathcal{V}+C_\delta\epsilon_L(s).
\end{equation}
All constants are uniform over the indicated tests, \(L\) and frequencies.
\end{lemma}

\begin{proof}
By~\eqref{eq:comparison} and independence,
\begin{equation}\label{eq:20}
   Q\le (E_\mu |b_A|)^2+C\epsilon_L(s),\qquad
   |Q-\operatorname{Re}E_\nu b_A^K\overline{b_B^K}|
             \le 2\mathcal{V}/K+C\epsilon_L(s).
\end{equation}
For the latter first replace \(B^-\) by \(B\) for both terms, keeping \(q\). On the independent product let \(U=b_A,\ W=b_B\), so that both second absolute moments equal \(\mathcal{V}\). For \(\mathcal{V}>0\),
\[
   E|U-U^K|\le E[|U|\mathbf{1}_{\{|U|>K\sqrt{\mathcal{V}}\}}]\le\sqrt{\mathcal{V}}/K .
\]
The two products differ by at most \(|U-U^K||W|+|U||W-W^K|\). Discard \(q\le1\) only in this nonnegative upper bound, then use independence.
The substitutions preceding it cost \(O(\epsilon_L(s))\) because both projections and unprojected quantities have modulus at most 2 and projection is contractive.
When \(\mathcal{V}=0\) the first factor vanishes under the product and under \(\nu\), so the conclusion holds directly.
Applying~\eqref{eq:12}, Cauchy--Schwarz and the identity \(2\operatorname{Re}(u\overline v)=|u|^2+|v|^2-|u-v|^2\) now gives
\begin{equation}\label{eq:21}
   \operatorname{Re}E_\nu b_A^K\overline{b_B^K}
         \le R\mathcal{V}+K e_s \mathcal{V}-\tfrac12 E_\nu|b_A^K-b_B^K|^2.
\end{equation}
Indeed \(E_\mu |b_A^K|^4\le K^2\mathcal{V}^2\), and the two squared marginal moments agree by translation and reversal of the oriented edge.
The error in~\eqref{eq:12} is bounded by \(e_s(E_\mu|b_A^K|^4)^{1/2}\le K e_s \mathcal{V}\). Discard the negative term and choose \(K\ge\max(1,2/\lambda)\) in~\eqref{eq:20} to prove~\eqref{eq:18}.

We may assume \(\mathcal{V}>0\) and \(E_\mu |b_A|\ge c_0\sqrt{\mathcal{V}}\) with \(c_0=\sqrt{r/2}\), since otherwise~\eqref{eq:20} proves~\eqref{eq:gap}.
Let \(m=E_\mu b_A\). For any complex constant \(w\),
\begin{equation}\label{eq:22}
                         E_\mu |b_A-w|\ge c_1\sqrt{\mathcal{V}}
\end{equation}
under the hypotheses of~\eqref{eq:gap}, with \(c_1>0\) depending only on \(r,\delta\). In fact \(2E|b_A-w|\ge E|b_A-m|\). If \(|m|\le c_0\sqrt{\mathcal{V}}/2\), the latter is at least \(c_0\sqrt{\mathcal{V}}/2\). Otherwise reroot~\eqref{eq:14} at \(X\) to obtain
\[
   2E_\mu|b_A-m|\ge |m|E_\mu|1-e^{ik\cdot X}|\ge |m|(1-h_s(k)).
\]
This covers the other case.
Indeed for a new root \(X\) the average is \(e^{-ik\cdot X}b_A\), with the original tilted distribution after recentering space.
Applying the triangle inequality to \(m-e^{ik\cdot X}m\) with intermediate point \(b_A\) gives the first inequality above.
In the zero-frequency case the assumption forces \(m=0\). For the nonempty range \(0<\delta\le1\) one may take \(c_1=c_0\delta/8\) in~\eqref{eq:22}, and for larger \(\delta\) one may use the constant for \(\delta=1\).

Take independent tilted clusters at \(0,z=j e_1\). Conditioning on the second and using~\eqref{eq:22} gives \(E_{\mathrm{prod}}|b_A-b_B|\ge c_1\sqrt{\mathcal{V}}\). Choose \(j\) so large that \(2\sqrt{T_c(z)}<c_1/4\). By Cauchy--Schwarz the loss on inserting \(q\) is at most \(2\sqrt{\mathcal{V}T_c(z)}\). Clipping costs at most \(2\sqrt{\mathcal{V}}/K\). Hence for all sufficiently large \(K\), \eqref{eq:comparison} gives
\[
                 E_{\nu_z}|b_A^K-b_B^K|\ge (c_1/2)\sqrt{\mathcal{V}}-C\epsilon_L(s).
\]
Since \(\nu_z(1)\le1\), this and~\eqref{eq:17} imply
\[
                 E_\nu |b_A^K-b_B^K|^2\ge c_2 \mathcal{V}-C_j'\epsilon_L(s).
\]
More precisely, if \(\epsilon_L(s)\le1\), square the positive part of the lower bound using \((a-b)_+^2\ge a^2/2-b^2\) for \(a,b\ge0\), and then use~\eqref{eq:17}.
For \(\epsilon_L(s)>1\) enlarge the error constant using \(\mathcal{V}\le4\). In particular let \(A_j\ge1\) multiply the first term on the right of~\eqref{eq:17}.
For \(K\ge 8/c_1\) the preceding estimates give \(E_{\nu_z}|b_A^K-b_B^K|^2\ge c_1^2 \mathcal{V}/8-C\epsilon_L(s)\), so we can take \(c_2=c_1^2/(8A_j)\). Thus \(c_2>0\) is independent of \(K\) once \(j\) is fixed.
Choose \(K\) large enough that \(2/K\le c_2/4\). Substituting in~\eqref{eq:20}--\eqref{eq:21} gives a coefficient at most \(-c_2/4+K e_s\) on \(\mathcal{V}\). In the case \(E_\mu|b_A|<c_0\sqrt{\mathcal{V}}\), the coefficient from~\eqref{eq:20} is at most \(-r/2\). Taking the smaller gap covers both cases.
This proves~\eqref{eq:gap}.
\end{proof}

\subsection{Evolution with susceptibility}\label{sec:gap-1}

For a fixed test the derivative of~\eqref{eq:14} is
\begin{equation}\label{eq:23}
               \frac{d\mathcal{V}}{du}=\frac{Q-R\mathcal{V}}{R}+O(L^d/s).
\end{equation}
Indeed \(s\mathcal{V}\) is the expected per-site sum of \(\left|\sum_{x\in A} e^{ik\cdot x}a_x\right|^2\) over clusters.
Holding the tests at their pre-opening values, the cross term on a merger gives \(s^2Q\) in \(t\)-time.
The change in test values contributes at most \(C L^d s\) per unit volume and unit \(t\)-time.
For each edge, bound the squared-sum change by a constant times the sum over affected vertices of their post-opening cluster sizes.
There are \(O(L^d)\) candidate vertices, each with expected post-opening size at most \(s/p_*\) by conditioning the bond open.
This also accounts for openings internal to a cluster.

At \(k=0\) put \(m_s=E_\mu a_0=E_\mu b_A\), and \(\mathcal{V}_0(s)=E_\mu|b_A-m_s|^2\). Equation~\eqref{eq:23} holds for this centered quantity with the instantaneous centered test, since its derivative due to recentering vanishes.
We also have
\begin{equation}\label{eq:24}
                   |dm_s/du|\le r^{-1}e_s\sqrt{\mathcal{V}_0(s)}+C L^d/s .
\end{equation}
Apply the same merger calculation to the per-site sum \(\sum_A |A|\sum_{x\in A}a_x\), whose expectation is \(s m_s\). Its derivative is \(s^2 E_\nu b_A+O(L^d s)\), and~\eqref{eq:12} gives~\eqref{eq:24}.
For centering, the uncentered tests may be taken of modulus at most 1.

For later use the elementary integrating factor estimate following from~\eqref{eq:gap}, \eqref{eq:23} is
\begin{equation}\label{eq:25}
   \mathcal{V}(u_2)\le C e^{-c(u_2-u_1)} \mathcal{V}(u_1)
         + C\int_{u_1}^{u_2}e^{-c(u_2-v)}\epsilon_L(e^v)\,dv .
\end{equation}
It holds for the centered zero frequency on any interval, and for fixed tests at fixed \(k\) on an interval where \(h_s(k)\le1-\delta\). Constants in the latter case may depend on \(\delta\). Indeed the coefficient of \(\mathcal{V}\) is at most \(-c'+C'e_s\), and \(C'e_s\le c'/2+C''e_s^2\). Use Lemma~\ref{lem:variance}.
Likewise~\eqref{eq:18}, first taking \(\lambda\) sufficiently small, gives for any \(\gamma>0\), at all frequencies,
\begin{equation}\label{eq:26}
   \mathcal{V}(u_2)\le C_\gamma e^{\gamma(u_2-u_1)} \mathcal{V}(u_1)
            +C_\gamma\int_{u_1}^{u_2}e^{\gamma(u_2-v)}
                                        \epsilon_L(e^v)\,dv .
\end{equation}

\subsection{Comparison of size-biased laws}\label{sec:gap-2}

\begin{lemma}[Change of susceptibility]\label{lem:tilts}
For a fixed local test of modulus at most one, \(s_*\le v\le s\), set \(m_v=E_{\mu_v}a_0\). Then
\begin{equation}\label{eq:change-tilt}
   E_{\mu_s}\left|\frac1{|A|}\sum_{x\in A}e^{ik\cdot x}(a_x-m_v)\right|
   \le C\big(\sqrt{\mathcal{V}_0(v)}+|k|v+L^d/v\big).
\end{equation}
The constant is uniform even for unbounded \(s/v\).
\end{lemma}

\begin{proof}
Couple \(p(v),p(s)\) by labels and write \(A_v,A_s\) for the corresponding clusters at zero in this comparison.
For a specified earlier cluster \(a\) at the origin condition only on this cluster and its internal earlier states.
Boundary edges are independently added with probability \((p(s)-p(v))/(1-p(v))\le C/v\) by~\eqref{eq:10}, and the later exterior has ordinary independent bonds.
Each new vertex can be charged to an exit from \(a\) followed by a path staying in the exterior, by taking a last exit.
Therefore
\[
   E[|A_s|\mid A_v=a,\ \text{internal earlier states}]
   \le |a|(1+C s/v)\le C(s/v)|a|.
\]
Consequently for any nonnegative translation-invariant statistic \(Z\) of an earlier open cluster,
\begin{equation}\label{eq:26b}
   s^{-1} E[|A_s|Z(A_v)]\le C E_{\mu_v}Z(A_v).
\end{equation}
This change of measure is used after a deterministic decomposition of \(A_s\).

For earlier tests write \(a_x^{(v)}\). Replacing all later tests by earlier ones costs at most \(C L^d/v\) in~\eqref{eq:change-tilt}.
By rerooting the joint distribution, the mean fraction of changed tests under the later tilt equals the tilted probability of a change at the root.
Conditional on the later bits, each of the \(O(L^d)\) candidate open edges has probability at most \((p(s)-p(v))/p(s)\le C/v\) to have opened since the earlier time.
For each earlier component \(a\) inside \(A_s\), take
\[
   Z(a)=|a|^{-1}\left|\sum_{x\in a} e^{ik\cdot x}(a_x^{(v)}-m_v)\right|.
\]
This is determined by the earlier cluster and translation invariant.
By the triangle inequality the remaining modulus in~\eqref{eq:change-tilt} is bounded by \(|A_s|^{-1}\sum_{x\in A_s}Z(C_{p(v)}(x))\). Reroot at a uniformly chosen later vertex, then apply~\eqref{eq:26b}.
At the earlier time remove the phase at cost at most \(2|k|E_{\mu_v}|X|\le2|k|v\). In fact every vertex on a simple open path to the mark has two edge-disjoint arms to root and mark, so \(\sum_x |x|\tau_{p(v)}(x)\le v^2\) by BK. Cauchy--Schwarz at frequency zero proves the lemma.
\end{proof}

\medskip\noindent\textbf{Consequences for the phase average.}\enspace By~\eqref{eq:integrability} and~\eqref{eq:25}, \(\mathcal{V}_0(s)\to0\) uniformly over tests of fixed radius.

Taking \(k=0\) bounds \(|m_s-m_v|\) by the same right side without its frequency term.
Thus~\eqref{eq:change-tilt} holds with \(m_s\) in the left side at the expense of a constant.
This gives
\begin{equation}\label{eq:27}
   \sup_k E_{\mu_s}\left|\frac1{|A|}\sum_{x\in A}e^{ik\cdot x}(a_x-m_s)\right|^2=o(1),
   \qquad
   \sup_k \left|E_{\mu_s}[(a_0-m_s)e^{ik\cdot X}]\right|=o(1)
\end{equation}
uniformly at fixed \(L\). To see this, for any sequence \(k\to0\) first fix \(v\), send \(s\to\infty\), then let \(v\to\infty\) in~\eqref{eq:change-tilt}, using boundedness to pass to squares.
For \(|k|\ge\eta>0\), Harris gives \(\tau(x)\ge p\,\tau(x-e_i)\), so
\[
   1-h_s(k)\ge p(1-h_s(k)\cos k_i)
\]
by summing against \(1-\cos(k\cdot x)\). A coordinate with \(|k_i|\ge\eta/\sqrt d\) gives a uniform gap from 1.
Apply~\eqref{eq:25} from \(s_*\) with the mean frozen at the final value.
This proves the first assertion by subsequences.
For the second, reroot at \(X\) to write the expectation as \(E_{\mu_s}[|A|^{-1}\sum_{x\in A}(a_x-m_s)e^{-ik\cdot x}]\), then use Cauchy--Schwarz.

There is also a direct estimate when \(h_s(k)\ge 1-\delta\). In that case Jensen's inequality and \(E_\mu |e^{ik\cdot X}-1|^2=2(1-h_s(k))\) give
\begin{equation}\label{eq:28}
   E_{\mu_s}\left|\frac{1}{|A|}\sum_{x\in A}e^{ik\cdot x}(a_x-m_s)\right|^2
         \le 2\mathcal{V}_0(s)+16\delta .
\end{equation}
Suppose now that \(G/s=O(s^{-\alpha})\) for some \(\alpha>0\). Applying~\eqref{eq:25} from \(s_*\) to the centered test at zero frequency gives
\begin{equation}\label{eq:29}
   \mathcal{V}_0(s)\le C(1+L^d)s^{-b_0}
\end{equation}
for some \(b_0>0\) independent of \(L\), after reducing the exponent to absorb any logarithm.
In~\eqref{eq:change-tilt} use \(v=s^{1/8}\) and \(d\ell<\min(1,b_0)/16\). Then for \(L\le s^\ell\) and \(|k|\le s^{-1/4}\) each term on its right is \(O(s^{-b})\) for some \(b>0\). This estimate applies to both errors in~\eqref{eq:27} with the suprema restricted to that frequency ball.
The first uses boundedness to pass to squares.
The second uses rerooting directly.

\section{The Fourier equation for a free mark}\label{sec:fourier}

We now apply the gap to the conditional expectation of a mark in a fresh cluster.
This application uses a truncation in space.
The qualitative part of Proposition~\ref{prop:factorization} will supply its own quantitative hypothesis in Section~\ref{sec:localization}.

Put \(\Pi_s=\partial_s\tau_{p(s)}\). This is a probability law by~\eqref{eq:6} and
\begin{equation}\label{eq:30}
             0\le \Pi_s\le r^{-1}J*P_s*P_s,\qquad
             \partial_u h_s=\widehat{\Pi_s}-h_s .
\end{equation}
\begin{proposition}[Fourier factorization]\label{prop:factorization}
Uniformly over frequencies,
\begin{equation}\label{eq:factorization}
              \sup_k |\widehat{\Pi_s}(k)-h_s(k)^2|=o(1).
\end{equation}

Assume in addition that \(G/s=O(s^{-\alpha})\) for some \(0<\alpha<1\). With \(T_p=\tau_p^{*3}\), for \(z=0\) or any signed unit vector and \(v\ge s_*\) we have
\begin{equation}\label{eq:32}
   0\le T_c(z)-T_{p(v)}(z)
   \le 3\int_{t(p(v))}^{t_c}G\,dt\le C v^{-\alpha}.
\end{equation}
Then for some \(b>0\),
\begin{equation}\label{eq:power-error}
          \sup_{|k|\le s^{-1/4}}|\widehat{\Pi_s}(k)-h_s(k)^2|
                              \le C s^{-b}.
\end{equation}

\end{proposition}

\begin{proof}
We have \(\dot T_p(z)\le3(J*\tau^{*4})(z)\le3G\) by~\eqref{eq:7}, and \(dt=dv/(R v^2)\) when susceptibility is \(v\). This proves~\eqref{eq:32} by~\eqref{eq:10}.

Here are the details of truncation. For a fixed signed unit vector \(e\) and a deterministic function \(|f|\le1\) set
\[
                 a_0(A)=s^{-1}\sum_w \tau^A(e,w) f(w).
\]
Replacing \(A\) by the root cluster \(A_L\) within \([-L,L]^d\) makes this an admissible radius \(L\) test. The mean absolute error under \(\mu\) is at most
\begin{equation}\label{eq:34}
                  \sum_y \tau(y-e)\mu(y\in A\setminus A_L).
\end{equation}
This follows by splitting a connection lost on further deletion at a deleted vertex and summing the target.
For a missed \(y\), attach the free mark to a simple path from 0 to \(y\) by a branch meeting it only at \(a\). The first two arms \(0\) to \(a\) and \(a\) to \(y\) together exit the box.
Without this restriction the summable majorant in~\eqref{eq:34} is
\(\sum_{y,a}\tau_c(y-e)\tau_c(a)\tau_c(y-a)=T_c(e)\).
For fixed \(a,y\), one of the first two arms must visit a point \(w\) outside.
By BK the corresponding unrestricted factor may be replaced by the minimum of itself and the sum over such \(w\) of the product of the two connection functions via \(w\). This tends to zero since \(\tau_c\in\ell^2\) by~\eqref{eq:T}.
Thus the error tends to zero uniformly in \(p,f\).

\medskip\noindent\textbf{Quantitative truncation.}\enspace Under the additional power bound, consider triples of steps adding to \(z\) as in~\eqref{eq:32} with at least one step of length \(>M\). Their total critical triangle weight is at most \(Cv^{-\alpha}+3v^4/M\). Indeed all individual products increase with \(p\), so their differences are bounded in sum by~\eqref{eq:32}.
At susceptibility \(v\), drop the sum constraint and use \(\sum_x |x|\tau_{p(v)}(x)\le v^2\) on the long step.
Taking \(v=M^{1/8}\) proves a tail bound \(C M^{-\beta_0}\) for some \(\beta_0>0\). Including a zero step at \(z=0\) gives \(\sum_{|x|>M}\tau_c(x)^2\le C M^{-\beta_0}\).

In the majorant for~\eqref{eq:34}, terms with \(\max(|a|,|y|)>L^\zeta\) cost \(O(L^{-\zeta\beta_0})\), since one step then exceeds \(L^\zeta/2\) for large \(L\). For the remaining pairs of sites, an escaping arm between them, or from zero to one of them, splits at a site \(w\) outside the box.
Both displacements to \(w\) exceed \(L/2\) for large \(L\) if \(\zeta<1\). BK, Cauchy--Schwarz and the square tail bound give \(O(L^{-\beta_0})\) per pair.
Take \(0<2d\zeta<\beta_0\). This proves \(O(L^{-\beta})\) for~\eqref{eq:34}, for some \(\beta>0\), before using any spatial decay theorem.

Now~\eqref{eq:6} gives
\[
   R\widehat{\Pi_s}(k)=\sum_e J(e)\,E_{\nu_e}
                [\,\overline{\phi_A(k)}\,\phi_B(k)\,].
\]
First condition on \(A\), taking \(f(w)=e^{ik\cdot w}\). The term becomes \(E_\mu[\overline{\phi_A(k)}a_0(A)]\). By~\eqref{eq:27}, \eqref{eq:34} it is \(h_s(k) E_\mu a_0(A)+o(1)\). But \(E_\mu a_0(A)=E_{\nu_e}\phi_B(k)\). Interchange the two roots and apply the same comparison with the other target weight 1.
This gives
\[
            E_{\nu_e}\phi_B(k)=e^{ik\cdot e}h_s(k)\nu_e(1)+o(1).
\]
The two errors are uniform in \(k\), and are \(O(s^{-b})\) at \(|k|\le s^{-1/4}\) under the power hypothesis, by taking \(L=\lfloor s^\ell\rfloor\) in~\eqref{eq:34} and Lemma~\ref{lem:tilts}.
By symmetry \(\nu_e(1)=R\). So far the main term in~\eqref{eq:factorization} is \(\widehat J(k) h_s(k)^2\).

To remove \(\widehat J\), on \(|k|\ge\eta>0\) take the constant test \(1\) in~\eqref{eq:25} (uncentered), using the Harris bound of Section~\ref{sec:gap-2}.
Then \(h_s(k)\to0\) uniformly there.
On the remaining ball \(1-\widehat J(k)=O(\eta^2)\). This proves~\eqref{eq:factorization}, and the Taylor bound at \(|k|\le s^{-1/4}\) proves~\eqref{eq:power-error} under the power hypothesis.

\end{proof}

For later use put \(k_a(x)=(1+|x|)^{a-d}\) on the lattice.
For \(a,b>0\), \(a+b<d\), \(k_a*k_b\le C k_{a+b}\). Indeed for \(|x|\ge2\) the two balls of radius \(|x|/2\) at the endpoints cost \(O(|x|^{a+b-d})\) by summing the near factor.
The remainder up to radius \(2|x|\) has the same bound by volume, and dyadic shells farther out cost \(O((2^j|x|)^{a+b-d})\). The bounded range follows from summability of the product.

\section{Frequency localization and the second moment}\label{sec:localization}

\subsection{Frequency cutoff}

Graham \cite[Appendix~F]{Graham} uses related frequency doubling and weighted moment inequalities.
Here the control at each doubling step comes from the qualitative logistic equation~\eqref{eq:factorization}, with no numerical initialization.

\begin{lemma}[Localization from the qualitative equation]\label{lem:localization}
For every \(\delta\in(0,1)\) and \(0<a<1/2\), there is a finite \(C\) such that, for all sufficiently large \(s\),
\begin{equation}\label{eq:35}
                    h_s(k)\ge\delta\quad\Longrightarrow\quad
                    |k|\le C s^{-a}.
\end{equation}
Moreover, for every \(3<D<\min(4,d/2)\),
\begin{equation}\label{eq:power-saving}
                   G/s=O(s^{3-D}).
\end{equation}
\end{lemma}

\begin{proof}
Equations~\eqref{eq:30} and~\eqref{eq:factorization} give \(\partial_u h_s=h_s^2-h_s+o(1)\) uniformly.
On each fixed backward time interval of length \(v\), the map on terminal values is, up to \(o(1)\) uniformly, the logistic map
\[
                       H_v(x)=\frac{e^v x}{1+(e^v-1)x},
\]
by the integral equation and Gronwall's inequality. We give uniform error bounds since the number of backward steps will grow with \(\log s\).

For \(a\in(0,1/2)\) take \(4<B<2^{1/a}\), then \(0<\eta<(B-4)/(4(B-1))\), further reducing \(\eta\) so \(h_s(k)\ge1-\eta\) forces \(|k|<\pi/4\) by the Harris estimate of Section~\ref{sec:gap-2}.
Take \(v_0\ge0\) with \(H_{v_0}(\delta)>1-\eta\). Let \(m_0\) be the smaller of the two positive margins \(H_{v_0}(\delta)-(1-\eta)\) and \(H_{\log B}(1-4\eta)-(1-\eta)\). Set \(T_0=\max(v_0,\log B)\). By~\eqref{eq:factorization} choose \(u_0\ge\log s_*\) so the supremum error for \(u\ge u_0\) is below \(m_0/(2e^{T_0})\). For a backward interval of length \(v\le T_0\) above \(u_0\), the absolute error relative to \(H_v\) is at most \((e^v-1)m_0/(2e^{T_0})\), since \(x-x^2\) has Lipschitz constant one on \([0,1]\). After the first step, induction starting at \(i=0\) gives
\[
   h_{\exp(u-v_0-i\log B)}(2^ik)\ge1-\eta,\qquad
   0\le i\le m=\left\lfloor\frac{u-v_0-u_0}{\log B}\right\rfloor
\]
when \(u\ge u_0+v_0\). For the base use \(h_{e^u}(k)\ge\delta\). At each subsequent step the norm before doubling is below \(\pi/4\), so no reduction modulo \(2\pi\) occurs.
Doubling a frequency with \(h\ge1-\eta\) gives \(h\ge1-4\eta\), and the backward step of length \(\log B\) restores \(h\ge1-\eta\). This uses \(1-\cos(2t)\le4(1-\cos t)\) and monotonicity of the exact flow.
Thus \(|k|<(\pi/4)2^{-m}\le C s^{-\log 2/\log B}\). The error threshold is the same at every step because a strictly positive margin is restored each time.

For \(I_j=\int h_s(k)^j\,dk\) with normalized measure and integer \(j\ge2\), \eqref{eq:30} in real space gives
\begin{equation}\label{eq:36}
                 \partial_u I_j\le -j I_j+(j/r)I_{j+1}.
\end{equation}
Indeed the positive term before taking the bound is \(j(P_s^{*(j-1)}*\Pi_s)(0)\), and \((J*P_s^{*(j+1)})(0)\le I_{j+1}\) by~\eqref{eq:phase}.
Taking \(\delta=r/2\) in~\eqref{eq:35} gives \(I_{j+1}\le\delta I_j+C s^{-ad}\). Hence for any \(D=ad<d/2\),
\begin{equation}\label{eq:37}
                     I_j\le C_j s^{-D}\qquad (j>2D,\ j\ge2).
\end{equation}
Since \(d>6\), take \(3<D<\min(4,d/2)\). Descending finitely many times by~\eqref{eq:36} gives \(I_4=O(s^{-D})\) since all intervening indices are \(>D\). To make the two integrations explicit, choose \(u_1\) after the threshold of~\eqref{eq:35} and \(j_0=\lfloor 2D\rfloor+1\). With \(I_j\) evaluated at \(e^u\), integration of \(I'_j\le-(j/2)I_j+C_j e^{-Du}\) gives
\[
   I_j(e^u)\le e^{-j(u-u_1)/2}I_j(e^{u_1})
         +C_j e^{-Du}/(j/2-D) \qquad(j\ge j_0).
\]
Here \(I_j(e^{u_1})\le1\) by~\eqref{eq:phase}.
For \(j=j_0-1,\ldots,4\), if \(I_{j+1}\le A_{j+1}e^{-Du}\), integrating~\eqref{eq:36} gives \(I_j\le[e^{Du_1}+j A_{j+1}/(r(j-D))]e^{-Du}\). Every denominator is positive.
The qualitative approximation~\eqref{eq:factorization} suffices here together with the real-space domination in~\eqref{eq:30}.
The identity \(G=\int\widehat\tau^4=s^4 I_4\) proves~\eqref{eq:power-saving}.
\end{proof}

Since \(0<D-3<1\), Lemma~\ref{lem:localization} now allows us to use~\eqref{eq:power-error} with the hypothesis of Proposition~\ref{prop:factorization} verified for \(\alpha=D-3\).
We use the improved error to determine the length scale.

\subsection{The rescaled second moment}

Let \(M_j=\sum_x |x|^j P_s(x)\), \(N_j=\sum_x |x|^j \Pi_s(x)\), \(M_0=N_0=1\). Then \(\partial_u M_j=N_j-M_j\).
We record a useful inequality. For each integer \(m\ge2\),
\begin{equation}\label{eq:39}
           \partial_u M_{2m}\le (2/r+1) M_{2m}+C_{m,r}(1+M_2)^m .
\end{equation}
Expand \(r^{-1}E(|X|+|Y|+1)^{2m}\) with independent \(P_s\) marks, using~\eqref{eq:30}.
There are two pure \(2m\) terms.
Every other product \(M_i M_j\) with \(i+j\le2m,\ i,j<2m\) is bounded by an arbitrarily small multiple of \(M_{2m}\) plus \(C(1+M_2)^m\). Indeed divide both marks by \(\sqrt{1+M_2}\) and interpolate between moments 2 and \(2m\). The total exponent of the scaled \(2m\)-moment is at most
\(((i-2)_++(j-2)_+)/(2m-2)<1\).
This proves~\eqref{eq:39}, choosing the small multiples so that their sum is at most one.

Set \(B(s)=1+\sup_{s_*\le v\le s} M_2(v)/v\). This is finite on compact intervals by exponential decay.
Take an integer \(m>2/r+2\). For \(v\le s\), the last term of~\eqref{eq:39} is at most \(C_m (v B(s))^m\). Integration in \(\log v\) up to \(\log s\) gives \(M_{2m}(s)\le C_m(sB(s))^m\), since \(m>2/r+1\). By interpolation and~\eqref{eq:30}, fourth moments of \(\Pi_s\) and \(P_s*P_s\) are at most \(C(sB(s))^2\).

Decrease the exponent \(b\) in~\eqref{eq:power-error} to lie in \((0,1/2)\). Test~\eqref{eq:power-error} at \(k=(sB(s))^{-1/2}s^{-b/4} e_1\), which belongs to the allowed ball.
Both laws are symmetric under signed permutations.
The second moment of \(P_s*P_s\) is \(2M_2\). The cosine expansion with fourth-order remainder gives
\begin{equation}\label{eq:40}
   |N_2-2M_2|\le C\big(s^{-b}|k|^{-2}+(sB(s))^2 |k|^2\big)
             \le C s^{1-b/2}B(s).
\end{equation}
It follows from \(\partial_u(M_2/s)=(N_2-2M_2)/s\) that
\[
   B(s)\le C+C\int_{s_*}^s v^{-b/2}B(v)\,\frac{dv}{v}.
\]
The right side is bounded by \(C\exp(C\int_{s_*}^\infty v^{-b/2}\,dv/v)<\infty\), by the integrating factor estimate.
In particular \(M_{2m}=O_m(s^m)\) for every \(m\), using larger integers and interpolation.
Set \(\zeta_0=b/2\).

Since \(\partial_u(M_2/s)=(N_2-2M_2)/s\), integration gives \(M_2/s=D_*+O(s^{-\zeta_0})\) with \(D_*\ge0\). To see strict positivity, use~\eqref{eq:35} with \(\delta=1/2\) and \(a<1/2\) so close to \(1/2\) that \(2a>1-\zeta_0\). At \(k=2(C+1)s^{-a} e_1\) in~\eqref{eq:35}, \(1/2\le 1-h_s(k)\le |k|^2 M_2/2\), whence \(M_2\ge c s^{2a}\). This excludes \(D_*=0\) and proves~\eqref{eq:diffusivity}.

\section{Sharp spatial control}\label{sec:pointwise}

\subsection{An integration bound in real space}

We state the argument with parameters.
Suppose \(D>1\), \(b_0>0\), \(I_j=O_j(s^{-D})\) for all sufficiently large integers \(j\), and \(M_{2m}=O_m(s^{m b_0})\) for all \(m\). Then
\begin{equation}\label{eq:41}
                         \tau_c(x)\le C(1+|x|)^{-2(D-1)/b_0}.
\end{equation}
Choose \(j=2l\) with \(l\) large enough for the asserted Fourier bound.
Fourier inversion and~\eqref{eq:phase} give \(\|P_s^{*l}\|_\infty\le I_l\). Split the two independent \(l\)-fold sums according to which has length at least \(|x|/2\), applying the moment bound to that sum and the supremum bound to the other.
It follows that
\begin{equation}\label{eq:42}
             P_s^{*j}(x)\le C_{j,m}s^{-D}
                  \min(1,s^{mb_0}/|x|^{2m})\quad(x\ne0).
\end{equation}
For \(1\le i<j\) use the positive real-space inequality
\[
          \partial_s(\tau^{*i}) \le (i/r)s^{-2} J*\tau^{*(i+1)} .
\]
Integrate successively from a fixed \(s_*>0\) in the subcritical interval.
The terms stopped at \(s_*\) have exponential decay in \(|x|\) since there are finitely many convolutions and \(\int_{s_*}^\infty s^{-2}ds<\infty\). For the final term at innermost time \(v\), the \(j-2\) outer time integrals are at most \(v^{-(j-2)}/(j-2)!\). Together with \(v^{-2}\) and \(\tau_{p(v)}^{*j}=v^j P_v^{*j}\) the powers cancel.
By monotone convergence,
\begin{equation}\label{eq:43}
             \tau_c(x)\le C e^{-c|x|}
                   +C\int_{s_*}^\infty (J^{*(j-1)}*P_v^{*j})(x)\,dv .
\end{equation}
At \(|x|>2j\) apply~\eqref{eq:42} at each shifted point and split at \(v=|x|^{2/b_0}\). Taking \(mb_0>D-1\) bounds both integrals by \(C|x|^{-2(D-1)/b_0}\). Enlarging the constant on the finite remaining ball proves~\eqref{eq:41}.

\subsection{The sharp cutoff}

By Section~\ref{sec:localization} the second moment is comparable to \(s\) and \(M_4=O(s^2)\). Thus
\[
          1-h_s(k)\ge |k|^2 M_2/(2d)-|k|^4 M_4/24 .
\]
For a sufficiently small fixed \(a_0>0\), this gives \(h_{s_0}(k)\le1-\delta_0\) with fixed \(\delta_0>0\) at \(s_0=a_0/|k|^2\) whenever \(s_0\) is sufficiently large.
By~\eqref{eq:30}, \eqref{eq:factorization}, for every fixed \(0<\delta<1-\delta_0\) and all sufficiently large times, the \(u\)-derivative is uniformly negative, bounded away from zero, whenever \(\delta\le h_s(k)\le1-\delta_0\). Thus after a bounded additional \(u\)-time it is below \(\delta\) and stays below it.
The frequencies with \(s_0\) smaller than the fixed threshold lie away from zero and were already treated after~\eqref{eq:34}.
Including \(k=0\) gives the sharp cutoff
\begin{equation}\label{eq:cutoff}
                      h_s(k)\ge\delta \ \Longrightarrow\,
                      |k|\le C_\delta s^{-1/2}.
\end{equation}
Use~\eqref{eq:cutoff} with \(\delta\le r/2\) in~\eqref{eq:36} to get \(I_j=O_j(s^{-d/2})\) for all integers \(j>d\), exactly as for~\eqref{eq:37}.

Taking \(D=d/2,\ b_0=1\) in~\eqref{eq:41} proves~\eqref{eq:A}.
Conversely~\eqref{eq:A} implies~\eqref{eq:T} by the power convolution bound of Section~\ref{sec:fourier}, first with exponents \(2,2\), then \(4,2\). This proves the equivalence and~\eqref{eq:diffusivity} in Theorem~\ref{th:lattice}.

\begin{corollary}[Uniformity in frequency]\label{cor:uniform}
For some \(\ell,b>0\), uniformly over tests of modulus at most one with \(L\le s^\ell\),
\begin{equation}\label{eq:44a}
   \sup_k E_\mu\left|\frac1{|A|}\sum_{x\in A} e^{ik\cdot x}(a_x-m_s)\right|^2
         +\sup_k|\widehat\Pi_s(k)-h_s(k)^2|\le C s^{-b}.
\end{equation}
\end{corollary}
\begin{proof}
Indeed~\eqref{eq:27} and~\eqref{eq:29} control the full centered second moment on \(|k|\le s^{-1/4}\) under~\eqref{eq:power-saving}, and~\eqref{eq:power-error} holds there.
For \(|k|>s^{-1/4}\), \eqref{eq:cutoff} gives \(h_v(k)\le1/2\) throughout \(s^{3/4}\le v\le s\) for large \(s\). Apply~\eqref{eq:25} on that interval with center frozen at \(m_s\), and also with test 1.
By~\eqref{eq:power-saving}, \(\epsilon_L(v)\) is bounded by a negative power of \(s\) there after decreasing \(\ell\). We obtain power bounds for the centered second moment and \(h_s(k)\). Now use~\eqref{eq:34} with the same radius choice in the factorization following it.
This gives \(\widehat\Pi_s=\widehat J h_s^2+O(s^{-b})\) uniformly, and the bound on \(h_s\) removes \(\widehat J\) at the remaining frequencies.
\end{proof}

\section{Lattice amplitudes and size-biased moments}\label{sec:amplitudes}

The contact estimate also gives direct control of both constants needed in the torus limit. For each fixed integer \(i\ge0\), write
\[
    W_A=|A|/s^2,\qquad L_i(s)=E_\mu W_A^i
                    =s^{-(2i+1)}E_p|C(0)|^{i+1}.
\]

\begin{proposition}[Lattice amplitudes]\label{prop:amplitudes}
Under~\eqref{eq:T} there are \(C_\chi,\rho\in(0,\infty)\) and \(b>0\) such that
\begin{equation}\label{eq:amplitudes}
   \begin{aligned}
         (p_c-p)s&=C_\chi+O(s^{-b}),\\
         L_i(s)&=(2i-1)!!\,\rho^i+O_i(s^{-b})\qquad (i\ge1).
   \end{aligned}
\end{equation}
In particular the size of the cluster under \(\mu\), divided by \(s^2\), converges in law and moments to \(\rho Z^2\) for standard normal \(Z\).
\end{proposition}

\begin{proof}
The tree bound \(E_p|C(0)|^h\le C_h s^{2h-1}\) for each integer \(h\ge1\) follows by spanning the root and \(h\) marks by a tree in the open cluster.
Erase unmarked leaves and suppress unmarked degree-two vertices.
There are at most \(h-1\) remaining unmarked vertices, all of degree at least three.
Split along the at most \(2h-1\) edge-disjoint paths, apply BK, and sum over marks and branch locations by removing leaves.
Coinciding marks can be treated by identifying them.
Thus all \(L_i\) are bounded for fixed \(i\).

First the instantaneous function \(g_A\) of Section~\ref{sec:deletion} satisfies \(e_s=O(s^{-b})\) for some \(b>0\). Indeed, at each \(x\) average the deletion tests of Section~\ref{sec:fourier} with \(f=1\) over signed unit vectors.
The cluster average of the resulting untruncated statistic is exactly \(g_A\). Replace the deleted cluster at \(x\) by its radius-\(L\) restriction.
By~\eqref{eq:34} and its power bound, the mean absolute change of the cluster average under \(\mu\) is \(O(L^{-\beta})\) by rerooting.
This also bounds the mean square change up to a constant by boundedness.
The variance of the truncated average is bounded by~\eqref{eq:29}.
Choosing \(L=\lfloor s^\ell\rfloor\) with sufficiently small \(\ell>0\) proves the claim.
All uses of~\eqref{eq:29} freeze the function, including its external parameter \(s\), before applying that estimate.

Dropping the negative term in the second derivative calculation and bounding the exterior triple sum by its independent version gives \(\dot R\le 2s e_s^2\). Thus~\eqref{eq:variance}, \eqref{eq:power-saving} imply \(|\partial_u R|\le C(e_s^2+G/s)=O(s^{-b})\), decreasing \(b\) as needed.
Hence \(R=R_\infty+O(s^{-b})\). Integrating \(d(1/s)/dt=-R\) gives the first line of~\eqref{eq:amplitudes} with \(C_\chi=(1-p_c)/(\Delta R_\infty)\), taking \(b\le1\).

We next prove, for fixed nonnegative integers \(i,j\),
\begin{equation}\label{eq:46}
               E_\nu W_A^i W_B^j= R L_i L_j+O_{i,j}(s^{-b}).
\end{equation}
At a vertex \(x\) and for a fixed deleted set \(F\) define
\[
   H_j(F,x)=s^{-2j-1}\sum_e J(e)\, E^F |C(x+e)|^{j+1}.
\]
This is bounded by a constant depending only on \(j\), by the tree bound.
For \(F=C(x)\), replacing \(F\) by its local restriction \(F_L\) changes \(H_j\) by \(O_j(L^{-\beta/2})\) in mean under the tilted law at \(x\). To check this, couple the two fresh clusters, of sizes \(D\le D'\), by deleting more vertices.
Then
\[
   \frac{E[(D')^{j+1}-D^{j+1}]}{s^{2j+1}}
   \le (j+1)\left(\frac{E(D'-D)}s\right)^{1/2}
              \left(\frac{E(D')^{2j+1}}{s^{4j+1}}\right)^{1/2}.
\]
Here expectation includes the tilted original cluster and the fresh sample.
Use~\eqref{eq:34} and the tree bound.
As for \(g_A\), \eqref{eq:29}, rerooting and boundedness now show that the cluster average
\[
                    U_j(A)=|A|^{-1}\sum_{x\in A}H_j(A,x)
\]
has standard deviation \(O_j(s^{-b})\) under \(\mu\). The power can be taken the same for every fixed \(j\), since the radius choices, the truncation exponent and~\eqref{eq:29} are independent of \(j\) after rescaling the test by a constant.
By conditioning and rerooting,
\[
        E_\nu W_A^i W_B^j=E_\mu[W_A^i U_j(A)],\qquad
        E_\mu U_j(A)=E_\nu W_B^j=E_\mu[g_A W_A^j].
\]
Cauchy--Schwarz with the bounded \(L_{2i},L_{2j}\) proves~\eqref{eq:46}.

The per-site expectation of \(\sum_A |A|^{i+2}\) equals \(s^{2i+1}L_i\). Expanding the change on a merger and converting to \(u\)-time yields the exact identity
\[
   \partial_u L_i=-(2i+1)L_i+\frac{1}{2R}
           \sum_{a=1}^{i+1}\binom{i+2}{a}E_\nu W_A^{a-1}W_B^{i+1-a}.
\]
The factor \(1/2\) counts each unordered merger once. For \(i=1\) this gives exactly
\[
   R\,\partial_u L_1=3\operatorname{Cov}_\mu(g_A,W_A).
\]
Since \(E_\mu W_A^2\) is bounded and \(e_s=O(s^{-b})\), we have \(|\partial_u L_1|\le C s^{-b}\). This is absolutely integrable in \(u=\log s\), proving convergence with power error to a finite \(\rho\). The earlier estimate \(\int e_s^2\,du<\infty\) alone would be insufficient.
By~\eqref{eq:size-tail}, \(\mu(|A|\le\eta s^2)\le C\sqrt\eta\), so \(\rho>0\). For \(i\ge2\) the two endpoint terms give
\[
          \partial_u L_i=-(i-1)L_i+
              \tfrac12\sum_{a=2}^{i}\binom{i+2}{a}L_{a-1}L_{i+1-a}
              +O_i(s^{-b}).
\]
Choose \(0<b<1\). Induction and the integrating factor \(e^{(i-1)u}\) give~\eqref{eq:amplitudes}. For the limiting constants, the identity
\[
     \frac12\sum_{a=2}^{i}\binom{i+2}{a}(2a-3)!!(2i+1-2a)!!
                           =(i-1)(2i-1)!!
\]
follows by extracting the coefficient of \(z^{i+2}\) from
\((1-\sqrt{1-2z}-z)^2/2\). The limiting law is determined by its moments since its moment generating function is finite near zero.
This proves Proposition~\ref{prop:amplitudes}.
\end{proof}

There is also a spatial limit at the scale \(\sqrt s\). Locally uniformly for \(q\in\mathbb{R}^d\), for some \(b'>0\),
\begin{equation}\label{eq:47}
        h_s(q/\sqrt s)=\left(1+\frac{D_*|q|^2}{2d}\right)^{-1}
                            +O(s^{-b'}).
\end{equation}
Indeed take \(v=s^{1-\lambda}\) with \(\lambda>0\) small. By~\eqref{eq:diffusivity} and the fourth moment bound, with \(a=D_*|q|^2/(2d)\),
\(h_v(q/\sqrt s)=1-a s^{-\lambda}+O(s^{-\lambda}v^{-\zeta_0}+s^{-2\lambda})\)
using the exponent of Section~\ref{sec:localization}.
Along \([v,s]\) in susceptibility the error from~\eqref{eq:power-error} is \(O(v^{-b})\) for the exponent \(b\) there.
The drift \(x^2-x\) is 1-Lipschitz on \([0,1]\). Its exact forward flow for time \(\lambda\log s\) is \(x/(x+(1-x)s^\lambda)\). Gronwall bounds the error in using this flow by \(O(s^\lambda v^{-b})\), a negative power if \(\lambda<b/(1+b)\). Substituting the initial estimate proves~\eqref{eq:47}.

\section{The spatial local limit}\label{sec:local-limit}

Set \(a=D_* /(2d)>0\) and
\[
   K_t(w)=(4\pi a t)^{-d/2}\exp(-|w|^2/(4at)),\qquad
   g(w)=\int_0^\infty e^{-t}K_t(w)\,dt .
\]
The Fourier transform of \(g\) is \((1+a|q|^2)^{-1}\) by Gaussian integration.
Thus~\eqref{eq:47} gives weak convergence of \(X/\sqrt s\) to \(g\). For clarity, convergence of characteristic functions to a specified law here and below can be tested first against smooth compactly supported functions by Fourier inversion and dominated convergence.
The transforms of such tests are integrable by repeated integration by parts.
The scaled second moments are uniformly bounded by~\eqref{eq:diffusivity}, \eqref{eq:30}, so cutting off tails and approximating on a compact set gives convergence on bounded continuous tests.
Here convolutions of continuum densities use Lebesgue measure.
The following estimate includes the critical asymptotic.

\begin{proposition}[Uniform spatial limit]\label{prop:limit}
Under~\eqref{eq:T}, uniformly for \(s_*\le s\le\infty\), with \(s=\infty\) denoting criticality,
\begin{equation}\label{eq:local-limit}
             \tau_{p(s)}(x)=\int_0^\infty e^{-t/s}K_t(x)\,dt
                                        +o(|x|^{2-d})\quad(|x|\to\infty).
\end{equation}
For every fixed integer \(N\ge1\) and \(1\le j\le3\),
\begin{equation}\label{eq:decay}
   \tau_{p(s)}^{*j}(x)\le C_N(1+|x|)^{2j-d}
                          (1+|x|^2/s)^{-N}.
\end{equation}
\end{proposition}

\begin{proof}
For \(j=1\) keep the upper bound \(s\) on the innermost time in~\eqref{eq:43}, taking \(D=d/2,\ b_0=1\) in~\eqref{eq:42}.
For \(|x|^2>s\) use \(m>N+d/2\) there.
This gives~\eqref{eq:decay}, since the exponentially decreasing initial terms satisfy the same bound.
For \(j=2,3\) one displacement has length at least \(|x|/j\), so extract its tail factor and apply the power convolution bound of Section~\ref{sec:fourier} with exponents \(2\) and \(2(j-1)\) whose sum is \(<d\). In particular
\begin{equation}\label{eq:50}
   \sum_{|x|\le\eta\sqrt s} P_s(x)\le C(\eta^2+s^{-1}),\qquad
   \sup_{|x|\ge\eta\sqrt s} P_s(x)\le C_\eta s^{-d/2}
\end{equation}
for each \(0<\eta<1\). These bounds will handle the singularity at the origin.

\subsection{Translation continuity of marked laws}

Fix a local test \(a_x\) of radius \(L\) with \(|a_x|\le1\), independent of \(s\), and define
\[
               M_s^a(x)=s^{-1} E[a_0 \mathbf{1}_{\{0\leftrightarrow x\}}].
\]
The superscript here labels a test and is unrelated to the diffusion constant. For every sequence \(w_s\in\mathbb{Z}^d\) with \(|w_s|=o(\sqrt s)\),
\begin{equation}\label{eq:51}
                    \|M_s^a(\cdot+w_s)-M_s^a\|_1\longrightarrow0.
\end{equation}
We prove this first for the signed measure \(D_s^a=\partial_s(sM_s^a)\). In the merger calculation~\eqref{eq:6}, the extra change due to changing the test contributes \(O_L(1/s)\) in \(\ell^1\). Indeed only \(O(L^d)\) edges affect the test at zero and the expected number of targets after forcing one open is at most \(s/p_*\), before division by \(Rs^2\). For the main term translate each oriented joining edge to \((0,e)\), as in~\eqref{eq:6}.
The first target \(v\in A\) now carries \(a_v\). Expose \(A\), and in the exterior connectivity replace \(A\) by its restriction \(A_H\) to the box of radius \(H\) about zero.
The error in \(\ell^1\) is at most \(1/r\) times the bound~\eqref{eq:34} averaged over \(e\), which tends uniformly to zero as \(H\to\infty\). For each fixed \(H\) the resulting expression is
\begin{equation}\label{eq:52}
         R^{-1}\sum_{e,F}J(e)\,(\check m_{F,s}*n_{F,e,s})(x),\qquad
         \begin{cases}
         m_{F,s}(v)=s^{-1}E[\mathbf{1}_{\{A_H=F\}}\mathbf{1}_{\{v\in A\}}a_v],\\
         n_{F,e,s}(y)=s^{-1}\tau^F(e,y).
         \end{cases}
\end{equation}
Here \(F\) ranges over finitely many vertex sets and \(\check m(v)=m(-v)\). In particular \(|m_{F,s}|\le P_s\), \(0\le n_{F,e,s}\le P_s(\cdot-e)\).

For fixed \(F,e\), \(|\widehat n_{F,e,s}(k)|\le C_F\sqrt{h_s(k)}\). If \(e\in F\) this is trivial.
Otherwise condition on the cylinder that every bond touching \(F\) is closed.
Its probability is bounded away from zero since \(p_c<1\). The conditional characteristic sum is the expectation, under the size tilt at \(e\), of the cluster phase average times this cylinder indicator divided by its ordinary probability.
Cauchy--Schwarz and~\eqref{eq:phase} give the assertion.
Consequently by~\eqref{eq:cutoff},
\begin{equation}\label{eq:53}
          \lim_{B\to\infty}\limsup_{s\to\infty}
                  \sup_{|k|>B/\sqrt s}|\widehat n_{F,e,s}(k)|=0.
\end{equation}

To prove translation continuity for one term of~\eqref{eq:52}, discard \(|v|\le\eta\sqrt s\) in its first factor at \(\ell^1\) cost \(O(\eta^2+s^{-1})\). The retained first factor has squared \(\ell^2\) norm at most \(C_\eta s^{-d/2}\) by~\eqref{eq:50}.
By Parseval the squared \(\ell^2\) norm of the translation difference of the retained convolution is bounded by
\[
   C_\eta s^{-d/2}\left(B^2|w_s|^2/s+
                       4\sup_{|k|>B/\sqrt s}|\widehat n_{F,e,s}(k)|^2\right).
\]
On a ball of radius \(M\sqrt s\), Cauchy--Schwarz gives an \(\ell^1\) bound tending to zero by first taking \(s\to\infty\) and then \(B\to\infty\). Outside this ball both tails cost \(O(M^{-2})\) for large \(s\) by domination by translates of \(P_s*P_s\) and \(M_2=O(s)\). Let \(M\to\infty\), then \(\eta\downarrow0\). Summing at fixed \(H\), then removing the truncation, proves~\eqref{eq:51} for \(D_s^a\). Also \(\sup_s\|D_s^a\|_1<\infty\) by the untruncated formula.
Integrate \(D_v^a\) from \(s_*\) to \(s\) and divide by \(s\). The part \(v\le\delta s\) costs \(O_L(\delta)\) in the limit.
On \([\delta s,s]\) the difference tends uniformly to zero by the just proved sequential statement at \(v\). This proves~\eqref{eq:51}.

\subsection{Pointwise control of the derivative}

When the test in~\eqref{eq:52} is 1, each first factor is itself \(M_s^a\) for the fixed local test \(a_0=\mathbf{1}_{\{A_H=F\}}\). Thus~\eqref{eq:51} applies.
For \(|x|\ge c\sqrt s\) and \(|w_s|=o(\sqrt s)\), the difference at \(x+w_s,x\) of such a convolution, multiplied by \(s^{d/2}\), tends to zero uniformly in \(x\). In fact split the second argument \(y\) at \(|y-e|=\eta\sqrt s\), with \(0<\eta<c/4\). On the inner ball both first factors have modulus at most \(C_c s^{-d/2}\), and the second has mass \(O(\eta^2+s^{-1})\). Off the ball use~\eqref{eq:50} for the supremum of the second factor and~\eqref{eq:51} on the first.
Send \(\eta\) to zero.

We must strengthen the truncation error for this application.
For fixed \(c>0\), its supremum on \(|x|\ge c\sqrt s\), multiplied by \(s^{d/2}\), tends to zero as \(s\to\infty\) followed by \(H\to\infty\). Indeed use~\eqref{eq:9} with displacement \(w-v=x\), and require \(y\in A\setminus A_H\). Let \(D_H(a,y)\) be the sum of the following two bounds for the arms \(0\to a\to y\). In the first product \(\tau(a)\tau(y-a)\) replace the first factor by the probability of a simple open path for that arm exiting the box, and in the second product do so for the second factor.
The arm events are increasing, so the tree argument and BK bound the error by
\begin{equation}\label{eq:54}
       \frac{1}{r s^2}\sum_e J(e)\sum_{a,y}
            D_H(a,y)\tau(y-e)\tau^{*2}(x+a-y).
\end{equation}
For \(|y-a|\le |x|/2\), the last factor is at most \(C |x|^{4-d}\). Just as in~\eqref{eq:34}, \(\sum_{a,y}D_H(a,y)\tau(y-e)=o_H(1)\) uniformly in \(s\). For \(|v|=|y-a|>|x|/2\), drop the restriction on the arms and sum over \(a\). The resulting factor \(2\tau(v)\tau^{*2}(v-e)\) is at most \(C|x|^{6-2d}\) by~\eqref{eq:decay} for large \(|x|\). The remaining \(\tau^{*2}(x-v)\) sums to \(s^2\). Thus the scaled error in~\eqref{eq:54} is \(O_c(o_H(1)+s^{3-d/2})\), as required.

Taking \(a_x=1\) gives \(D_s^a=\Pi_s\). It follows that \(s^{d/2}\Pi_s(x)\) is asymptotically equicontinuous in \(x/\sqrt s\) on compact annuli.
It is also bounded there by~\eqref{eq:30}, \eqref{eq:decay}.
By~\eqref{eq:factorization}, \eqref{eq:47} the rescaled probability laws converge weakly to the convolution density
\[
                          (g*g)(w)=\int_0^\infty t e^{-t}K_t(w)\,dt,
\]
continuous off zero. Consequently
\begin{equation}\label{eq:local-derivative}
            s^{d/2}\Pi_s(x)=(g*g)(x/\sqrt s)+o(1)
\end{equation}
uniformly on compact annuli in the scaled variable.
Indeed a sequence violating this has a subsequence of scaled points converging to a nonzero point.
Equicontinuity would preserve a signed discrepancy on a fixed ball around that point, contradicting weak convergence by summing on the ball and using the Riemann sum for its volume.

Finally for \(r_x=|x|\) large, \eqref{eq:30}, \eqref{eq:decay} imply
\[
          \Pi_v(x)\le C_N v^{-2} r_x^{4-d}(1+r_x^2/v)^{-N}.
\]
The continuum density \(v^{-d/2}(g*g)(x/\sqrt v)\) obeys the same bound by the Gaussian integral above, changing variables \(t=r_x^2 u/v\) and using the exponential decay at small \(u\). Thus, on dividing the integral in \(v\) by \(r_x^{2-d}\) and substituting \(v=r_x^2 z\), the majorant \(C_N z^{-2}(1+1/z)^{-N}\) is integrable for \(N>1\). Equation~\eqref{eq:local-derivative} and dominated convergence permit replacing the derivative by that continuum density in the integral up to any upper endpoint \(s\), with uniform error \(o(r_x^{2-d})\). The fixed initial term is exponentially small and the continuum integral below \(s_*\) is negligible by the same bound.
By Tonelli and \(u=vt\),
\[
    \int_0^s v^{-d/2}(g*g)(x/\sqrt v)\,dv
         =\int_0^\infty K_u(x)\int_{u/s}^\infty e^{-t}\,dt\,du.
\]
This proves~\eqref{eq:local-limit}. In particular
\[
   \tau_c(x)\sim\frac{\Gamma_{\mathrm{Eu}}(d/2-1)}{4a\pi^{d/2}}|x|^{2-d},
\]
by substituting \(v=|x|^2/(4at)\) in the critical integral, where \(\Gamma_{\mathrm{Eu}}\) is Euler's gamma function.
\end{proof}

\subsection{An equivalent subcritical criterion}

\begin{corollary}[An integral criterion]\label{cor:integral}
Without assuming~\eqref{eq:T}, let \(p_t=1-e^{-t/\Delta}\) in this paragraph denote the bond probability at opening time \(t\), and set \(t_c=\infty\) if \(p_c=1\). Then
\begin{equation*}\tag{I}\label{eq:I}
   T_c(0)<\infty\quad\Longleftrightarrow\quad
   \int_0^{t_c} G(t)\,dt<\infty,\qquad
   G(t)=\tau_{p_t}^{*4}(0).
\end{equation*}
If \(t_c<\infty\), the integral criterion is equivalent to convergence of
\(\sum_{j\ge j_0}2^{-j}G(t_c-2^{-j})\), for any \(j_0\) with \(2^{-j_0}<t_c\). Under these equivalent conditions the orders as \(t\uparrow t_c\) are
\[
   G(t)\asymp
   \begin{cases}
   (t_c-t)^{-1/2},&d=7,\\
   \log(1/(t_c-t)),&d=8,\\
   1,&d\ge9.
   \end{cases}
\]
\end{corollary}

\begin{proof}
Necessity is~\eqref{eq:integrability}, with the compact subcritical part bounded by exponential decay.
Conversely, \eqref{eq:7} holds at each strictly subcritical parameter by the finite-set argument and the merger identity, independently of~\eqref{eq:T}.
Thus
\[
   0\le \frac{d}{dt}\tau_{p_t}^{*3}(0)
   \le 3(J*\tau_{p_t}^{*4})(0)\le 3G(t).
\]
Here the last inequality follows from~\eqref{eq:phase}, which also holds without~\eqref{eq:T}.
Integration and monotone convergence give the converse, since the initial triangle is one.
Monotonicity of \(G\) bounds the integral on each dyadic interval between its length times the two endpoint values, proving the series criterion.

For the orders, \(G(t)=\sum_x(\tau_p^{*2}(x))^2\). Use~\eqref{eq:decay} with \(j=2\). The sum on a dyadic shell of radius \(r\ge1\) is at most \(C_N r^{8-d}(1+r^2/s)^{-2N}\). Conversely~\eqref{eq:local-limit} gives \(\tau_p(x)\ge c|x|^{2-d}\) uniformly for sufficiently large \(|x|\le\sqrt s\), by restricting its integral to \([|x|^2,2|x|^2]\). In the convolution for \(x\) on this range, sum over lattice points in the ball of radius \(|x|/8\) about \(x/2\), increasing the lower cutoff on \(|x|\) if necessary.
This gives \(\tau_p^{*2}(x)\ge c|x|^{4-d}\). Summing the shells and including the origin proves the stated orders by \(s\asymp (t_c-t)^{-1}\).
\end{proof}

The three orders of \(G\) under sharp spatial asymptotics also appear in Blanc-Renaudie \cite[Proposition~1.3]{BR}.
The maximum in that square diagram is attained at zero by~\eqref{eq:phase}.
The equivalence~\eqref{eq:I} by itself gives no upper estimate on the integral in a new dimension.

\section{Projection and the subcritical plateau}\label{sec:projection}

Use representatives in \([-n/2,n/2)^d\), write \(V_n=n^d\), and set
\[
    U_j(x)=\sum_{m\in\mathbb{Z}^d}\tau^{*j}(x+nm),\qquad
    \tau_T(x)=P_{p,\mathbb{T}_{n,d}}(0\leftrightarrow x).
\]
Here \(s=\chi(p)<\infty\) always refers to the lattice, and \(U_j\) is the \(j\)-fold torus convolution of \(U_1\).

The loss estimate~\eqref{eq:projection} is the comparison of Hutchcroft, Michta and Slade \cite[Lemma~4.8, (4.32) in the preprint version]{HMS}, expressed using~\eqref{eq:decay}.
We give the exploration proof because we shall need the actual retained vertices for the local observations in Section~\ref{sec:entrance-data-2}.
The local limit will also identify the coefficient of the periodized term.

\begin{proposition}[Projection loss]\label{prop:loss}
Under~\eqref{eq:T}, uniformly for \(s_*\le s<\infty\) and all sufficiently large \(n\),
\begin{equation}\label{eq:projection}
   \begin{aligned}
    0\le U_1(x)-\tau_T(x)
        &\le C\,\frac{s}{V_n}\left[(1+|x|)^{6-d}+\frac{s^3}{V_n}\right],\\
    0\le s-\sum_x\tau_T(x)&\le C s^4/V_n .
   \end{aligned}
\end{equation}
If \(n^2/s\to0\) and \(s/V_n^{1/3}\to0\), then
\begin{equation}\label{eq:57}
         \tau_T(x)=\tau(x)+\frac{s}{V_n}
                       +o\big(\tau(x)+s/V_n\big)
\end{equation}
uniformly on the torus.
The error is \(o(s/V_n)\) on every sequence \(|x|\to\infty\). For \(n^2/s\to0\) the periodized lattice function \(U_1(x)\) has additive error \(o(s/V_n)\) uniformly, without the upper restriction on \(s\).
\end{proposition}

\begin{proof}
From~\eqref{eq:decay} for \(j=1,2,3\),
\begin{equation}\label{eq:58}
                      U_j(x)-\tau^{*j}(x)\le C s^j/V_n .
\end{equation}
Indeed \(|x+nm|\ge n|m|/2\) for \(m\ne0\). Sum in shells of \(|m|\), obtaining an upper bound \(C n^{2j-d}\sum_{l\ge1}l^{2j-1}(1+n^2 l^2/s)^{-N}\le C s^j/V_n\) for \(N>j\). For \(s\ge n^2\) split at \(l=\sqrt s/n\). For \(s<n^2\) the sum with its prefactor is at most \(C n^{2j-d}(s/n^2)^N\sum_{l\ge1}l^{2j-1-2N}\le C s^j/V_n\).

When \(n/\sqrt s\to0\), \eqref{eq:local-limit} on every annulus \(\eta\le |x+nm|/\sqrt s\le M\) gives
\[
                 \tau(x+nm)=s^{1-d/2}\big[g((x+nm)/\sqrt s)+o(1)\big].
\]
The shifted Riemann sums with mesh \(n/\sqrt s\) converge uniformly in the shift to the integral over that annulus.
This follows by uniform continuity away from its two boundary spheres, which have zero volume.
After multiplication by \(V_n/s\), the nonzero images below the annulus cost \(O(\eta^2)\) by the same shell estimate, and those above cost \(O_N(M^{2-2N})\) for \(M\ge2\) and \(s/n^2\) sufficiently large, by~\eqref{eq:decay}.
The central representative lies below the annulus eventually.
Since \(\int g=1\), this proves
\begin{equation}\label{eq:59}
                   U_1(x)-\tau(x)=(1+o(1))s/V_n
\end{equation}
uniformly.

To compare with the torus, grow an accepted set of lattice vertices starting at zero, with at most one vertex in each residue class.
Process the neighbors of each accepted vertex once in a queue.
When the neighbor has an unrepresented class, inspect the lattice bond and accept that neighbor if open.
Otherwise skip the bond.
The tested projected bonds are all distinct.
Indeed after a failed test a test in the reverse direction would have an already represented target.
The same orientation is processed at most once.
Lattice bonds tested this way are fresh.
This is the ordinary torus exploration with redundant tests skipped, hence the represented classes have the torus cluster law.
All accepted vertices belong to the full lattice cluster.
Its expected unaccepted count in class \(x\) is exactly \(U_1(x)-\tau_T(x)\).

Take an unaccepted lattice vertex \(w\) connected to zero.
On a simple open path to \(w\), let \(y\) be the first vertex after the \emph{last} accepted vertex on this path.
Its class has an accepted representative \(a\ne y\), since the algorithm would otherwise have accepted \(y\) upon inspecting that edge.
The discovery tree contains the path to \(a\) and the path to the predecessor of \(y\). With the edge entering \(y\), these form a tree to \(a,y\). Its edges are disjoint from the suffix \(y\to w\), which stays outside the accepted set.
Split this tree at \(b\). BK, summed over \(w\) in class \(x\), bounds the loss by
\begin{equation}\label{eq:60}
  \begin{aligned}
   &\sum_{b,y}\sum_{\substack{a\equiv y\pmod n\\a\ne y}}
    \tau(b)\tau(a-b)\tau(y-b)U_1(x-y)
     =\sum_{z\in\mathbb{T}_{n,d}} H(z)U_2(x-z),\\
   &\hspace{12mm}H(z)=
   \sum_{\substack{v,v'\equiv z\pmod n\\v\ne v'}}\tau(v)\tau(v').
  \end{aligned}
\end{equation}
For the identity put \(z\equiv y-b\). At least one of the two representatives in each summand of \(H\) is noncentral, so \(H(z)\le 2U_1(z)(U_1(z)-\tau(z))\le C(s/V_n)U_1(z)\) by~\eqref{eq:58}.
The loss is at most \(C(s/V_n)U_3(x)\). Apply~\eqref{eq:decay}, \eqref{eq:58} and \(\sum_x U_3(x)=s^3\) to prove both assertions in~\eqref{eq:projection}.

Now~\eqref{eq:59} and~\eqref{eq:projection} give the asserted additive estimate when \(|x|\to\infty\) and \(s^3/V_n\to0\). For bounded \(|x|\), the lattice term is bounded away from zero by a fixed path and \(s/V_n\to0\). These two cases prove the uniform relative form~\eqref{eq:57} by taking subsequences.
\end{proof}

In particular at a deterministic susceptibility entrance \(s=V_n^{1/3}/K\) with \(K>1\) fixed, \eqref{eq:projection} gives
\[
        0\le 1-\chi_T(p)/s\le C/K^3,\qquad
        \limsup_{n\to\infty}\left|V_n^{1/3}/\chi_T(p)-K\right|\le C'/K^2
\]
for all sufficiently large \(K\), where \(\chi_T=\sum_x\tau_T(x)\). The second inequality follows by taking the reciprocal in the first.
In particular~\eqref{eq:projection} keeps the finite-\(K\) projection error separate from the \(o(1)\) in~\eqref{eq:59}.
The estimate does not identify a fixed-window torus plateau with the uncorrected lattice periodization.

\section{Local observations in a cluster with three marks}\label{sec:marks}

The purpose of the third mark is to produce the mass weight needed in the second moment of contacts.
We first work on the lattice.
A cylinder is a bounded function of finitely many bond states.
Subscripts on tests indicate translations, and the tests in this section have modulus at most one.
A local cluster test is as defined before~\eqref{eq:14}.
Write \(B_L=[-L,L]^d\cap\mathbb{Z}^d\), \(A=C(0)\), \(A_L=C^{\mathrm{in}\,B_L}(0)\) for the cluster using only the induced box, and \(W_A=|A|/s^2\).

\subsection{Local laws and the Fourier estimate}\label{sec:marks-1}

For every fixed local cluster test \(a\),
\begin{equation}\label{eq:61}
   \pi(a)=\lim_{s\to\infty}E_\mu a_0,\qquad
   \sup_k E_\mu\left|\frac{1}{|A|}\sum_{x\in A} e^{ik\cdot x}
                     (a_x-\pi(a))\right|^2\longrightarrow0.
\end{equation}
Indeed~\eqref{eq:24} and~\eqref{eq:29} give integrability of the derivative of the mean in log susceptibility.
Replacing the instantaneous mean in~\eqref{eq:44a} by its limit gives~\eqref{eq:61}.
In particular~\eqref{eq:phase}, \eqref{eq:cutoff} and~\eqref{eq:61} imply
\begin{equation}\label{eq:62}
   \lim_{B\to\infty}\limsup_{s\to\infty}
   \sup_{|k|>B/\sqrt s}
   E_\mu\left|\frac{1}{|A|}\sum_{x\in A} e^{ik\cdot x}a_x\right|^2=0.
\end{equation}

We give the precise extension to arbitrary cylinders. For every fixed \(y\),
\begin{equation}\label{eq:63}
   \lim_{L\to\infty}\sup_{p_*\le p<p_c}
   s^{-1} E_p[|A|\mathbf{1}_{\{\text{a simple open path from 0 to }y
                                \text{ exits }B_L\}}]=0 .
\end{equation}
Attach a free mark by a disjoint branch to such a path at \(z\), with an empty branch if the mark lies on the path.
After summing the mark, split the path at \(z\) and apply BK, requiring one of the two arms to leave the box.
For fixed endpoints the critical probability of such an arm tends to zero by critical finiteness.
The majorant \(2\tau_c(z)\tau_c(y-z)\) is summable.
This proves~\eqref{eq:63}, uniformly also for induced deletions with the same normalization.

For a cylinder \(a_0\), condition on the full vertex set and open subgraph of \(A\). All incident states are then known.
Integrate every other tested bit independently with probability \(p\). This conditional expectation is approximated by a fixed local cluster test as follows.
In a box containing the tested endpoints, use the cluster in the box to decide incidence, and integrate the remaining bits with probability \(p_c\). By~\eqref{eq:63} the mean absolute error under \(\mu\) tends to zero as \(s\to\infty\) followed by the box radius tending to infinity.
Indeed a wrong decision requires a missed connection to one of finitely many endpoints.
The change of parameter costs at most the number of tested bits times \(|p-p_c|\). This proves existence of \(\pi(a)=\lim E_\mu a_0\) for cylinders by approximation.

For two cylinders at 0 and a mark \(x\in A\), conditional expectations multiply whenever the two sets of tested edges are disjoint.
The exceptional displacements form a fixed finite set.
Their mass is \(O(1/s)\) under the marked law of~\eqref{eq:phase} and under that law multiplied by \(W_A\), since \(E_p|A|=s\). The approximation error at the second endpoint equals the one at the first after rerooting for the corresponding test.
In the presence of \(W_A\) use Cauchy--Schwarz, boundedness and \(E_\mu W_A^2=O(1)\). These statements are bounds in total variation of the measures on displacements.

For example, for any cylinders \(a,b\), uniformly in \(k\),
\begin{equation}\label{eq:64}
   E_\mu[a_0 e^{ik\cdot X} b_X]=\pi(a)\pi(b)h_s(k)+o(1).
\end{equation}
For cluster tests reroot to express the left side as the expectation of the product of their two phase averages with frequencies \(-k,k\), respectively.
Apply~\eqref{eq:61}, then the preceding approximation for cylinders.
In particular a nonzero limiting frequency has vanishing transform by~\eqref{eq:cutoff}.
The same proof at \(k=0\) with the weight \(W_A\), using~\eqref{eq:amplitudes}, gives
\begin{equation}\label{eq:65}
   s^{-3}E_p\left[|A|\sum_{x\in A}a_0 b_x\right]
          \longrightarrow \rho\,\pi(a)\pi(b).
\end{equation}

\subsection{Spatial regularity for three marks}\label{sec:marks-2}

Define
\[
   H_s^{a,b}(x)=s^{-3} E_p[|A|\mathbf{1}_{\{x\in A\}}a_0 b_x].
\]
Write \(\mathcal{T}_w f(x)=f(x+w)\). We will show
\begin{equation}\label{eq:66}
   \|(\mathcal{T}_w-I)H_s^{a,b}\|_1\longrightarrow0
   \quad\text{whenever } |w|=o(\sqrt s),\quad s\to\infty.
\end{equation}
The norm of a signed or complex measure here is the sum of absolute masses.
By the total variation approximation just proved, it suffices to treat fixed local cluster tests of radius \(L\). Suppress \(a,b\) on \(H_s\). In the following derivative the tests are fixed.

For clusters \(A,B\) in absolute coordinates let
\[
   D_{AB}(x)=\sum_{v\in A,y\in B}a_v b_y \mathbf{1}_{\{y-v=x\}}.
\]
Then \(s^3H_s\) is the expected per-site sum of \(|A|D_{AA}\) over clusters. Holding tests at their pre-opening values, the increment on merging \(A,B\) is exactly
\[
   |B|D_{AA}+|A|D_{BB}+(|A|+|B|)(D_{AB}+D_{BA}).
\]
The contribution from changes of the tests has \(\ell^1\) norm at most \(C_L s^3\) per unit volume and unit \(t\)-time.
For each changed test at most the square of its post-opening cluster size times a constant is charged.
There are \(O_L(1)\) candidate sites per edge, and forcing the edge costs at most \(p_*^{-1}\) in density.
Use the second-moment tree bound of Section~\ref{sec:amplitudes}.
The argument includes openings within a cluster.

The first two terms, summed over unordered pairs with their rates, have expectation per site
\[
   s E_p\left[g_A |A|\mathbf{1}_{\{x\in A\}}a_0 b_x\right].
\]
Indeed summing the outside mass times its rate conditional on \(A\) gives \(F_A=s|A|g_A\), and rooting the first site of \(D_{AA}\) accounts for the per-site normalization.
Replacing \(g_A\) by \(R\) costs at most \(s^4 E_\mu[W_A|g_A-R|]=o(s^4)\) in norm, by Section~\ref{sec:amplitudes}.
For the other terms define
\[
   B_s(x)=s^{-4}\sum_e J(e)
   E_p[\mathbf{1}_{\{A\ne B\}}(|A|+|B|)D_{AB}(x)],\qquad A=C(0),\ B=C(e).
\]
The two possible directions are included in this sum over oriented joining edges. Since \(du/dt=Rs\), the derivative is
\begin{equation}\label{eq:67}
   \partial_u H_s=-2H_s+R^{-1} B_s+\mathcal{E}_s,\qquad
                        \|\mathcal{E}_s\|_1=o(1).
\end{equation}
In particular the coefficient \(-2\) includes the gain from the first two terms of the increment and the derivative of \(s^{-3}\). The differentiations hold in \(\ell^1\) by the truncation in Section~\ref{sec:preliminaries}, since the total absolute increments have polynomial cluster bounds.

We show that \(B_s\) has the translation property~\eqref{eq:66}.
For the \(|B|\) term interchange the clusters, interchange the tests, reflect displacement and translate the joining edge.
Thus we need only the \(|A|\) term.
Fix the edge direction \(e\), expose \(A\), and use a fresh sample off \(A\) for the other cluster.
Let \(F=A_H\) be the restricted component in \(B_H\), \(H>L+1\). Replace the deletion \(A\) by \(F\) in the fresh sample.
Couple the fresh clusters \(B^-\subset B^+\) by using the same bonds, with deletions \(A,F\), respectively.
The total cost of new marks, disregarding their tests, is at most
\[
   E_\mu\left[ W_A\frac{E[|B^+|-|B^-|\mid A]}s\right].
\]
The fraction lies in \([0,1]\) and its mean under \(\mu\) tends uniformly to zero as \(H\to\infty\) by~\eqref{eq:34}.
Use Cauchy--Schwarz and~\eqref{eq:amplitudes}.
At a retained mark \(y\), the local test in the second sample agrees unless \(y\) lies within sup distance \(L\) of \(A\). The error is at most \(2 E_\mu[W_A Z(A)]\), where
\[
   Z(A)=s^{-1}\sum_{y:\operatorname{dist}_\infty(y,A)\le L}\tau(y-e)
   \le1,\qquad E_\mu Z(A)\le C_L/s
\]
by~\eqref{eq:5} and the bounded shifted triangle.
This cost tends to zero by the same argument.
In the original exterior the local cluster test computed off \(A\) is exact since all crossing bonds are closed.

At fixed \(H\) the resulting finite sum over possible sets \(F\) consists of convolutions \(\check m_F*n_F\) with \(\check m_F(v)=m_F(-v)\) and
\[
   m_F(v)=s^{-3}E_p[|A|\mathbf{1}_{\{A_H=F,\ v\in A\}}a_v],\qquad
   n_F(y)=s^{-1}E_p[\mathbf{1}_{\{y\in C_F(e)\}} b_y^{F}].
\]
The superscript on the second test means that the cluster test is evaluated off \(F\). We have \(|m_F|\le P_s*P_s\) by the tree bound and \(|n_F|\le P_s(\cdot-e)\). If \(e\in F\) the second factor vanishes.
Otherwise condition on all bonds incident to \(F\) being closed.
The conditioning probability is bounded below for fixed \(F\), and the cluster at \(e\) then has the deleted law.
Hence \(|\widehat n_F(k)|\) is bounded by a fixed constant times the square root of the expectation in~\eqref{eq:62} for \(b\), by Cauchy--Schwarz under the tilt at \(e\). This gives~\eqref{eq:53} for \(n_F\).

For clarity, by~\eqref{eq:decay} the mass of \(|m_F|\) on \(|v|\le\eta\sqrt s\) is \(O(\eta^4+s^{-2})\) and its supremum off that ball is at most \(C_\eta s^{-d/2}\). Discard the inner ball.
For the retained convolution the squared \(\ell^2\) translation error is at most
\[
   C_\eta s^{-d/2}
   \left(B^2|w|^2/s+4\sup_{|k|>B/\sqrt s}|\widehat n_F(k)|^2\right)
\]
by Parseval.
On \(|x|\le M\sqrt s\) apply Cauchy--Schwarz.
Outside, domination by a translate of \(P_s^{*3}\) and \(M_2=O(s)\) gives a tail \(O(M^{-2})\) for both translates for large \(s\). Let \(s\to\infty\), then \(B,M\to\infty\), then \(\eta\downarrow0\). Sum at fixed \(H\), then remove the truncation.
This proves~\eqref{eq:66} for \(B_s\).

Finally integrate~\eqref{eq:67} in \(u\) over the last \(l\) units of log susceptibility.
The initial term contributes at most \(C e^{-2l}\) to the translation difference, by~\eqref{eq:amplitudes}.
For fixed \(l\), the shifts are \(o(\sqrt v)\) uniformly in susceptibilities \(s e^{-l}\le v\le s\). The proved translation bound for \(B_v\) therefore holds uniformly on that interval by the sequential criterion.
Use \(R\ge r\) and the error bound in~\eqref{eq:67}, then send \(l\to\infty\). This proves~\eqref{eq:66}.

\subsection{Projection}\label{sec:marks-3}

A bar denotes summing a lattice measure over each residue modulo \(n\), and \(\mathcal{U}_n\) is the uniform probability on the torus.
By~\eqref{eq:65}--\eqref{eq:66}, whenever \(n/\sqrt s\to0\),
\begin{equation}\label{eq:68}
   \|\overline{H_s^{a,b}}-\rho\pi(a)\pi(b)\mathcal{U}_n\|_1\to0 .
\end{equation}
Indeed the average of all torus translates of the projection is exactly its mass times \(\mathcal{U}_n\). Projection contracts \(\ell^1\), and every shift has a representative of norm at most \(\sqrt d\,n\), so the maximum translation error tends to zero.
This argument uses the size-weighted law of the two marked sites.
The one-mark plateau alone would not give~\eqref{eq:68}.

\subsection{The law without the third mark}\label{sec:marks-4}

For fixed cylinders let \(M_s^{a,b}(x)=s^{-1}E_p[a_0 \mathbf{1}_{\{x\in A\}} b_x]\). Then
\begin{equation}\label{eq:68a}
  \begin{aligned}
   \|(\mathcal{T}_w-I)M_s^{a,b}\|_1 &\longrightarrow0
       &&\quad (|w|=o(\sqrt{s})),\\
   \|\overline{M_s^{a,b}}-\pi(a)\pi(b)\mathcal{U}_n\|_1 &\longrightarrow0
       &&\quad (n=o(\sqrt s)).
  \end{aligned}
\end{equation}
To see this, reduce to local cluster tests by Section~\ref{sec:marks-1}. In the derivative \(\partial_s(sM_s^{a,b})\) the merger term is
\[
   (R s^2)^{-1}\sum_e J(e)
   E[\mathbf{1}_{\{A\ne B\}}D_{AB}(x)],\qquad B=C(e).
\]
Each changed test costs at most twice its post-opening cluster size in the absolute sum over displacements.
The test changes thus cost \(O_L(1/s)\) after normalization by \(Rs^2\). Use the same deletion \(F=A_H\) as in Section~\ref{sec:marks-2}.
The two errors are now bounded by \(r^{-1}\) times~\eqref{eq:34} and \(2 r^{-1}E_\mu Z(A)\). The resulting terms are \(R^{-1}J(e)\check m_F*n_F\) with the same \(n_F\) and
\[
   m_F(v)=s^{-1}E_p[\mathbf{1}_{\{A_H=F,\ v\in A\}}a_v],\qquad |m_F|\le P_s .
\]
Thus~\eqref{eq:62} gives the frequency bound~\eqref{eq:53} for \(n_F\). The Parseval argument for~\eqref{eq:52}, with~\eqref{eq:50} for the discarded part of \(m_F\), proves translation continuity of the derivative.
Its norm is uniformly bounded by the merger formula and the bound on changes of tests.
Integration as in~\eqref{eq:51} gives the first assertion.
Use~\eqref{eq:64} at zero and the averaging argument for~\eqref{eq:68} to get the second.

\subsection{Pointwise independence at the two endpoints}\label{sec:marks-5}

\begin{proposition}[Two marked endpoints]\label{prop:endpoints}
Assume~\eqref{eq:T}. For any two fixed bond cylinders \(a,b\) of modulus at most one,
\begin{equation}\label{eq:endpoints}
   \sup_{p_*\le p\le p_c}
   \left|E_p[a_0 \mathbf{1}_{\{0\leftrightarrow x\}} b_x]
           -\pi(a)\pi(b)\tau_p(x)\right|=o(|x|^{2-d})
                    \quad (|x|\to\infty).
\end{equation}
At criticality, conditional on \(0\leftrightarrow x\), the two sets of local bond states converge jointly to independent samples from \(\pi\).
\end{proposition}

This last statement is the two-blob property discussed in Section~\ref{sec:intro}.
We prove~\eqref{eq:endpoints} on the lattice including the subcritical range, without using the torus comparison.

\begin{proof}
First take local cluster tests as in~\eqref{eq:14} with fixed radius \(L\). Put \(D_s^{a,b}=\partial_s(sM_s^{a,b})\). We prove, for every \(0<c<C<\infty\),
\begin{equation}\label{eq:68c}
   \sup_{c\sqrt s\le |x|\le C\sqrt s}
   s^{d/2}\left|D_s^{a,b}(x)-\pi(a)\pi(b)\Pi_s(x)\right|\longrightarrow0 .
\end{equation}
The term from changing the tests in the derivative in Section~\ref{sec:marks-4} is bounded pointwise by \(C_L s^{-2}\tau_p(x)\). Indeed only edges in the two fixed test boxes can change the product.
For each, the post-opening connection has probability at most \(p_*^{-1}\tau_p(x)\), and \(ds/dt\ge r s^2\). This cost is \(O_{L,c}(s^{-1-d/2})\) on the indicated annulus.
For the merger term use the representation of Section~\ref{sec:marks-4}, first with the actual deletion \(A\), then with \(F=A_H\) for fixed \(H>L+1\).

The error due to newly admitted exterior marks is bounded by~\eqref{eq:54}, since both tests have modulus at most one.
After multiplying by \(s^{d/2}\) it vanishes as \(s\to\infty\) followed by \(H\to\infty\). For a retained exterior mark \(y=v+x\), changing its local cluster test requires \(y+h\in A\) for some \(\|h\|_\infty\le L\). Bound the exterior connection by \(\tau_p(y-e)\), retaining the two requirements \(v,y+h\in A\). With \(\tau=\tau_p\), the error for each \(h,e\), up to a constant, is at most
\[
  \begin{aligned}
   &s^{-2}\sum_{v,j}\tau(j)\tau(v-j)\tau(v+x+h-j)\tau(v+x-e)\\
   &\qquad= s^{-2}\sum_u\tau(u)\tau(u+x+h)\tau^{*2}(u+x-e)\\
   &\qquad\le C_{c,L}s^{-2}s^{1-d/2}T_c(0).
  \end{aligned}
\]
The tree bound gives the first expression.
Set \(u=v-j\) and sum over \(j\). One of the two single displacements has length at least \(c\sqrt{s}/4\) for large \(s\), so use~\eqref{eq:decay} on that factor and a shifted triangle bound on the others, summing over the two choices.
This proves that the change of the test also has negligible scaled cost.

We evaluate the resulting convolution at fixed \(H,e,F\). Define the cylinder \(L_F=\{A_H=F\}\). For \(e\notin F\), let \(H_{F,e}\) be the cylinder closing all edges incident to \(F-e\), and put \(q(F,e)=\pi(H_{F,e})/P_{p_c}(H_{F,e})\). For \(e\in F\) put \(q(F,e)=0\). The functions \(m_F,n_F\) in the convolution of Section~\ref{sec:marks-4} are precisely
\[
   m_F=M_s^{\mathbf{1}_{L_F},a},\qquad
   n_F(y)=M_s^{\mathbf{1}_{H_{F,e}},b}(y-e)/P_p(H_{F,e})
   \quad(e\notin F),
\]
with \(n_F=0\) for \(e\in F\). Closing the indicated edges leaves the cluster test on a connected exterior endpoint unchanged from its evaluation on the induced complement.
By~\eqref{eq:64}, \eqref{eq:47}, after scaling space by \(1/\sqrt s\), the two measures converge weakly to the density \(g\) times \(\pi(L_F)\pi(a)\) and \(q(F,e)\pi(b)\), respectively.
Here and below \(\pi(L_F)\) denotes the probability of the indicated event.
For complex tests this follows by Fourier inversion against smooth compactly supported functions as in Section~\ref{sec:local-limit}, since absolute masses are dominated by \(P_s\) and its translate.
The product of the transforms with the first frequency reflected therefore gives weak convergence of \(\check m_F*n_F\) to
\(\pi(L_F)q(F,e)\pi(a)\pi(b)\,g*g\), using symmetry of \(g\).

This last convergence is pointwise after multiplying by \(s^{d/2}\), uniformly on the scaled annulus.
To see it, translate \(x\) by any \(w=o(\sqrt s)\). In the sum over \(|y-e|\le\eta\sqrt s\), \(0<\eta<c/4\), both first factors are bounded by \(C_c s^{-d/2}\) by~\eqref{eq:50}, and the second has mass at most \(C(\eta^2+s^{-1})\) in modulus.
Off this ball use \(|n_F|\le C_\eta s^{-d/2}\) and the translation continuity of \(m_F\) in~\eqref{eq:68a}.
Let \(s\to\infty\) then \(\eta\downarrow0\). This gives equicontinuity in the sequential sense used at~\eqref{eq:local-derivative}.
Boundedness follows from the same split without differencing.
If uniform convergence failed, a subsequence of scaled points and one real or imaginary component with fixed sign of the discrepancy would give a discrepancy on a small ball separated from zero.
Testing against a nonnegative smooth function supported in that ball contradicts weak convergence by Riemann summation.

The coefficient remaining after summation over \(F,e\) and division by \(R\), apart from \(\pi(a)\pi(b)\), tends at fixed \(H\) to
\[
   R_\infty^{-1}\sum_e J(e)\sum_F\pi(L_F)q(F,e).
\]
This tends to one as \(H\to\infty\). Indeed before taking \(s\to\infty\) the corresponding sum uses \(\mu_s(L_F)\) and \(s^{-1}E_p|C_F(e)|\). The latter is exactly the ratio of the two cylinder probabilities at parameter \(p\) under \(\mu_s\) and the ordinary law when \(e\notin F\). Their limits give the displayed sum, and~\eqref{eq:34} bounds the difference of the unnormalized sum from \(R\) uniformly as \(H\to\infty\). This proves~\eqref{eq:68c} by~\eqref{eq:local-derivative}.

For all \(s\ge s_*\) the derivative is bounded in absolute value by \(\Pi_s(x)+C_Ls^{-2}\tau_p(x)\), using the untruncated formula.
At \(|x|\ge1\) this gives the same majorant as for \(\Pi_s\) after~\eqref{eq:local-derivative}, with a changed constant.
Subtract the unmarked derivative times \(\pi(a)\pi(b)\), integrate from \(s_*\) and set \(s=|x|^2 z\) in the absolute error integral.
After division by \(|x|^{2-d}\) the integrand, extended by zero below the lower limit, tends to zero at each \(z>0\) by~\eqref{eq:68c} and is bounded by \(C_{L,N}z^{-2}(1+1/z)^{-N}\) for \(N>1\). The initial error decays exponentially.
Dominated convergence on the full half-line controls every upper limit simultaneously.
At criticality one can pass through \(p\uparrow p_c\) since the tests use finitely many bits and connectivity has finite witnesses.
This proves~\eqref{eq:endpoints} for local cluster tests.

For arbitrary cylinders, the approximation in Section~\ref{sec:marks-1} needs a pointwise version.
Fix a tested endpoint \(y\) near zero and put \(R_x=|x|\). The probability that \(0\leftrightarrow x\) and a simple open path to \(y\) exits \(B_H\) is at most
\[
                     \sum_j D_H(j,y)\tau_p(x-j),
\]
where the two-arm sum \(D_H\) is defined before~\eqref{eq:54}.
Attach the arm from \(x\) at its first meeting with the exiting path.
On \(|j|\le R_x/2\) the sum is at most \(C R_x^{2-d}o_H(1)\) uniformly in \(p\) by the argument of~\eqref{eq:63}.
On \(|j|>R_x/2\) use \(D_H(j,y)\le 2\tau_c(j)\tau_c(y-j)\), bounding the second factor by \(C_y R_x^{2-d}\) for large \(R_x\). The resulting bound is \(C_y R_x^{2-d}\tau_c^{*2}(x)=o(R_x^{2-d})\) by~\eqref{eq:decay}.
The same proof applies at the translated endpoint by reversal.

Condition now on the full cluster of zero as in Section~\ref{sec:marks-1}.
On the connection event the two cylinder edge sets are disjoint for all large \(R_x\), so their conditional expectations multiply.
Replacing both by the local cluster tests of radius \(H\) there costs at most the sum of the preceding missed-endpoint bounds times a fixed constant, plus \(C_{a,b}|p-p_c|\tau_p(x)\) for integrating the untested exterior at \(p_c\). The latter is \(o(R_x^{2-d})\) uniformly, by exponential decay up to each \(p_c-\delta\) and~\eqref{eq:A} above it, then \(\delta\downarrow0\). In the coefficients, the approximating tests converge in mean to the required cylinder expectations under the limiting tilt by~\eqref{eq:63} and Section~\ref{sec:marks-1}.
Apply the result for fixed local tests and let \(H\to\infty\). This proves~\eqref{eq:endpoints}.

The limiting cylinder probabilities are consistent as limits of probability laws on finite sets of bits.
They define a probability on the countable product, for instance by enumerating the edges and sampling the successive conditional bits from independent uniforms, choosing arbitrarily on zero-probability prefixes.
This is the incipient infinite cluster law by~\eqref{eq:local-limit}, \eqref{eq:endpoints} with the second test one.
Each finite-radius escape event has probability one under it by conditioning on a farther endpoint.

To interpret the critical estimate as a ratio for cylinder events, we also need the zero-probability case.
A cylinder of zero \(\pi\)-probability precludes arbitrarily distant connections.
Indeed consider an atom of its finitely many specified bits permitting such connections.
Let \(D\) be their endpoints and choose a compatible finite path from zero to \(z\notin D\) so far away that \(\sum_{y\in D}\tau_c(z-y)<1/2\). Prescribing the atom and all remaining path bits open costs a fixed positive probability uniformly for \(p\in[p_*,p_c)\). Under this prescription the expected size reached from \(z\) off \(D\) is at least \(s/2\) by~\eqref{eq:G1} and monotonicity on the remaining edges.
Hence the atom has strictly positive limiting tilted probability.
This proves the claim for every cylinder event, by decomposing it into atoms.
\end{proof}

Equation~\eqref{eq:local-limit} at \(s=\infty\) and Proposition~\ref{prop:endpoints} complete the proof of Theorem~\ref{th:lattice}.

\section{Masses and marked laws at the entrance}\label{sec:entrance-data}

From here \(S=V^{1/3}\) and \(s=\chi(p)\) always refers to the lattice.
For cluster sizes write \(L=|C(0)|\) on the lattice and \(T=|C(0)|\) on the torus.
Thus \(T\) without argument in the finite-volume proof denotes a size.
Let \(R_j(s,x)=U_j(x)-\tau_p^{*j}(x)\) for centered representatives.
The exploration in Section~\ref{sec:projection} and~\eqref{eq:projection}, \eqref{eq:58} give, for \(s_*\le s<\infty\),
\begin{equation}\label{eq:69}
   T\le L,\qquad E(L-T)\le Cs^4/V,\qquad
   0\le R_j(s,x)\le Cs^j/V\quad (1\le j\le3).
\end{equation}

\subsection{The entrance moments}\label{sec:entrance-data-1}

For integers \(j\ge1\),
\begin{equation}\label{eq:70}
   E L^j\le c_j s^{2j-1}.
\end{equation}
Join 0 and the \(j\) ordered marks by a minimal tree, splitting branching vertices into degree-three vertices joined by empty paths and putting each mark and 0 at a leaf by empty paths if necessary.
Equivalently attach a zero-length leaf for each label, suppress unlabelled vertices of degree two, and resolve higher degrees.
For \(j=1\) use the single path.
There are finitely many labelled shapes with \(j+1\) leaves and \(2j-1\) edges.
Use disjoint occurrence and sum each nonroot vertex outward along its parent edge, giving \(s\) per edge.
Coincident labels and empty paths are included by the zero displacement factor.
Therefore
\[
   0\le E(L^2-T^2)\le2\sqrt{E(L-T)\,E L^3},
\]
by \(L^2-T^2\le2 L(L-T)\) and Cauchy--Schwarz.

For a torus cluster \(C\) put \(X_C=|C|/S^2\), \(\sigma_j=\sum_C X_C^j\), counting each cluster once, and \(X_*=\max_C X_C\). Fix \(K>1\) and for each sufficiently large \(n\) take the unique \(p=p_{n,K}<p_c\) with \(s=S/K\). Write \(\mathbf{X}(p)\) for the ranked, zero-padded torus list at parameter \(p\). The following convergence statements are in the iterated sense \(n\to\infty\), then \(K\to\infty\), meaning that for every positive tolerance the upper limit in \(n\) of the probability of exceeding that tolerance tends to zero as \(K\to\infty\).
\begin{equation}\label{eq:entrance}
   \sigma_2^{-1}-K\ \longrightarrow 0,\qquad
   \sigma_3/\sigma_2^3\ \longrightarrow \rho,\qquad
   X_*/\sigma_2\ \longrightarrow0.
\end{equation}
Also \(S(p_c-p_{n,K})\to C_\chi K\) for fixed \(K\) by~\eqref{eq:amplitudes}.

To prove~\eqref{eq:entrance}, \eqref{eq:69} gives
\(E(L-T)/s\le cK^{-3}+o_n(1)\)
for each fixed \(K\), with the constant independent of \(K\). Thus
\[
   |E\sigma_2-1/K|\le cK^{-4}+o_n(1),\qquad
   |K^3 E\sigma_3-\rho|\le c K^{-3/2}+o_n(1)
\]
by summing over root vertices and using Section~\ref{sec:amplitudes}. For \(j\ge2\),
\[
   \operatorname{Var}(\sigma_j)\le V E T^{2j-1}/S^{4j}\le c_j K^{-(4j-3)}.
\]
Indeed in the squared sum over ordered vertex pairs with weights \(|C(u)|^{j-1}|C(v)|^{j-1}\), the distinct-cluster part is at most the product of means after exposing the first cluster and using deletion monotonicity on the remainder.
The same-cluster part sums to \(V E T^{2j-1}\) before rescaling.
Use~\eqref{eq:70} at the last step.
Consequently \(K^2(\sigma_2-1/K)\to0\) and \(K^3\sigma_3\to\rho\) in the stated sense by the second moment bound.
These imply the first two assertions including inversion since \(K\sigma_2\to1\). Finally \(E(K X_*)^4\le K^4 E\sigma_4\le c/K\) by~\eqref{eq:70}, proving the last assertion.

For the inversion, put \(Y=K^2(\sigma_2-1/K)\). The preceding estimates give \(\limsup_n E Y^2\le C/K\). On \(K\sigma_2\ge1/2\), the inverse error equals \(|Y|/(K\sigma_2)\le2|Y|\), and the complementary event implies \(|Y|>K/2\). This yields an absolute error tending to zero, as required for the time shift.

\subsection{Projection in the square norm}\label{sec:entrance-data-2}

For the remainder of this section and Section~\ref{sec:contacts} use \(s=S/K\) and take \(n\to\infty\) before \(K\to\infty\). Deterministic errors \(o(1)\) have absolute upper limit zero in this order.
A bound for fixed \(K\) is indicated explicitly when needed.
Since \(d>6\), \(n^2/s\to0\) for each fixed \(K\). For two fixed cylinder events \(L,M\), use \(\pi(L)=\pi(1_L)\) as in Section~\ref{sec:marks}.
Read the cylinders modulo \(n\), translating their centers as indicated.
We use letters \(L,M\) for these events only where indicated, and write \(L_{\mathrm{size}}\) for the lattice cluster size when necessary.
Define
\begin{equation}\label{eq:72}
   h_{L,M}(z)=s^{-3}E_{p,\mathbb{T}}[T\,\mathbf{1}_{\{0\leftrightarrow z\}}\mathbf{1}_{L_0}\mathbf{1}_{M_z}],
\end{equation}
using torus expectation. We prove
\begin{equation}\label{eq:square-projection}
   \left(V\sum_z |h_{L,M}(z)-\rho\,\pi(L)\pi(M)/V|^2\right)^{1/2}=o(1).
\end{equation}
Here and below the notation \(T\) in an indicator weight always denotes the size at 0 unless another root is specified.

Write \(\|a\|_{[2]}=(V\sum_z |a(z)|^2)^{1/2}\). On the torus this equals \((\sum_k|\widehat a(k)|^2)^{1/2}\) by orthogonality of characters, with Fourier transform a sum and frequencies represented in \([-\pi,\pi)^d\). At each fixed \(K\), \eqref{eq:cutoff} gives \(\max_{k\ne0} h_s(k)\to0\) on this grid.
Moreover
\[
   \sum_k h_s(k)^3=(V/s^3)U_3(0)=O(1+K^3)
\]
by~\eqref{eq:69} and~\eqref{eq:T}. Hence \(\sum_{k\ne0} h_s(k)^4=o_n(1)\). It follows that
\(\|\bar P_s*\bar P_s-\mathcal{U}_n\|_{[2]}=o_n(1)\).

The projected lattice version of~\eqref{eq:72} converges in \(\ell^1\) to the indicated multiple of \(\mathcal{U}_n\) by~\eqref{eq:68}.
We transfer this conclusion to the torus, then strengthen the norm.

In the coupling~\eqref{eq:69} use the retained set for both free marks (the displacement mark and the size mark).
The normalized loss of triples is \(E(L_{\mathrm{size}}^2-T^2)/s^3=o(1)\), where \(L_{\mathrm{size}}\) is the lattice cluster size.
For the local bit tests at 0 and the retained displacement mark \(y\), we may couple their lattice and torus values unless a retained vertex is within a fixed distance of a nonzero periodic image of either center, or the two neighborhoods overlap modulo \(n\) without overlapping consistently on the lattice.
The latter is included in the former upon enlarging the fixed distance.

Indeed, condition on the tested exploration bits and the selected retained marks.
Every tested torus bit in either neighborhood was tested from a retained vertex, whose lift is then the correct local one.
Conversely each tested lattice bit there gave the same torus bit.
Untested bits in both graphs are independent product bits conditional on the exploration, so match those in the neighborhoods.
This argument is for the sum over retained marks, which are determined as a set by the exploration.
The exceptional event may be bounded using just the retained set before enlarging it to the full lattice cluster for an upper bound.

For each fixed offset \(b\) the total normalized exceptional mass at 0 is bounded by
\begin{equation}\label{eq:74}
   s^{-3}\sum_{z\in n\mathbb{Z}^d\setminus\{0\}}
   E_p[|C(0)|^2\,\mathbf{1}_{\{z+b\in C(0)\}}]
   \le c\{R_2(s,b)+R_3(s,b)/s\}=o(1).
\end{equation}
In the four-label tree of~\eqref{eq:70}, the path from 0 to the fixed site has two or three edges after resolving to degree three, giving respectively \(s^3\tau_p^{*2}\) or \(s^2\tau_p^{*3}\). The same bound holds at the mark by rerooting the full lattice triple sum there.
Thus the lattice \(\ell^1\) conclusion transfers.
Finally disjoint occurrence with one branch vertex in the torus gives
\(0\le h_{L,M}(z)\le(\bar P_s*\bar P_s)(z)\)
by~\eqref{eq:69} and \(E T\le s\). The upper bound is \(\mathcal{U}_n+o(1)\) in \([2]\)-norm by Section~\ref{sec:entrance-data-2}.
Truncating \(h\) at \(1/V\) therefore costs \(o(1)\) in that norm, and for densities bounded by a fixed constant relative to \(\mathcal{U}_n\) convergence in \(\ell^1\) implies convergence in \([2]\)-norm by bounding one factor in the square.
Here the limiting density is at most one by the same tree estimate for the total mass.
This proves~\eqref{eq:square-projection}.

\section{Cancellation in the contact second moment}\label{sec:contacts}

Let \(N_{AB}\) denote the number of bonds between two different torus clusters \(A,B\). Pairs of clusters below are ordered.
Put \(\kappa=\Delta f\) with \(f=R_\infty\) from Section~\ref{sec:amplitudes}, so \(\kappa=(1-p_c)/C_\chi\). We first prove
\begin{equation}\label{eq:contact-square}
   E\sum_{A\ne B}X_A X_B\left(N_{AB}/S-\kappa X_A X_B\right)^2=o(K^{-6}),
\end{equation}
where the ratio to \(K^{-6}\) tends to zero in the iterated sense. Expectations in this section are at \(s=S/K\) on the torus unless otherwise specified.

For the first moment needed in the cancellation we shall prove, for each unit direction \(e\),
\begin{equation}\label{eq:76}
   s^{-6}E[T^2|C(e)|^2 \mathbf{1}_{\{C(e)\ne C(0)\}}]\longrightarrow\rho^2 f.
\end{equation}
For \(J_{e,e'}\) defined in Section~\ref{sec:contacts-2} below the second moment assertion is
\begin{equation}\label{eq:77}
   J_{e,e'}\longrightarrow\rho^2 f^2 \qquad(e,e'\text{ signed coordinate units}).
\end{equation}
Only fixed cylinders are used in~\eqref{eq:square-projection}.
The proof below will first control the diagonal second moments from above and then recover all mixed moments by a squared-error bound.

Write \(\mathcal{U} b=\limsup_{K\to\infty}\limsup_{n\to\infty} b_{n,K}\), with \(s=S/K,\ S^3=V\). Below \(b\to c\) means \(\mathcal{U}|b-c|=0\). All orientations are signed unit vectors.
Use centered representatives for residues.

\subsection{Local deletions and the weighted pair}\label{sec:contacts-1}

Use \(q_p(D,e)=s^{-1} E_p|C_D(e)|\) on the lattice and \(q(D,e)=\lim_{p\uparrow p_c}q_p(D,e)\) for fixed finite \(D\). The limit exists by conditioning as shown below.
In this section \(R\) as a box subscript or radius is a positive integer.
Write \(f_p\) for the lattice contact ratio \(R=\dot s/s^2\), which by symmetry equals \(\nu_e(1)\) for each signed unit \(e\).

Let \(D_R=C^{\mathrm{in}\,B_R}(0)\) be the vertices reached from 0 inside \(B_R\), let \(L_D=\{D_R=D\}\), and put
\[
   b_R(e)=\sum_{D\subseteq B_R}\pi(L_D)q(D,e).
\]
Here \(q(D,e)=0\) for \(e\in D\). For any other \(D\), write \(H_{D,e}\) for the cylinder at the origin closing every edge incident to \(D-e\). Then
\[
   q(D,e)=\pi(H_{D,e})/P_{p_c}(H_{D,e})
\]
by conditioning the independent bits. The denominator is strictly positive at each fixed \(R\). On the lattice, exposing \(A=C(0)\) and using~\eqref{eq:G1} gives
\[
   0\le \sum_D \mu(L_D)q_p(D,e)-f_p
        \le\sum_z \tau(z-e)\mu(z\in A\setminus D_R).
\]
The right side tends uniformly to zero as \(R\to\infty\) by~\eqref{eq:34}. Taking \(p\uparrow p_c\) at fixed \(R\), then \(R\to\infty\), gives \(b_R(e)\to f\).

On the torus let \(A=C(0)\), \(T=|A|\), and let \(g(D)=s^{-3}E_{p,\mathbb{T}}|C_D(e)|^2\) for a deterministic deletion in a fresh configuration.
Summing~\eqref{eq:square-projection} with the second cylinder trivial gives
\[
   s^{-3}E_{p,\mathbb{T}}[T^2 \mathbf{1}_{L_D}]\to\rho\pi(L_D),
   \qquad g(D)\to \rho q(D,e),
\]
the latter by conditioning on \(H_{D,e}\) after translation, with deleted roots treated separately.
Consequently \(E[(T^2/s^3)g(D_R)]\to\rho^2 b_R(e)\) at each fixed \(R\). Exposure of \(A\) gives the left side of~\eqref{eq:76} exactly as \(E[(T^2/s^3)g(A)]\).

We bound the difference using only single-mark estimates.
Set \(a=\bar\tau_p\). For deterministic \(D\subset A\) couple \(x=|C_D(e)|\ge y=|C_A(e)|\) by the same fresh bits.
By~\eqref{eq:69}--\eqref{eq:70}, \(E x^2\le Cs^3,\ E x^3\le Cs^5\), uniformly in the deletions.
The path splitting in~\eqref{eq:G1} and~\eqref{eq:69} give
\[
   s^{-1}E(x-y)\le\sum_{z\in A\setminus D}a(z-e).
\]
Indeed each lost mark has a simple path through such a site, and summing the suffix costs at most \(s\). For \(M\ge1\), use \(x^2-y^2\le 2Ms^2(x-y)\) when \(x\le Ms^2\), and \(E[x^2 \mathbf{1}_{\{x>Ms^2\}}]/s^3\le C/M\). For the first cluster the same tail bound applies, while \(T^2/s^3\le MT/s\) below its cutoff.
It follows that
\begin{equation}\label{eq:C1}
  \begin{aligned}
   &0\le E[(T^2/s^3)(g(D_R)-g(A))]\\
   &\qquad\le C/M+2M^2\sum_z a(z-e)
   E[(T/s)\mathbf{1}_{\{z\in A\setminus D_R\}}].
  \end{aligned}
\end{equation}
The \(C/M\) term has a constant independent of all cutoffs, by \(g(D_R)\le C\) and \(ET^2/s^3\le C\).

The expectation in this sum is at most \(a^{*2}(z)\) by attaching the size mark to a path to \(z\) and using disjoint occurrence.
The tails of \(a(z-e)a^{*2}(z)\) outside fixed boxes vanish as the box grows after \(\mathcal{U}\). Indeed the sum is \(a^{*3}(e)=\tau_p^{*3}(e)+R_3(s,e)\), with \(\mathcal{U} R_3(s,e)=0\) by~\eqref{eq:58} (the term \(C/K^3\) is retained until the outer limit), and every fixed summand converges to the corresponding lattice summand.

For fixed \(z\), the retained tree of Section~\ref{sec:projection} has on the event in~\eqref{eq:C1} a path to a lift of \(z\). If its endpoint is \(z\), this simple lattice path must leave \(B_R\), since a retained path in the box projects to a torus path there.
The normalized expected size on this event is bounded using \(T\le |C_\infty(0)|\), where \(C_\infty(0)\) denotes the cluster on the full lattice.
The bound~\eqref{eq:63} tends to zero with \(R\), uniformly in \(p\). If the endpoint is a different lift, the bound is at most \(R_2(s,z)\), since attaching the size mark to a path to a prescribed lift \(v\) costs at most \(\tau_p^{*2}(v)\) after normalization.
This vanishes for fixed \(K,z\) as \(n\to\infty\) by~\eqref{eq:58}.

For any fixed inner box, apply these last bounds to its finitely many sites, and then let the inner box grow.
Hence the sum in~\eqref{eq:C1} vanishes as \(R\to\infty\) after \(\mathcal{U}\). Explicitly, take successive upper limits first in \(n\), then \(K\), then the local radius \(R\), then the fixed inner-box radius.
Take \(M\to\infty\) last.
This proves~\eqref{eq:76}.

\subsection{Two contacts in the same direction}\label{sec:contacts-2}

For signed unit directions \(e,e'\) write
\[
   J_{e,e'}=\frac V{s^6}\sum_z E[T|C(e)|\mathbf{1}_{\{0\leftrightarrow z,\ e\leftrightarrow z+e',\ C(0)\ne C(e)\}}].
\]
We first bound \(J_{e,e}\). Expose \(A\) and its incident bits.
Given \(z\in A\), let \(D,D'\) be the inside-box components at 0 and \(z\), centered at their own roots, of radius \(R\). They are measurable in this exposure because any path from either root lies in \(A\). The conditional second weighted connection is computed in the complement of \(A\). In a fresh independent configuration enlarge this domain to the complement of \(D\cup(z+D')\), increasing the weighted connection.
For \(z\) outside \(B_{2R+4}\), the two sets of incident edges are disjoint.
The resulting bound for the summand including \(V/s^6\) is
\[
   V\sum_{\substack{D,D'\subseteq B_R\\e\notin D,\ e\notin D'}}
   h_{L_D,L_{D'}}(z)\,
   \frac{h_{H_{D,e},H_{D',e}}(z)}
   {P_p(H_{D,e})P_p(H_{D',e})}.
\]
In fact the displacement in the second factor is \((z+e)-e=z\). The closure probabilities divide out precisely the two imposed independent restrictions.
Neither the first exposure nor its previously fixed bits are used to sample the enlarged graph.

Write \(\Omega\) for the certain event.
For every fixed pair of cylinders~\eqref{eq:square-projection} gives \(h=c\mathcal{U}_n+r\), \(\|r\|_{[2]}\to0\), \(c=\rho\pi(L)\pi(M)\). Thus \(V\sum h_1h_2\to c_1c_2\) by Cauchy--Schwarz.
On a set of bounded cardinality the same sum tends to zero since the restricted norm of \(c\mathcal{U}_n\) is \(O(V^{-1/2})\). For the excluded displacements drop all deletions in the conditional expectation, giving the bound \(Vh_{\Omega,\Omega}(z)^2\) and hence a negligible total, including the repeated bond at \(z=0\). At fixed \(R\) only finitely many pattern pairs occur.
Consequently
\[
   \mathcal{U} J_{e,e}\le \rho^2 b_R(e)^2.
\]
Let \(R\to\infty\) to obtain \(\mathcal{U} J_{e,e}\le\rho^2 f^2\).

\subsection{Directional cancellation}\label{sec:contacts-3}

For ordered distinct clusters define arrays and their weighted inner product (with \(P\) now denoting the product array)
\[
  \begin{gathered}
   N^e_{AB}=\#\{u\in A:u+e\in B\},\qquad Y_e=N^e_{AB}/S,\qquad P=X_AX_B,\\
   \langle U,W\rangle=K^6 E\sum_{A\ne B}X_AX_B U_{AB}W_{AB}.
  \end{gathered}
\]
For \(n\ge3\), \(N_{AB}=\sum_e N^e_{AB}\). Each unordered bond between \(A,B\) has exactly one orientation with tail in \(A\). Reversing the ordered cluster pair counts it in the opposite direction.
Translating the first tail to 0 and writing \(z\) for the second tail relative to it gives the exact identities
\[
  \begin{aligned}
   \langle Y_e,Y_{e'}\rangle &= J_{e,e'},\\
   \langle Y_e,P\rangle &=s^{-6}E[T^2|C(e)|^2 \mathbf{1}_{\{A\ne C(e)\}}],\\
   \langle P,P\rangle &=K^6 E(\sigma_3^2-\sigma_6).
  \end{aligned}
\]
The first prefactor is \(K^6 V/S^6=V/s^6\), the second is \(K^6 V/S^9=s^{-6}\). For distinct directions the second displacement from \(e\) to the target is \(z+e'-e\). Section~\ref{sec:entrance-data} gives \(K^6 E\sigma_3^2\to\rho^2\) and~\eqref{eq:70} gives \(K^6 E\sigma_6\le CK^6 Vs^9/S^{12}=O(K^{-3})\). For the mixed moment we can check the factor directly.
A contact with given tail \(v\) contributes \(|C(v)|^2|C(v+e)|^2/S^9\) before multiplication by \(K^6\), provided the two clusters differ.
Summing \(v\) gives~\eqref{eq:76} with no further symmetry factor.
In the first identity two tails are labelled, including equality, giving the factor \(V\) and a single free relative displacement.

The diagonal upper bound of Section~\ref{sec:contacts-2} thus has exactly the coefficient needed for cancellation.
At each finite \(n,K\) the norm below is the square root of the expectation of the weighted sum of squares.
Its nonnegativity supplies the missing lower bound on the diagonal even though deleting only the two local sets gave a one-sided comparison.
By~\eqref{eq:76} and the diagonal bound, for each direction we have
\[
   0\le \mathcal{U}\|Y_e-fP\|^2
   \le \rho^2 f^2-2f\rho^2 f+ f^2\rho^2=0.
\]
Cauchy--Schwarz now gives \(J_{e,e'}\to \rho^2 f^2\) for all directions, even when \(e'=-e\). Finally
\[
   K^6 E\sum_{A\ne B}X_AX_B
   (N_{AB}/S-\Delta f X_AX_B)^2
   \le\Delta\sum_e\|Y_e-fP\|^2\longrightarrow0.
\]
The use of different directions here needs no symmetry of the individual observed \(N^e_{AB}\). The common \(f\) follows from lattice symmetry.
This proves~\eqref{eq:contact-square} with its stated iterated error.
No uniformity for arbitrary jointly diverging \(K,n\) is used.

\subsection{Contacts at a prescribed displacement}\label{sec:contacts-4}

For any residue \(w\), put \(H_{AB}(w)=N^w_{AB}=\#\{v\in A:v+w\in B\}\) and \(Y_w=N^w_{AB}/S\) on ordered distinct pairs.
For every deterministic sequence \(w=w_n\) with \(|w|\to\infty\), in the same iterated limits,
\begin{equation}\label{eq:77a}
                   \|Y_w-P\|^2\longrightarrow0.
\end{equation}
The coefficient is now one.
To verify this, translate the first tail as in Section~\ref{sec:contacts-3}.
In the mixed moment the second root is \(w\). Compare deletion of \(A\) in the second sample with no deletion, exactly as in~\eqref{eq:C1} with \(D_R\) replaced by the empty set and \(e\) by \(w\). The error is at most
\[
    C/M+2M^2\sum_z U_1(z-w) U_2(z)
        = C/M+2M^2 U_3(w).
\]
Here the size-mark tree bound in~\eqref{eq:C1} applies without a local restriction.
By~\eqref{eq:decay} and~\eqref{eq:58}, \(U_3(w)\le C((1+|w|)^{6-d}+K^{-3})\). Send \(M\to\infty\) after the two limits.
The independent term is \((ET^2/s^3)^2\to\rho^2\). Thus \(\langle Y_w,P\rangle\to\rho^2\). For the diagonal second moment simply drop the first cluster's entire deletion from the second sample.
The second displacement is again \(z\), since the second contact is from \(z\) to \(z+w\). This gives
\[
   \langle Y_w,Y_w\rangle\le V\sum_z h_{\Omega,\Omega}(z)^2\longrightarrow\rho^2
\]
for the upper bound by~\eqref{eq:square-projection}.
Together with \(\langle P,P\rangle\to\rho^2\) this proves~\eqref{eq:77a}.
No independence of contacts in a given pair of clusters was used.

\section{Propagation and simultaneous entrance estimates}\label{sec:propagation}

By the exploration coupling and monotone convergence, the green reachability bound~\eqref{eq:G3} applies also on the torus up to \(p_c\). Give vertices independent green bits of probability \(1-e^{-h}\) as in Section~\ref{sec:preliminaries}.
For any fixed \(D>0\) the torus satisfies
\begin{equation}\label{eq:78}
   P_{p,\mathbb{T}}(T\ge u)\le c_D u^{-1/2}\quad(1\le u\le S^2,\quad p\le p_c+D/S).
\end{equation}

For the finite torus let \(A=C(0)\), and let \(M_{A^c}(v,h)\) denote green reachability on its induced complement at \(p\). Closed-pivotal differentiation gives exactly
\[
   (1-p)\partial_p M_T=E\left[e^{-h|A|}
   \sum_{u\in A,\,v\notin A:\ u\sim v}M_{A^c}(v,h)\right].
\]

Here \(M_T=M_T(p,h)=E_{p,\mathbb{T}}(1-e^{-hT})\), and each crossing bond is counted only in the direction out of \(A\). The root side must have no green vertex and the other side must reach one.
Using \(v e^{-v}\le1-e^{-v}\) for \(v\ge0\) and bounding the exterior probabilities by \(M_T\) yields \(\partial_p M_T\le cM_T^2/h\). For \(h=A_*/u\), the possible relative loss of \(1/M_T\) from criticality up to \(p_c+D/S\) is at most \(cD\sqrt u/(S\sqrt{A_*})\le cD/\sqrt{A_*}\). Choose \(A_*\) so this is at most \(1/2\). Thus \(M_T(p,h)\le2M_T(p_c,h)\le C\sqrt{A_*/u}\), and \(P(T\ge u)\le M_T(p,h)/(1-e^{-A_*})\), proving~\eqref{eq:78}.
The bound extends to all smaller \(p\) by monotonicity.
A useful consequence of~\eqref{eq:78} is
\[
   E\min(T,a)\le C_D\sqrt a\qquad (0<a\le S^2).
\]
For \(a<1\) use the bound \(a\), and otherwise integrate the tail.
This covers the smallest cutoffs in both~\eqref{eq:contact-absolute} and~\eqref{eq:81}.
In particular \(E\min(1,T/S^2)\le C_D/S\).

We will need the untruncated bound and its moment consequences. Uniformly for \(p\le p_c+D/S\) and fixed positive integers \(j\),
\begin{equation}\label{eq:78a}
   \chi_{\mathbb{T}}(p)=ET\le C_D S,\qquad
   E T^j\le C_{D,j} S^{2j-1},\qquad E\sigma_2^j\le C_{D,j}.
\end{equation}
For a cluster of size \(l>S^2\), split a spanning tree at one edge into two parts each of size at least \(l/(2\Delta)\). Indeed a vertex minimizing the sum of tree distances has no branch larger than \(l/2\), since moving into a larger branch would decrease this sum.
Its largest branch has size at least \((l-1)/\Delta\). Cutting off that branch gives at least \(c l^2\) ordered pairs of vertices having disjoint witnesses of reaching cluster size \(S^2/(2\Delta)\). Summing over vertices and applying BK and~\eqref{eq:78} yields
\[
   E\sum_{|A|>S^2}|A|^2\le C_D V^2/S^2.
\]
Divide by \(V\) and add the truncated bound.
This proves the first assertion.
The tree argument for~\eqref{eq:70} applies on the torus with \(\chi_{\mathbb{T}}\) in place of \(s\), proving the second.
In the expansion of a power of \(\sigma_2\), group repeated components.
For each distinct component of multiplicity \(h\) choose a root and expose in the complement of the preceding components.
The cost is at most \(V E T^{2h-1}/S^{4h}=O_{D,h}(1)\) by deletion monotonicity.
There are finitely many groupings.
This proves~\eqref{eq:78a}, also for the supremum of \(\sigma_2\) over the window by monotonicity.

In particular for \(Q_*=\sup_{|p-p_c|\le D/S}\sigma_2(p)\), \eqref{eq:78a} with \(j=3\) gives
\[
   \sup_n E[Q_*^2 \mathbf{1}_{\{Q_*^2>M\}}]\le C_D M^{-1/2}\qquad(M>0).
\]
Here and below finitely many \(n\) for which the displayed window exceeds the range of probabilities can be omitted.
This proves uniform integrability of \(Q_n^2\) simultaneously throughout every fixed time interval.

\subsection{From squared error to absolute error}\label{sec:propagation-1}

Let \((Y,c)\) be any of the three choices \((Z,c)\) in~\eqref{eq:E}.
Write \(d(A,B)=Y_{AB}-cX_AX_B\). At the entrance \(p_{n,K}\), the weighted square estimates of Sections~\ref{sec:contacts-3}--\ref{sec:contacts-4} imply
\begin{equation}\label{eq:contact-absolute}
                   K^2 E\sum_{A\ne B} X_AX_B |d(A,B)|=o(1).
\end{equation}
For both masses at least \(\eta/K^2\), Cauchy--Schwarz bounds the contribution to~\eqref{eq:contact-absolute} by
\[
   K^2\left((K^4/\eta^2)E\sigma_2^2\right)^{1/2}
   \left(E\sum_{A\ne B}X_AX_B d(A,B)^2\right)^{1/2}.
\]
Here \(E\sigma_2^2=O(K^{-2})\) by Section~\ref{sec:entrance-data}, so this tends to zero in the iterated limit at fixed \(\eta>0\). For \(0<\eta\le1\) and \(|A|<\eta s^2\), expand the count over oriented bonds or ordered site pairs at displacement \(w\), and the product term over ordered vertex pairs.
After exposing the small cluster the expected size at the second vertex, with distinctness imposed, is at most \(s\). Hence the contribution including \(K^2\) is at most
\[
   K^2(\Delta V S^{-5}+c V^2 S^{-8})s\,E[T\mathbf{1}_{\{T<\eta s^2\}}]\le C\sqrt\eta
\]
by~\eqref{eq:78}.
Interchanging the endpoints covers small \(B\), with displacement \(-w\) for a prescribed displacement.
Taking the upper limit first in \(n\), then in \(K\), and finally sending \(\eta\downarrow0\) gives~\eqref{eq:contact-absolute}.

\subsection{Uniform propagation through the window}\label{sec:propagation-2}

The iterated form of~\eqref{eq:contact-absolute} is
\(\lim_{K\to\infty}\limsup_n (S/s)^2 E\sum X_AX_B|d(A,B)|=0\) at \(s=S/K\).
In particular no exceptional event at entrance is being discarded. For every fixed \(D>0\) and each choice above,
\begin{equation}\label{eq:propagation}
   E\sup_{|p-p_c|\le D/S}\sum_{A\ne B}X_AX_B|d(A,B)|\longrightarrow0.
\end{equation}
Take an auxiliary entrance \(p_0=p_{n,L}\) of Section~\ref{sec:entrance-data} for \(L\) sufficiently large depending on \(D\). By~\eqref{eq:amplitudes}, eventually \(p_0\le p_c-D/S\) and \(\alpha=(p_+-p_0)/(1-p_0)\le C L/S\), where \(p_+=p_c+D/S\). The constant can be chosen independently of \(L\) for sufficiently large \(n\) at each fixed \(L\).

Condition only on two specified disjoint deterministic sets \(a,b\) being components at \(p_0\), on an event of positive probability.
Contract each separately and discard its internal edges.
Distinct crossing bonds remain distinct, including parallel bonds.
The conditioning requires internal connectivity in each set and closure of their combined boundaries.
Therefore at \(p_+\) the retained graph has independent bits, of probability \(p_+\) on the exterior and \(\alpha\) on every boundary bond, counting a bond between \(a,b\) only once.
The conditional law would be different if the whole old partition were specified.

For \(p\ge p_0\) write \(A_p,B_p\) for the descendants of \(a,b\), and use \(x_a=|a|/S^2,\ x_b=|b|/S^2\). We claim
\begin{equation}\label{eq:descendants}
   E\left[\left.\sup_{p_0\le p\le p_+}\mathbf{1}_{\{A_p\ne B_p\}}
          X_{A_p} X_{B_p}\ \right|\ a,b\text{ components at }p_0\right]
                   \le C_D L^2 x_a x_b .
\end{equation}
For every original vertex \(u\) let \(E_u\) be reachability from the contracted \(a\) at \(p_+\) with \(b\) deleted.
This holds automatically in \(a\) and fails in \(b\). Define \(F_v\) symmetrically from \(b\). If at any time before merger \(u\in A_p,v\in B_p\), then the two paths give disjoint witnesses for \(E_u,F_v\) at \(p_+\). Empty paths are allowed.
Thus the supremum of the product is at most \(S^{-4}\sum_{u,v}\mathbf{1}_{E_u\circ F_v}\). Apply BK under the indicated conditional product law.
In the graph avoiding \(b\), charge each reached vertex outside \(a\) to a first exit bond and the component of its endpoint in the graph exterior to \(a\cup b\), using a simple path after contraction.
Consequently
\[
   \sum_u P(E_u\mid a,b)\le |a|(1+\Delta\alpha\chi_{\mathbb{T}}(p_+))
                         \le C_D L |a|
\]
by~\eqref{eq:78a}, and similarly for \(b\). The product proves~\eqref{eq:descendants}.
In particular paths need only be disjoint at the earlier time, even if the descendants merge by \(p_+\).

Between distinct later clusters the signed discrepancy is the sum of the earlier discrepancies across the two unions, by additivity of both terms.
Apply the triangle inequality and bound the supremum of a sum by the sum of the suprema.
Sum~\eqref{eq:descendants} over deterministic ordered sets with their probabilities of being old components, using that \(d(a,b)\) is determined by the sets.
This bounds the left side of~\eqref{eq:propagation} by
\[
               C_D L^2 E_{p_0}\sum_{a\ne b} x_a x_b |d(a,b)|.
\]
First take the upper limit in \(n\) and then let \(L\to\infty\) in~\eqref{eq:contact-absolute}.
This proves~\eqref{eq:propagation} and in particular~\eqref{eq:C}.
The same proof works with any entrance satisfying the displayed bounds on \(p_0,\alpha\) and the vanishing scaled expectation in~\eqref{eq:contact-absolute}.

\subsection{The entrance estimates of Blanc-Renaudie and Nachmias}\label{sec:propagation-3}

There is a second way to derive~\eqref{eq:C} in the nearest-neighbor dimensions covered by Blanc-Renaudie and Nachmias \cite[Theorem~1.13, Corollary~1.17 and (2.5)--(2.11)]{BN}.
It applies to the bond count and clarifies the role of their fitted coefficient.
The argument up to this point is independent of those estimates.

Use their entrance \(p_0=p_c-K/S,\ K=V^\eta\) with \(0<\eta<\min(\eta_0,1/75)\), where \(\eta_0\) is the threshold of their theorem.
Here \(s_0=\chi_{\mathbb{T}}(p_0)\), and \(I_0\) retains clusters of size at least \(s_0^5/V\), which exceeds \(V^{3/5}\) eventually.
The inputs in our notation are
\[
   Ks_0/S\to C_\chi,\qquad
   (1-p_0)\chi'_{\mathbb{T}}(p_0)/s_0^2\to\kappa,\qquad
   K\sum_{a\in I_0}X_a^2\xrightarrow{P} C_\chi,
\]
\[
   \widehat c\xrightarrow{P}\kappa,\qquad
   \left(\sum_{a\ne b\in I_0}|Y_{ab}-\widehat c P_{ab}|^2\right)^{1/2}
                       =O_P(K^{-9}),\qquad Y_{ab}=N_{ab}/S .
\]
Indeed the fitted coefficient is \(\widehat c=\Delta\mathfrak{t}_{\min}\) by their definition (1.7), so (2.11) and (1.12) give the asserted limit.
The square root of (2.6) divided by \(S\) has order \((s_0/S)^9\). The retained squared sum is (2.7).
All of these statements are at this specific entrance, independently of our iterated limits.

Rooting and exposing distinct clusters as in Section~\ref{sec:entrance-data}, this time using the torus tree bound with \(s_0\), gives
\[
   E\sigma_2=s_0/S,\qquad
   \operatorname{Var}(\sigma_2)\le V E T^3/S^8=O(K^{-5}),\qquad
   E\sigma_4=O(K^{-5}).
\]
Thus \(K\sigma_2\to C_\chi\) in \(L^2\), so \(K^2\sigma_2^2\) is uniformly integrable.
The omitted sum of \(K^2P_{ab}^2\) tends to zero in \(L^1\), since it is at most \(K^2(\sigma_2^2-(\sum_{a\in I_0}X_a^2)^2)\), which tends to zero in probability and is dominated by \(K^2\sigma_2^2\).

Set \(D_-=K^2\sum_{a\ne b}P_{ab}(\kappa P_{ab}-Y_{ab})_+\). On retained pairs it is at most \(K^2\sigma_2\|Y-\widehat cP\|_{F,I_0}+|\widehat c-\kappa|K^2\sigma_2^2=o_P(1)\), with the norm the displayed square root.
On omitted pairs use \(\kappa\) times the omitted weight.
Globally \(D_-\le\kappa K^2\sigma_2^2\), so \(ED_-\to0\). Opening a crossing edge adds \(2|a||b|\) to the sum of squared sizes.
Hence
\[
   K^2 E\sum_{a\ne b}P_{ab}(Y_{ab}-\kappa P_{ab})
    =\frac{K^2}{S^2}(1-p_0)\chi'_{\mathbb{T}}(p_0)
         -\kappa K^2 E(\sigma_2^2-\sigma_4)\ \longrightarrow\ 0 .
\]
Both terms on the right before subtraction tend to \(\kappa C_\chi^2\). Adding \(2ED_-\) gives~\eqref{eq:contact-absolute} at this entrance, including the rare positive errors without any moment assumption on the fitted Frobenius norm.
Apply Section~\ref{sec:propagation-2} directly with \(L=K\) and \(\alpha\le C_D K/S\) to obtain~\eqref{eq:C} in the earlier regime.
Only the window susceptibility bound is needed there, which also follows in that regime from Hutchcroft, Michta and Slade \cite[Corollary~1.5]{HMS}.

\subsection{Concentration of the entrance derivative}\label{sec:propagation-4}

We next identify the contact coefficient directly from the random susceptibility drift.
Under~\eqref{eq:T} take any \(p_0\uparrow p_c\) with \(s=\chi(p_0),\ n^2/s\to0,\ s/S\to0\). Define the configuration observables
\[
   U_0=V^{-1}\sum_A |A|^2,\qquad
   Z_0=V^{-1}\sum_{A\ne B}|A||B|N_{AB}.
\]
Then \(Z_0(p_0)/s^2\to\kappa\) in \(L^1\).

The exact mean identity is \(E Z_0=(1-p)\chi_{\mathbb{T}}'(p)\). We control both this mean and the fluctuations by a finite difference.
For \(p_0\le p\le p_0+\delta/s\), with fixed sufficiently small \(\delta>0\), \eqref{eq:amplitudes} gives \(\chi(p)\asymp s\). The torus triangle is bounded there by~\eqref{eq:projection}, \eqref{eq:58}, so \(G_{\mathbb{T}}=\tau_{\mathbb{T},p}^{*4}(0)\le C s\) by summing against the triangle, whose supremum is at zero by the finite version of~\eqref{eq:phase}.
The expected total absolute jump variation of \(Z_0\) per unit \(p\) is at most \(C s^3\). In fact the positive contributions before cancellation are bounded by a constant times the distinct triple sum per site of Lemma~\ref{lem:variance}, at most \(C s^3\) by exposing the middle cluster, since \(F_B\le s' |B|\) for \(s'=\chi(p)\). Negative contributions are bounded by the repeated contact sum per site, at most \(C s^2 G_{\mathbb{T}}\) by the two three-arm trees there.
The change of time and the fixed degree factors are bounded.
Also \(E Z_0\le C s^2\) by exposure.

For \(h=\delta/s\), condition on the entrance configuration \(\mathcal{F}_0\). The generator gives
\[
   \frac{E[U_0(p_0+h)\mid\mathcal{F}_0]-U_0(p_0)}{h}
     =E\left[\left.\frac1h\int_{p_0}^{p_0+h}\frac{Z_0(p)}{1-p}\,dp
              \right|\mathcal{F}_0\right].
\]
The right side differs in \(L^1\) from \(Z_0(p_0)/(1-p_0)\) by at most \(C\delta s^2\). The left side differs from its mean in \(L^1\) by at most \(C(s^5/V)^{1/2}/h=o(s^2)\) at each fixed \(\delta\), by the variance calculation of Section~\ref{sec:entrance-data} and contraction of conditional expectation.
Its mean divided by \(s^2\) tends to
\(\delta^{-1}[(1-\delta/C_\chi)^{-1}-1]\)
by~\eqref{eq:amplitudes} and~\eqref{eq:projection} at both endpoints. Let \(\delta\downarrow0\). This proves the claimed convergence, including the asserted mean limit.

For example, at the polynomial entrance of Section~\ref{sec:propagation-3}, the discarded part of \(Z_0/s^2\) has expectation \(O(\sqrt{s_0^5/V}/s)=o(1)\) by exposing the small endpoint first and using~\eqref{eq:size-tail}.
The retained squared product sum divided by \((s/S)^2\) tends to one by the same truncation, \eqref{eq:projection} and the variance bound.
Contracting the fitted residual against \(P\) costs at most \(\sigma_2 O_P(K^{-9})=o_P((s/S)^2)\), and \(\sum P Y=Z_0/S^2\). Thus the Frobenius estimate together with this concentration gives \(\widehat c\to\kappa\) in probability as well.

In particular, under just \(n^2=o(s)\) and \(s=o(S)\), all three arrays in~\eqref{eq:E} satisfy
\[
   K^2 E\sum_{A\ne B} P_{AB}Z_{AB}\to c,\qquad
   K^2 E\sum_{A\ne B} P_{AB}^2\to 1,\qquad K=S/s.
\]
For \(Z=N/S\) the first expression is \(E Z_0/s^2\). Symmetry gives the directional result.
For \(Z=Y_w\) it equals \(s^{-2}E[T|C(w)|\mathbf{1}_{\{C(0)\ne C(w)\}}]\). By~\eqref{eq:9} on the torus with constant weight, this differs from \((\chi_{\mathbb{T}}/s)^2\) by at most \(U_3(w)\to0\). The last assertion follows from \(K\sigma_2\to1\) in \(L^2\) and \(K^2 E\sigma_4\to0\) by~\eqref{eq:69}--\eqref{eq:70} and the variance calculation in Section~\ref{sec:entrance-data-1}.
In dimensions \(d\ge8\) these signed estimates therefore hold even on some scales where the absolute estimate in~\eqref{eq:E} fails.

\subsection{Joint growth of volume and susceptibility}\label{sec:propagation-5}

\begin{proposition}[Sufficient entrance condition]\label{prop:sufficiency}
Assume~\eqref{eq:T} and write \(G(p)=\tau_p^{*4}(0)\). Suppose \(s=s(n)=\chi(p)\), \(n^2/s\to0\), \(s/S\to0\), and
\begin{equation}\label{eq:sufficient}
                          V G(p)/s^4\longrightarrow0.
\end{equation}
For each choice \((Y,c)=(Z,c)\) in~\eqref{eq:E}, one has
\begin{equation}\label{eq:80c}
  \begin{aligned}
   E\sum_{A\ne B}P_{AB}|Y_{AB}-cP_{AB}|^2&=o((s/S)^6),\\
   E\sum_{A\ne B}P_{AB}|Y_{AB}-cP_{AB}|&=o((s/S)^2).
  \end{aligned}
\end{equation}

Under the first two scale assumptions the second estimate requires \(s^4/V\to\infty\). Moreover the first estimate in~\eqref{eq:80c} implies the second even without~\eqref{eq:sufficient}.
\end{proposition}

\begin{proof}
Write \(K=S/s\to\infty\). All errors in this proof are along the given sequence.
We detail the uniformity issues because the estimate of the Fourier sum in Section~\ref{sec:entrance-data-2} was made at fixed \(K\). The moment proof in Section~\ref{sec:entrance-data-1} gives \(0\le E(L-T)/s\le C K^{-3}\) and \(0\le E(L^2-T^2)/s^3\le C K^{-3/2}\) directly from~\eqref{eq:69}--\eqref{eq:70}.
Thus~\eqref{eq:amplitudes} and the displayed variance bound there give \(K^3\sigma_3\to\rho\) in \(L^2\), \(E\sigma_2^2=O(K^{-2})\), and \(K^6 E\sigma_6=O(K^{-3})\). The \(\ell^1\) proof of~\eqref{eq:square-projection} remains valid by~\eqref{eq:68}, the preceding loss bound and~\eqref{eq:74}, whose right hand side is \(O(s^2/V)=o(1)\) for each fixed offset.

For the upgrade to the norm \([2]\), use the pointwise upper bound of Section~\ref{sec:entrance-data-2} and~\eqref{eq:58} directly,
\[
   0\le h_{L,M}(z)\le U_2(z)/s^2\le C/V+\tau_p^{*2}(z)/s^2.
\]
The squared \([2]\)-norm of the last term is at most \(V G(p)/s^4\), since the sum of squares over centered representatives is bounded by the full lattice sum.
Clip at \(C/V\), enlarging \(C\) to exceed the limiting density.
The clipping error tends to zero in \([2]\) by~\eqref{eq:sufficient} and in \(\ell^1\) by Cauchy--Schwarz.
For the clipped difference from the limit, the squared \([2]\)-norm is at most \(2C\) times the \(\ell^1\)-norm.
This supplies~\eqref{eq:square-projection} in the joint limit.

In~\eqref{eq:C1} the sum of the majorant \(U_1(z-e)U_2(z)\) tends to \(T_c(e)\), by \(R_3(s,e)\le C K^{-3}\), and every fixed summand converges by~\eqref{eq:58}.
The different-lift bound \(R_2(s,z)\le C s^2/V\) vanishes.
Hence for each fixed \(M\), taking \(n\to\infty\) before the local radius and inner box cutoffs gives zero error from the sum by~\eqref{eq:63}, and \(C/M\) then tends to zero.
This proves~\eqref{eq:76} along the sequence.
For \(|w|\to\infty\), \(U_3(w)\to0\) directly.

The second-moment proof of Sections~\ref{sec:contacts-2}--\ref{sec:contacts-4} takes only finite pattern sums at fixed radius, uses~\eqref{eq:square-projection} and then sends that radius to infinity.
The three inner product identities of Section~\ref{sec:contacts-3} and their displacement versions in Section~\ref{sec:contacts-4} therefore give the first assertion in~\eqref{eq:80c}.
The deduction of the second assertion from the first uses only \(E\sigma_2^2=O(K^{-2})\), the small-cluster bound~\eqref{eq:78} and exposure, exactly as in Section~\ref{sec:propagation-1}.
All three are available without~\eqref{eq:sufficient}.
Take \(n\to\infty\) at fixed \(\eta\), then \(\eta\downarrow0\).

To prove the necessary condition, on any subsequence with \(s^4/V\le M<\infty\), choose \(u>0\) such that \(4cu^2 M\le1/2\). Restrict to components with \(|A|/s^2\in[u,2u]\) and set \(B_u=\sum_{\mathrm{restricted}} X_A^2\). For two such components,
\(S cP_{AB}\le4cu^2s^4/V\le1/2\). The distance from this number to any nonnegative integer is at least the number itself. Hence \(|Y_{AB}-cP_{AB}|\ge cP_{AB}\) and
\[
   K^2 E\sum_{A\ne B}P_{AB}|Y_{AB}-cP_{AB}|
   \ge c (K E B_u)^2-c K^2 E\sigma_4.
\]
The last term vanishes by~\eqref{eq:70}.
Rooting gives \(K E B_u=E[(T/s)\mathbf{1}_{\{T/s^2\in[u,2u]\}}]\). For each bounded Lipschitz function \(g\) on \([0,\infty)\), replacing \(T\) in \(E[(T/s)g(T/s^2)]\) by \(L\) costs at most
\[
   \|g\|_\infty E(L-T)/s+\operatorname{Lip}(g)E[L(L-T)]/s^3=o(1)
\]
by~\eqref{eq:69} and the second-moment loss bound.
The lattice expression tends to \(E g(\rho Z^2)\) for a standard normal \(Z\), by Proposition~\ref{prop:amplitudes}.
Approximate the interval indicator from both sides with linear ramps and take their widths to zero, since there are no atoms at its endpoints.
Thus \(K E B_u\to P(\rho Z^2\in[u,2u])>0\), contradicting the second estimate in~\eqref{eq:80c}.
This proves the necessity.
\end{proof}

For example, \(s=S/\log S\) satisfies all three hypotheses for every \(d>6\), by Corollary~\ref{cor:integral}.
At this entrance~\eqref{eq:amplitudes} gives \(S(p_c-p_0)/K\to C_\chi\) and \(\alpha\le C_D K/S\). The combination of~\eqref{eq:descendants} with \(L=K\) and~\eqref{eq:80c} therefore also proves~\eqref{eq:C} by a single limit.
The earlier iterated proof needs no joint growth hypothesis.

By Corollary~\ref{cor:integral} and~\eqref{eq:amplitudes}, \eqref{eq:sufficient} is equivalent to the first line of~\eqref{eq:E} under the two scale assumptions.
In dimension seven \(VG/s^4\asymp (n^2/s)^{7/2}\to0\). In dimension eight \(G\asymp\log s\asymp\log n\), and for \(d\ge9\) we have \(G\asymp1\). Section~\ref{sec:lower-bound} proves the converse directly in probability and in particular establishes necessity of the logarithm in dimension eight.

\section{Coupling first connection times}\label{sec:coupling}

In a finite multiplicative coalescent, each unordered pair of masses \(x,y\) merges at rate \(xy\). Equivalently, give the initial pairs independent exponential clocks of rates \(x_i x_j\) and add the corresponding edges when the clocks ring.
Component masses are sums of the initial masses.
The equivalence follows from memorylessness and additivity of rates.
We use this construction to compare entire partition paths.

\subsection{A bound on the mass reached from one vertex}

For a list \(\mathbf{x}\) put \(H_\delta(\mathbf{x})=\sum_i x_i\min(x_i,\delta)\).
This is nondecreasing under mergers by monotonicity of the second factor. At every torus parameter up to \(p_c+D/S\), \eqref{eq:78} gives
\begin{equation}\label{eq:81}
   E H_\delta\le c_D\sqrt\delta\quad(0<\delta\le1),
\end{equation}
by rooting, since \(H_\delta\) has expectation \(S E\min(T/S^2,\delta)\), and summing the tail gives the bound also for \(\delta S^2<1\). In particular the expected supremum, over the whole window, of \(\sum_{X_A\le\delta}X_A^2\) is at most \(c_D\sqrt\delta\), by domination by the terminal \(H_\delta\).

If \(H_\delta(\mathbf{x})\le b\) and \(Rb<1/2\), the expected mass reached from \(i\) by time \(R\) in the product graph is at most \(C_*x_i\), where
\begin{equation}\label{eq:82}
   C_*=\sum_{j=0}^{\lfloor b/\delta^2\rfloor}\sum_{q\ge j}
   \binom qj R^q (b/\delta)^{2j} b^{q-j}
   =\sum_{j=0}^{\lfloor b/\delta^2\rfloor}
   \frac{[R(b/\delta)^2]^j}{(1-Rb)^{j+1}} .
\end{equation}
Indeed, for a simple path of length \(q\) from \(i\), bounding the edge probabilities by \(R x_k x_l\) and weighting by the destination mass gives \(x_i R^q\) times the product of squared masses of the subsequent sites.
At most \(b/\delta^2\) sites have mass at least \(\delta\), of total mass at most \(b/\delta\). For paths with \(j\) such sites after \(i\), choose their positions and drop distinctness in the two sums.
The smaller sites have squared sum at most \(b\). This gives~\eqref{eq:82}, including the singleton path.

\subsection{Switching between the two dynamics}\label{sec:coupling-1}

Consider a finite set of atoms with positive weights \(w_a\). Let the true partition process \(\mathfrak{T}\) start at a specified partition and merge unordered blocks \(i,j\) at rates \(r_{ij}\) depending on the partition, with block masses equal to the sums of their atom weights.
Let \(\mathfrak{M}\) start identically and have product rates.
Work up to a deterministic time \(T\le R\). For two entire partition paths define
\[
   d_{\mathrm{pair}}(\mathfrak{U},\mathfrak{V})=
   \sum_{a,b} w_aw_b\sup_{0\le t\le T}
   \big|\mathbf{1}_{\{a\sim_{\mathfrak{U}(t)} b\}}-\mathbf{1}_{\{a\sim_{\mathfrak{V}(t)} b\}}\big|.
\]
This sums the weights of ordered pairs whose connection times disagree, with all times beyond \(T\) identified.
It satisfies the triangle inequality.
If \(x_i\) are the current true block masses, put
\[
   E_0=\sum_{i\ne j} x_ix_j|r_{ij}-x_i x_j|.
\]
\begin{lemma}[Comparison of connection times]\label{lem:switch}
Let \(\zeta\) be the first time \(H_\delta\) of the true list exceeds \(b\), including time zero and taking \(+\infty\) for no crossing.
For \(Rb<1/2\) there is a coupling satisfying
\begin{equation}\label{eq:coupling}
   E[\mathbf{1}_{\{\zeta>T\}}d_{\mathrm{pair}}(\mathfrak{T},\mathfrak{M})]
   \le C_*^2 E\int_0^T \mathbf{1}_{\{t<\zeta\}} E_0(t)\,dt,
\end{equation}
with precisely the constant \(C_*\) above. This also holds for random common starting partitions by conditioning.
\end{lemma}

\begin{proof}
Use independent Poisson rings of rates \(w_aw_{a'}\) for unordered distinct atoms.
All such rings are used for \(\mathfrak{M}\). In the true partition accept a ring between distinct blocks with probability \(\min(1,r_{ij}/(x_ix_j))\) by an independent uniform mark.
Add additional mergers in the true process at rates \((r_{ij}-x_ix_j)_+\). These can be proposed by a further independent Poisson process of constant rate bounding their total over all states, selecting a pair or doing nothing by an independent mark.
Thus all event times are taken from a fixed finite-rate superposition.
Internal rings have no effect.
This construction gives the required marginal rates.

For each successive event time \(t\), form a path which agrees with the true path through that event and thereafter uses all base rings and no extra events.
The path before the first switch is \(\mathfrak{M}\), and the last is \(\mathfrak{T}\), including the case of no rings.
Two consecutive paths agree before the switch.
Starting from the true pre-event partition, they differ only if one uses a merger of \(i,j\) at \(t\) that the other omits.
Thereafter both use the same base rings.
The coarser path at every later time equals the finer one with the two current descendants of \(i,j\) identified.
This follows by adding the one extra edge to the same growing graph.

Condition on all rings and marks through the event, including its type.
The remaining base rings are fresh by independent exponential waiting times.
For any ordered pair ever affected in the future, in the unforced graph its two atoms must lie in the two different descendants at some time, in one order or the other.
The paths witnessing these memberships are vertex-disjoint then and survive through \(T\). After contracting the pre-event blocks, edges at \(T\) in this future graph are independent with probabilities \(1-\exp(-(T-t)x_hx_k)\). Apply BK to reachability from \(i\) to the first atom and from \(j\) to the second, allowing empty paths.
The expected ordered weight for this orientation is at most the product of the two expected reached masses, at most \(C_*^2 x_ix_j\) by the simple-path estimate~\eqref{eq:82}, whenever the pre-event list satisfies \(H_\delta\le b\). Reversal supplies a factor two.
This bounds the sum with the supremum \emph{inside} it.

On \(\{\zeta>T\}\) telescope by the triangle inequality.
Drop this terminal indicator on the nonnegative individual bounds, retaining only the condition of no earlier crossing just before each event.
This condition includes the possible crossing jump and uses no future information.
The rate of mismatches for the pair \(i,j\) is exactly \(|r_{ij}-x_ix_j|\). Summing the conditional bounds gives~\eqref{eq:coupling}, with the factor two absorbed into the ordered sum.
More explicitly, index events by their successive numbers, condition at each event as above and sum nonnegative expectations.
The remaining pre-event costs integrate against the asserted rates by subdivision into intervals of length \(h\). At fixed finite system the probability of at least two proposals is \(O(h^2)\), their expected number on that event is \(O(h^2)\), and possible costs are bounded.
The one-proposal term is the rate times \(h+O(h^2)\) after averaging its mark.
Taking the mesh to zero gives the integral.
The proof never conditions the future graph on the event of no crossing.
\end{proof}

\subsection{From labelled partitions to ranked masses}\label{sec:coupling-2}

At any time let \(x_i,y_j\) be the block masses of two partitions of the same atoms, and \(z_{ij}\) the total mass in each intersection. Set
\[
   U=\sum_i x_i^2,\qquad W=\sum_j y_j^2,\qquad Z=\sum_{i,j}z_{ij}^2,
   \qquad \mathcal{E}=U+W-2Z .
\]
The quantity \(\mathcal{E}\) is the total ordered atom-pair weight on which the two equivalence relations disagree.
It bounds \(\|x^\downarrow-y^\downarrow\|_2^2\). Indeed the matrix \(z_{ij}^2/(x_i y_j)\) on positive blocks has row and column sums at most one by \(z_{ij}\le\min(x_i,y_j)\). Its sum on any rectangle is at most the smaller side cardinality.
Integrate this inequality on the rectangles \(\{i:x_i>a\}\times\{j:y_j>b\}\) over \(a,b\ge0\). The left side becomes \(Z\), and the right side is the scalar product of the ranked lists.
Taking the supremum over time gives the deterministic bound
\begin{equation}\label{eq:ranking}
   \sup_{0\le t\le T}\|\mathbf{x}_{\mathfrak{U}}(t)-\mathbf{x}_{\mathfrak{V}}(t)\|_2^2
   \le d_{\mathrm{pair}}(\mathfrak{U},\mathfrak{V}),
\end{equation}
where the lists on the left are ranked.
The supremum may be taken separately for each pair on the right, which is why~\eqref{eq:coupling} also controls first connection times.

Consider any deterministic interval of probabilities \([p_i,p_f]\) inside \(|p-p_c|\le D/S\). Use the clock
\[
   v=\kappa S\log\frac{1-p_i}{1-p}.
\]
Conditioned on the current partition and its history, crossing bonds are still closed and their residual labels are independent uniforms above the present threshold.
In particular their conditional survival for an additional time \(h\) is \(e^{-h/(\kappa S)}\). Thus the true process has rates \(r_{AB}=N_{AB}/(\kappa S)\). Start the comparison graph at the same random partition with atom weights \(S^{-2}\) on the original vertices.
For its terminal time \(T\), bounded by a constant \(R=R(D)\), \eqref{eq:C} gives
\[
   a_n=E\int_0^T E_0(v)\,dv
   \le \frac{R}{\kappa}E\sup_{|p-p_c|\le D/S}
          \sum_{A\ne B} P_{AB}|N_{AB}/S-\kappa P_{AB}|=o(1).
\]
Choose \(b>0\) with \(Rb<1/2\). Monotonicity of \(H_\delta\) on the true path, \eqref{eq:81} and~\eqref{eq:coupling} give
\[
   P\{d_{\mathrm{pair}}(\mathfrak{T},\mathfrak{M})>\varepsilon\}
   \le C_D\sqrt\delta/b+C_*^2 a_n/\varepsilon .
\]
First let \(n\to\infty\) at fixed \(\delta>0\), then \(\delta\downarrow0\). The coupling itself is independent of the thresholds.
With \(p_i=p_{\theta_-}\), \(p_f=p_{\theta_+}\), the pair distance is exactly the left side of~\eqref{eq:P1}, by right continuity and monotonicity of the two relations.
By~\eqref{eq:ranking} this also proves uniform closeness in probability of the two ranked paths, for any of the indicated intervals.

\section{Entrance from subcritical percolation}\label{sec:entrance-law}

Fix \(\theta\in\mathbb{R}\), \(p_f=p_c(1+\theta/S)\), and fix \(K\) large enough that \(p_{n,K}<p_f\) eventually. Run torus percolation from \(p_{n,K}\) in time
\begin{equation}\label{eq:clock-entrance}
   r=S\kappa\log\frac{1-p_{n,K}}{1-p},\qquad
   R_{n,K}=S\kappa\log\frac{1-p_{n,K}}{1-p_f}
         =K+p_c\theta/C_\chi+o_n(1),
\end{equation}
by~\eqref{eq:amplitudes}.
For each fixed \(K\), the interval considered lies in \(|p-p_c|\le D/S\) for any sufficiently large \(D=D(K,\theta)\). Write \(P_q F(x)\) for the expectation of \(F\) after coalescent time \(q\) from a finite list \(x\). By Section~\ref{sec:coupling-2}, for every bounded Lipschitz function \(F\) on \(\ell^2_\downarrow\),
\begin{equation}\label{eq:84}
   E F(\mathbf{X}(p_f))-E P_{R_{n,K}}F(\mathbf{X}(p_{n,K}))\longrightarrow0.
\end{equation}
This comparison uses an auxiliary entrance in the proof of~\eqref{eq:C}. The limit in that auxiliary parameter has already been taken for each fixed \(D\).

\subsection{Normalization of the excursion law}

Consider a sequence of deterministic finite positive mass lists \(x_i\) and times \(q\) with
\begin{equation}\label{eq:aldous}
  \begin{gathered}
   a=\sum_i x_i^2\to0,\qquad a^{-3}\sum_i x_i^3\to\rho\in(0,\infty),\\
   \max_i x_i/a\to0,\qquad q-a^{-1}\to\lambda\in\mathbb{R}.
  \end{gathered}
\end{equation}
Apply Aldous's entrance theorem \cite[Proposition~4, p.~817]{Aldous} to \(y_i=c x_i\) and \(q'=q/c^2\), where \(c=\rho^{1/3}\). This leaves the edge parameters \(q'y_i y_j=q x_i x_j\) unchanged.
With \(S_j(y)=\sum_i y_i^j\), \eqref{eq:aldous} gives \(S_2(y)\to0\) and
\[
   \frac{S_3(y)}{S_2(y)^3}\to1,\qquad
   q'-\frac1{S_2(y)}\to\rho^{-2/3}\lambda,\qquad
   \frac{\max_i y_i}{S_2(y)}\to0.
\]
Consequently the ranked masses at time \(q\) in the original units converge in law in \(\ell^2_\downarrow\) to \(Z=\rho^{-1/3}\Gamma(\rho^{-2/3}\lambda)\). Equivalently these are the excursion lengths of
\begin{equation}\label{eq:86}
   W(u)=\sqrt\rho B(u)+\lambda u-\rho u^2/2.
\end{equation}
Indeed, the substitution \(u=\rho^{-1/3}v\) followed by division of heights by \(\rho^{1/3}\) gives the Brownian process defining \(\Gamma(\rho^{-2/3}\lambda)\).

\subsection{Random initial lists}

Fix \(\theta\), put \(\lambda=p_c\theta/C_\chi\), and use \(p_0=p_{n,K}\), \(q=R_{n,K}\) as in~\eqref{eq:clock-entrance}.
Define the error for a nonempty finite list \(x\) of positive masses and a time \(q\ge0\) by
\[
   e(x,q)=a+\left|a^{-3}\sum_i x_i^3-\rho\right|
                +\frac{\max_i x_i}{a}
                +\left|q-a^{-1}-\lambda\right|,\qquad a=\sum_i x_i^2.
\]
For a bounded Lipschitz function \(0\le F\le1\) set
\[
   \omega_F(h)=\sup_{x,q:\,e(x,q)\le h}|P_qF(x)-E F(Z)|,
\]
taking zero for an empty supremum.
The deterministic entrance theorem implies \(\omega_F(h)\to0\) as \(h\downarrow0\). Otherwise a sequence violating this assertion would satisfy~\eqref{eq:aldous}.
By~\eqref{eq:entrance} and~\eqref{eq:clock-entrance}, for every \(h>0\),
\[
   \lim_{K\to\infty}\limsup_{n\to\infty}
   P\{e(\mathbf{X}(p_0),q)>h\}=0 .
\]
In this expression we omit zero entries and use \(q-a^{-1}-\lambda=(q-K-\lambda)+(K-a^{-1})\). Control of the \emph{absolute} error in the reciprocal in~\eqref{eq:entrance} is crucial here.
Conditioning on the initial list and using~\eqref{eq:84} gives
\[
   \limsup_n |E F(\mathbf{X}(p_f))-E F(Z)|
   \le \omega_F(h)+\limsup_n P\{e(\mathbf{X}(p_0),q)>h\}.
\]
The left side is independent of \(K\). Send \(K\to\infty\), then \(h\downarrow0\). Bounded Lipschitz tests determine weak convergence in this separable metric space, proving~\eqref{eq:M}.

\section{Convergence of the mass process in path space}\label{sec:trajectories}

We use the Skorokhod \(J_1\) topology on \(I\). Convergence means that increasing continuous bijections of \(I\) fixing the endpoints can make both the maximal time displacement and the maximal state error tend to zero.
The coupling in Section~\ref{sec:coupling-2} already controls the latter error with no change of time.
We now pass to the limit in the product graph.

\subsection{The time parameter}\label{sec:trajectories-1}

Let \(I=[\theta_-,\theta_+]\). Use time
\begin{equation}\label{eq:clock-window}
   v=v_n(\theta)=\kappa S\log\frac{1-p_{\theta_-}}{1-p_\theta}
         \longrightarrow (p_c/C_\chi)(\theta-\theta_-)
\end{equation}
uniformly on \(I\) by Taylor expansion and the definition of \(\kappa\). Conditional on its initial list, the comparison process has the product graph law in this time variable.
Its maximal distance from \(\mathbf{X}_n\) converges to zero in probability by~\eqref{eq:ranking} and~\eqref{eq:P1}.

\subsection{The transition on square-summable lists}\label{sec:trajectories-2}

Given \(x\in\ell^2_\downarrow\), put independent mean-one exponential variables \(E_{ij}\) on unordered pairs of positive indices.
At time \(v\ge0\) include edge \(ij\) if \(E_{ij}\le v x_ix_j\). Write \(C_v(x)\) for the ranked sums over connected components, including isolated vertices.
Let \(C_v^{(m)}(x)\) use the first \(m\) vertices only, padded by zeros.
For a convergent sequence \(x^{(n)}\to x\) let \(z\) range over that sequence and its limit.
For each fixed \(T>0\),
\begin{equation}\label{eq:truncation}
   \lim_{m\to\infty}\sup_z E\sup_{v\le T}
         \|C_v(z)-C_v^{(m)}(z)\|_2^2=0.
\end{equation}
For a simple path \((i_1,\ldots,i_j)\), including a singleton, its probability at \(T\) times the endpoint product \(z_{i_1}z_{i_j}\) is at most \(T^{j-1}\prod_{a=1}^j z_{i_a}^2\). Put \(M=\sup_z\sum_i z_i^2\), and choose \(b\) so \(\sup_z\sum_{i>b}z_i^2\le\eta<1/T\). Such \(b\) exists by norm convergence.
For paths having \(h\) indices among the first \(b\), summing the products is bounded by \(\binom{j}{h}M^h\eta^{j-h}\), after fixing the positions and dropping distinctness.
Since \(0\le h\le\min(j,b)\), the series with the time factors converges.
Thus the ordered weight of connected pairs at \(T\) is finite almost surely by the path union bound, giving square summability at all earlier times as well.
The bound for paths touching an index above \(m\) tends uniformly to zero.
At fixed \(j\) use \(jM^{j-1}\sup_z\sum_{i>m}z_i^2\) before the time factor, and for the remaining \(j\) use the summable bound.

Each truncated component is contained in a full one.
Match each full component to its largest retained subcomponent, if any.
Their mass product dominates the sum of squared retained masses within it.
Sorting maximizes the scalar product, hence the squared distance is at most the full squared norm minus the truncated squared norm.
This difference counts the weight of connected pairs lost by truncation, each witnessed by a path touching an omitted vertex and present at \(T\). The path bound proves~\eqref{eq:truncation}.
For fixed \(z\) the random sum over all present paths weighted by endpoint products is finite almost surely.
Its omitted tail tends to zero almost surely.
Thus finite paths of ranked masses approximate the process uniformly in time, giving right continuity and left limits.
At any deterministic time the process is almost surely continuous because every finite truncation has this property.

At fixed \(m\), couple a convergent sequence of starting lists by the same exponentials.
Finite edge times converge almost surely, tending to infinity when the limiting product is zero.
Distinct finite limiting times almost surely differ and avoid the deterministic endpoints.
Align the times by piecewise linear interpolation.
The maximal time displacement vanishes, and the masses at aligned times converge uniformly by finite summation and the contraction property of sorting.
This also proves \(J_1\) convergence after composition with~\eqref{eq:clock-window}, since the inverse images of interior arrival times converge.
For the full graphs use~\eqref{eq:truncation} with a common upper bound \(T\) on the maps and then let \(m\to\infty\). This proves continuity in law for the path and for each fixed-time transition.
For example, in the common coupling the triangle inequality and~\eqref{eq:truncation} give convergence in probability in \(J_1\).

For finite lists the exponential construction has the multiplicative Markov transitions by memorylessness.
For bounded continuous functions of states at successive deterministic times, replace the last function by its transition expectation at the preceding state in the finite identity.
The finite transition equals the one just constructed on zero-padded lists.
The continuity just proved and almost sure continuity at deterministic times allow passage to the limit on both sides.
A monotone class argument gives the Markov property of the constructed process.

By~\eqref{eq:M} the initial lists at \(\theta_-\) converge in law.
The comparison process conditional on its initial list has the graph law above.
To pass to random initial lists, apply a bounded continuous path test.
Its expected value starting from \(z_n\) with time map \(v_n\) converges whenever \(z_n\to z\) to the expectation starting from \(z\) with the limiting time map.
Convergence of these functions is uniform on compact sets by sequential compactness, and the limit is continuous.
The initial laws are tight by~\eqref{eq:M}, since \(\ell^2_\downarrow\) is a closed subset of the Polish space \(\ell^2\).
This gives convergence of the unconditional path tests.
Uniform closeness from Section~\ref{sec:coupling-2} transfers convergence to the true process.
Indeed a bounded continuous test varies uniformly little between a point of a fixed compact set and any sufficiently close point, and the convergent comparison laws are tight in the Skorokhod space.
Equivalently, for a closed set use its closed \(\epsilon\)-neighborhood for the comparison path and then send \(\epsilon\) to zero.

Evaluation at any fixed time is almost surely continuous for the limit.
Applying~\eqref{eq:M} gives the stated marginals there, so the Markov path laws are consistent on nested intervals.
After multiplying masses by \(\rho^{1/3}\) and using \(\lambda=\rho^{-2/3}p_c\theta/C_\chi\) as time, the rates are the products of the rescaled masses and the marginals are \(\Gamma(\lambda)\). This proves~\eqref{eq:P} and finishes Theorem~\ref{th:masses}.

\section{Spatial pair counts in the scaling window}\label{sec:counts}

The statistic \(D_n\) counts ordered pairs within components.
Its jumps count pairs across two components just before they merge.
The distinction between these two types of counts is essential.
We prove the sufficiency and the limit statements of Theorem~\ref{th:plateau} by comparing the jumps to those of \(Q_n\) and fixing the integration constant at a subcritical entrance.

\subsection{Spatial bounds and a third moment of contacts}\label{sec:counts-1}

For a shortest torus representative write \(k_j(z)=(1+|z|)^{j-d}\) for \(j=2,4,6\). The torus bound \(k_2*k_2\le C k_4\) follows by lifting the two displacements to the centered box.
Their sum has only boundedly many possible lifts of the target, each at least as long as a shortest lift.
Apply the lattice bound of Section~\ref{sec:fourier} to each.
In particular \(\sum k_2=O(n^2)\), \(k_4^2\le k_2\) and \(\sum k_4^3\le C\) since \(d>6\). Constants below may depend on the fixed window \(D\). Put \(\tau=\tau_{\mathbb{T},p}\) and \(b=\tau^{*2}\) in this section.
Uniformly for \(p\le p_c+D/S\),
\begin{equation}\label{eq:window-bound}
   \tau(z)\le C_D(k_2(z)+S^{-2}),\qquad
   b(z)\le C_D(k_4(z)+S^{-1}),\qquad \sum_z b(z)^3\le C_D .
\end{equation}
To see this take \(p_-=p_c-1/S\). By~\eqref{eq:amplitudes}, \eqref{eq:decay}, \eqref{eq:projection}, \eqref{eq:58}, \(\tau_-=\tau_{\mathbb{T},p_-}\le C(k_2+S^{-2})\). For \(p\ge p_-\) represent the higher state as the union of the lower one and independent added bits of parameter \((p-p_-)/(1-p_-)\). Split a simple open path at its first edge absent at the lower parameter.
The prefix uses old edges, the splitting edge uses an added bit, and the suffix uses either type.
Dropping the absence constraint and using BK gives
\[
   \tau\le\tau_-+(C_D/S)\tau_-*J*\tau.
\]
The constant part of \(\tau_-\) in the convolution contributes at most \(C_D S^{-2}\) by~\eqref{eq:78a}.
For \(H=k_2+S^{-2}\) one has \(k_2*J*H\le C n^2 H\), using \(k_4\le C n^2 k_2\) and comparability under bounded shifts.
Thus \(\max_z \tau(z)/H(z)\le C_D+C_D(n^2/S)\max_z \tau(z)/H(z)\). Absorb the last term since \(n^2=o(S)\). Smaller parameters follow by monotonicity.
Convolving gives the second bound, using \(V=S^3\) and \(n^2\le S\). Cubing and summing gives the third.

For any displacement \(w\), use \(Y_w\) from Section~\ref{sec:contacts-4}. We need the bound
\begin{equation}\label{eq:91}
   \sup_w E\sum_{A\ne B} P_{AB}(Y_w)_{AB}^3\le C_D .
\end{equation}
Translate the first of three tails to zero.
If the others are \(z,y\), the three heads have the same relative positions.
Expose the first cluster, then dominate the other by an unrestricted copy.
The left side before taking the supremum is at most
\[
   \frac{V}{S^7}\sum_{z,y} H(z,y)^2,\qquad
   H(z,y)=E[T\,\mathbf{1}_{\{z,y\in C(0)\}}] .
\]
For \(L(z,y)=\sum_a\tau(a)\tau(z-a)\tau(y-a)\), expanding the square gives \(\sum_{z,y}L(z,y)^2=\sum_a b(a)^3\). A tree on \(0,z,y\) and the extra size mark has three binary resolutions, including coincident sites by zero arms.
Sum the mark first.
Each resolution costs \(\chi_{\mathbb{T}}\) times a copy of \(L\) with one of its three factors \(\tau\) replaced by \(b\). Indeed, removing the free leaf leaves a vertex of degree two on one of the three arms.
Replacing the factor amounts to convolving by \(\tau\) in \(z\), in \(y\), or by simultaneous shifts of \(z,y\) for the factor at the root.
The triangle inequality in the square norm bounds each by \(\chi_{\mathbb{T}}\|L\|_2\). Thus \(\|H\|_2\le 3\chi_{\mathbb{T}}^2\|L\|_2\le C_D S^2\). Since \(V/S^7=S^{-4}\), this proves~\eqref{eq:91}.
The same estimate holds for \(Y=N_{AB}/S=\sum_e Y_e\) by the power-mean inequality.

There is a useful \emph{unweighted} cubic estimate.
For all \(w\), translating the first of three tails to zero, exposing its cluster and dropping the corresponding deletion for the other cluster gives
\begin{equation}\label{eq:91a}
  \begin{aligned}
   E\sum_{A\ne B}(Y_w)_{AB}^3
   &\le \frac{V}{S^3}\sum_{z,y}P(0\leftrightarrow z,\ 0\leftrightarrow y)^2\\
   &\le \sum_{z,y}\left(\sum_a\tau(a)\tau(z-a)\tau(y-a)\right)^2\\
   &=\sum_a b(a)^3\le C_D.
  \end{aligned}
\end{equation}
Indeed the three heads have the same relative positions as the three tails.
The second inequality splits the tree at a branch vertex, and \(V=S^3\). To get the equality expand at \(a,a'\), sum over \(z,y\) giving \(b(a-a')^2\), then sum at fixed difference.
Coincidences of sites are allowed via paths of length zero.
The same bound holds for \(Y\) by convexity over its finitely many directions.
Also \(\sum_{A\ne B}P^3\le(\sum_A X_A^3)^2\le Q_n^3\), bounded in expectation by~\eqref{eq:78a}.

In particular~\eqref{eq:propagation} also holds in the following squared form, with the time supremum outside the expectation.
For each discrepancy in Section~\ref{sec:propagation-1},
\[
   \sup_{|p-p_c|\le D/S}E\sum_{A\ne B} P_{AB}|d(A,B)|^2\longrightarrow0.
\]
Indeed Cauchy--Schwarz bounds the square of this expectation at fixed \(p\) by the product of the corresponding first and third absolute moments.
The first vanishes uniformly by~\eqref{eq:propagation}.
The third is bounded by~\eqref{eq:91}, \(\sum P^4\le\sigma_2^4\) and~\eqref{eq:78a}.

\subsection{Comparing jump increments}\label{sec:counts-2}

Write \(Y=N/S\) and suppress the ordered pair indices on \(P,Y,Y_w\). For every displacement sequence \(w=w_n\) we claim
\begin{equation}\label{eq:92}
   \sup_{|p-p_c|\le D/S} E\sum_{A\ne B}Y\,|Y_w-P|
         =o\big(1+S^2\tau_c(w)\big).
\end{equation}
The left side is \(o(1)\) if \(S k_4(w)\to0\). We give the estimates for both conclusions.

First suppose \(|w|\to\infty\). On the pairs with \(X_A,X_B\ge\eta>0\) and \(Y\le M\) the sum is at most \(M\eta^{-2}\sum P|Y_w-P|\), whose expectation vanishes uniformly by~\eqref{eq:propagation}.
On those with both masses at least \(\eta\) and \(Y>M\), use
\[
   Y|Y_w-P|\le M^{-1}Y^2(Y_w+P)
         \le \frac{C}{M\eta^2}P(Y^3+Y_w^3+P^3).
\]
The expected sum on the right is \(O_D(1/(M\eta^2))\) by~\eqref{eq:91} and \(\sum P^4\le\sigma_2^4\). Send \(M\to\infty\). For bounded \(w\) the same reasoning with \(M=1\) bounds the large-pair contribution by a constant depending on \(\eta,D\) using \(E\sum P(Y_w+P)\le C_D\). For this last bound expose the first cluster at each of the \(V\) translated pairs to get \(E\sum P Y_w\le V\chi_{\mathbb{T}}^2/S^5\), and use~\eqref{eq:78a} on \(\sum P^2\).

For the remaining pairs let \(0<\eta\le1\) and take \(X_A<\eta\). The sum of \(YP\) on them has expectation \(O_D(\sqrt\eta)\) by the same exposure with \(E[T\mathbf{1}_{\{T<\eta S^2\}}]\le C_D S\sqrt\eta\) from~\eqref{eq:78}.
For \(Y Y_w\), translate the first contact in direction \(e\) to \(0,e\) and let \(z\) be the second tail.
Put \(\tau_{\mathrm{sm}}(z)=P_{\mathbb{T},p}(0\leftrightarrow z,\ T<\eta S^2)\). Exposure of the first cluster gives
\begin{equation}\label{eq:93}
   E\sum_{\substack{A\ne B\\ X_A<\eta}}Y Y_w
   \le \frac V{S^2}\sum_e\sum_z \tau_{\mathrm{sm}}(z)\tau(z+w-e)
   \le C_D\big(\sqrt\eta+S k_4(w)+n^2/S\big).
\end{equation}
Indeed the \(S^{-2}\) part of the second factor in~\eqref{eq:window-bound} uses \(\sum_z\tau_{\mathrm{sm}}(z)\le C_D S\sqrt\eta\). Against \(k_2\) bound the first factor by \(C_D(k_2+S^{-2})\) and use the convolution and sum bounds.
Small \(B\) follows by reversal and replacing \(w\) by \(-w\).

When \(S k_4(w)\to0\), necessarily \(|w|\to\infty\), and sending \(\eta\downarrow0\) proves the absolute assertion.
For~\eqref{eq:92}, note that \(\tau_c(w)\asymp k_2(w)\) by~\eqref{eq:local-limit} and positivity at each fixed site, so
\begin{equation}\label{eq:94}
   \frac{S k_4(w)}{1+S^2\tau_c(w)}
           \le C\frac{(1+|w|)^2}{S}\le C_d n^2/S=o(1).
\end{equation}
For bounded \(w\) the denominator diverges, and for \(|w|\to\infty\) the large-pair estimate vanishes at fixed \(\eta\). Taking subsequences and then \(\eta\downarrow0\) proves~\eqref{eq:92} uniformly in the choice of displacement.

The jump of \(D_n(w,\cdot)\) on merging \(A,B\) equals \((Y_w)_{AB}+(Y_w)_{BA}\). The jump of \(Q_n\) is \(2P_{AB}\). The rate per unit \(\theta\) of this unordered merger is \(p_c Y_{AB}/(1-p_\theta)\). Thus the mean total variation of \(D_n(w,\cdot)-Q_n\) on any fixed compact interval \(I'\) is bounded by
\begin{equation}\label{eq:95}
   \int_{I'}\frac{p_c}{1-p_\theta}
         E\sum_{A\ne B}Y|Y_w-P|\,d\theta.
\end{equation}
Here total variation sums the absolute increments over all jumps.
The formula follows by conditioning over a short interval as in Section~\ref{sec:coupling}, and the two orientations account for the ordered sum.
This proves an \(o(1)\) bound in the absolute regime and \(o(1+S^2\tau_c(w))\) in general.
It also bounds the absolute difference of the two expectation derivatives pointwise by the integrand.

\subsection{Identifying the integration constant}\label{sec:counts-3}

Take \(p_0=p_{n,K}\), \(s=S/K\) with \(K\) fixed and large enough that \(\theta_0=S(p_0-p_c)/p_c\) is below \(I\) eventually.
Since \(\theta_0\to-C_\chi K/p_c\), \eqref{eq:95} applies from \(\theta_0\) through \(I\) on a fixed enlarged compact interval for each such \(K\). At entrance, by translation invariance \(E D_n(w,\theta_0)=S^2\tau_{\mathbb{T},p_0}(w)\). By~\eqref{eq:decay}, \eqref{eq:projection}, \eqref{eq:58}, and~\eqref{eq:7} integrated from \(p_0\) to \(p_c\),
\begin{equation}\label{eq:96}
   \left|E D_n(w,\theta_0)-S^2\tau_c(w)\right|
                \le C/K+C K S k_4(w).
\end{equation}
Indeed the projection and image errors are \(O(s/V)\) for \(K\ge1\). On the lattice the change is at most \(C(p_c-p_0)k_4(w)\) by the bound on \(J*\tau_c^{*2}\), and \(p_c-p_0\le C K/S\). Also \(E Q_n(\theta_0)\le1/K\).

We need the fluctuation of the empirical pair count at this same entrance. With \(\tau=\tau_{\mathbb{T},p_0}\), \(b=\tau^{*2}\), one has
\begin{equation}\label{eq:97}
   \operatorname{Var} D_n(w,\theta_0)
         \le S\left(\chi_{\mathbb{T}} b(w)^2+
                            2\sum_a\tau(a)b(a+w)^2\right).
\end{equation}
To prove it, expand the variance and translate the two starts to \(0,y\). The part where the two pairs are in distinct clusters is at most \(\tau(w)^2\) by exposure, canceling against the product of means.
For the remaining part sum the four-label tree bound for \(0,w,y,y+w\) over \(y\). Pairing \(0,w\) at one branch and \(y,y+w\) at the other gives \(\chi_{\mathbb{T}}b(w)^2\). Pairing \(0,y\) and \(w,y+w\) instead gives
\[
   \sum_{y,u,v}\tau(u)\tau(y-u)\tau(u-v)\tau(w-v)\tau(y+w-v)
          =\sum_a \tau(a)b(a+w)^2
\]
by putting \(a=u-v\). The last pairing gives \(\sum_a\tau(a)b(a+w)b(a-w)\), at most the preceding sum by symmetry and Cauchy--Schwarz.
This includes coincident labels.
The translation factor is \(V/S^2=S\).

At the entrance we have the sharper bounds
\[
   \tau\le C(k_2+s/V),\qquad b\le C(k_4+s^2/V),\qquad
   \chi_{\mathbb{T}}\le s
\]
from~\eqref{eq:decay}, \eqref{eq:projection}, \eqref{eq:58} and convolution of periodizations.
In the last sum of~\eqref{eq:97} use \(k_4^2\le k_2\) and \(k_2*k_2\le C k_4\), giving
\[
   \sum_a\tau(a)b(a+w)^2
         \le C\big(k_4(w)+(s/V)n^2+s^5/V^2\big).
\]
Consequently
\begin{equation}\label{eq:98}
   \operatorname{Var} D_n(w,\theta_0)
   \le C\left[K^{-1}(S k_4(w))^2+S k_4(w)+n^2/S+K^{-5}\right].
\end{equation}
All constants in~\eqref{eq:96}--\eqref{eq:98} are independent of \(K\) for \(n\) sufficiently large at each \(K\).

Use the square root of~\eqref{eq:98} for the mean absolute deviation.
In the regime \(S k_4(w)\to0\), \eqref{eq:96}--\eqref{eq:98} bound the upper limit of the initial mean absolute error in~\eqref{eq:W} by \(C(K^{-1}+K^{-5/2})\). The same holds for arbitrary \(w\) after division by \(1+S^2\tau_c(w)\), by~\eqref{eq:94}.
Add~\eqref{eq:95}, first letting \(n\to\infty\) for fixed \(K\), then \(K\to\infty\). This proves~\eqref{eq:W} and the uniform relative version.
In particular there is no assertion of an expectation of a spatial maximum over all displacements.

\subsection{The plateau coefficient and the joint limit}\label{sec:counts-4}

By~\eqref{eq:P}, for any deterministic \(\theta_n\to\theta\) in \(I\), \(\mathbf{X}_n(\theta_n)\) converges in law to \(\mathcal{X}(\theta)\). Indeed evaluation at converging times is continuous for a path continuous at the limit time, which holds almost surely by Section~\ref{sec:trajectories-2}.
The bounds~\eqref{eq:78a} give uniform integrability of every fixed power of the squared norm.
They also give finite moments of the limiting supremum norm, by applying path convergence to bounded truncations of that continuous functional.
Hence \(E Q_n\to F\) uniformly on \(I\), and \(F\) is continuous by dominated convergence at deterministic times.
The same argument applies to
\[
   H(x)=\|x\|_2^4-\sum_i x_i^4 ,
\]
which is continuous since \(\|x\|_4\le\|x\|_2\). Uniformity in each case follows by taking a convergent subsequence of any proposed violating sequence of times.

Since \(E D_n=S^2\tau_{\mathbb{T},p_\theta}(w)\), taking expectations in the two versions of~\eqref{eq:W} proves~\eqref{eq:W1} and the stated additive accuracy.
The merger identity gives
\[
   \frac{d}{d\theta}E Q_n(\theta)
     =\frac{p_c}{1-p_\theta}E\sum_{A\ne B} P_{AB}Y_{AB}
     =\frac{p_c}{C_\chi} E H(\mathbf{X}_n(\theta))+o(1)
\]
uniformly by~\eqref{eq:C}, \eqref{eq:78a} and \(\kappa=(1-p_c)/C_\chi\). The right side converges uniformly to the continuous expression in~\eqref{eq:W2}.
Integrating on arbitrary subintervals identifies it with \(F'\). Equation~\eqref{eq:95} and the absolute version of~\eqref{eq:92} give the derivative assertion for \(E D_n\).

Finally \(2/(d-2)<3/d\) and \(2(d-4)/(d-2)>1\) for \(d>6\). Thus the crossover fits within the torus, and \(|w|/S^{2/(d-2)}\to r\in(0,\infty]\) implies \(S k_4(w)\to0\). By~\eqref{eq:local-limit}, \(S^2\tau_c(w)\to c_d r^{2-d}\). Sending a path \(x\) to \((x,\|x\|_2^2)\) pointwise is continuous for \(J_1\) with a common time change, since aligned paths are uniformly bounded in norm.
Use~\eqref{eq:P} and~\eqref{eq:W} and the union bound for any fixed finite number of displacements.
This proves Theorem~\ref{th:plateau} apart from the necessity in~\eqref{eq:W}, which follows in Corollary~\ref{cor:tracking}.

\section{The lattice correction at shorter displacements}\label{sec:correction}

We prove Theorem~\ref{th:correction}.
All sums over torus displacements use shortest representatives.
The convergence statements in Sections~\ref{sec:correction-2}--\ref{sec:correction-6} are along any deterministic sequence \(|w|\to\infty\), unless a further condition is stated.
Constants may depend on the fixed compact time interval \(J_0\). We will first prove that after subtracting \(Q_n\) the count has an approximately affine path with a random slope.
Two subcritical observations then determine the slope.
This separates the change in short connections from the jumps of macroscopic masses.

\subsection{The lattice derivative}\label{sec:correction-1}

In this subsection use the lattice, and \(k_i(x)=(1+|x|)^{i-d}\) there. We claim uniformly for \(p_*\le p<p_c\) that
\begin{equation}\label{eq:lattice-derivatives}
   0\le \partial_p\tau_p(w)\le C k_4(w),\qquad
   |\partial_p^2\tau_p(w)|\le C k_6(w).
\end{equation}
To see this, in either graph write \(\tau\) for the corresponding two-point function, \(b=\tau*\tau\), and set
\[
   \begin{aligned}
   A_e(z,w)&=\{0\leftrightarrow z,\ e\leftrightarrow z+w,\ 0\not\leftrightarrow e\},\\
   L(z,x)&=\sum_a\tau(a)\tau(z-a)\tau(x-a).
   \end{aligned}
\]
Here \(e\) is a signed unit vector. By~\eqref{eq:6}, and its finite analogue,
\[
   (1-p)\partial_p\tau(w)=\sum_e\sum_z P_p(A_e(z,w)).
\]
In fact the displacement \(w\) fixes the head \(z+w\) given the first tail \(z\). Distinctness and BK bound the probability by \(\tau(z)\tau(z+w-e)\), giving the first estimate in~\eqref{eq:lattice-derivatives} by~\eqref{eq:decay}.

A useful bound on the \emph{expected number of changes} of \(\mathbf{1}_{A_e(z,w)}\) per unit \(p\) in the uniform-label coupling is
\begin{equation}\label{eq:100}
  \frac{1}{1-p}\left\{
   \begin{aligned}
   &\Delta (J*b)(z)\tau(z+w-e)+\Delta\tau(z)(J*b)(z+w-e)\\
   &\quad+\sum_{e'}\sum_x L(z,x)L(z+w-e,x+e'-e)
   \end{aligned}
   \right\}.
\end{equation}
Indeed each closed bond opens at hazard \(1/(1-p)\). For a creation, the post-opening root components are distinct.
One connection must use the joining bond, and the other connection already existed in a disjoint component.
Splitting the new connection immediately before and after the bond gives three disjoint open paths in the old state.
Sum the orientations of the opening bond and use BK.

A destruction requires a bond from the first cluster to the second, say \(x,x+e'\) with the first site in the cluster of 0.
The connections of the old state require trees on \(0,z,x\) and on \(e,z+w,x+e'\) in distinct clusters.
Apply the three-arm bound twice.
This includes the edge \(\{0,e\}\) itself and coincidences of labels.

On finite graphs the integral of~\eqref{eq:100} bounds the expected number of changes by conditioning on each opening label.
On the lattice one can use the finite-box argument of Section~\ref{sec:preliminaries} on compact subcritical intervals.
More explicitly, on such an interval all changes at a fixed \(z,e\) are determined by the two upper-endpoint root clusters and their incident bonds.
The number of changes is bounded by the sum of their incident edge counts, of finite expectation.
Terms for individual potential openings converge by exhaustion and the path bounds in~\eqref{eq:100} with upper-endpoint functions are summable over \(z,x\). This gives the same integrated bound, and permits termwise differentiation of the signed sum by the continuous finite-box derivative limit.

On the lattice sum the last product in~\eqref{eq:100} over \(z,x\). Expansion at the two branch points and convolution give
\begin{equation}\label{eq:101}
   \sum_{z,x}L(z,x)L(z+h,x+j)=\sum_v b(v)b(v+h)b(v+j).
\end{equation}
For \(h=w-e,\ j=e'-e\), \eqref{eq:decay}, bounded-shift comparability and \(k_4^2\le k_2\) give the bound \(C(k_2*k_4)(w)\le C k_6(w)\). The first two terms summed over \(z\) obey this same bound by~\eqref{eq:decay} for three factors.
Differentiating the factor \(1/(1-p)\) costs at most \(C k_4(w)\). This proves~\eqref{eq:lattice-derivatives}.

Consequently \(\partial_p\tau_p(w)\) has a finite limit \(L_c(w)\) from below.
Since finite paths give left continuity of \(\tau_p(w)\) at \(p_c\), integrating~\eqref{eq:lattice-derivatives} twice yields
\begin{equation}\label{eq:102}
   |\tau_p(w)-\tau_c(w)-(p-p_c)L_c(w)|\le C (p_c-p)^2 k_6(w).
\end{equation}
For~\eqref{eq:L} write \(r_0=|w|\to\infty\), fix \(M\ge1\) and take \(s=M r_0^2\). By~\eqref{eq:10}, \eqref{eq:amplitudes}, \eqref{eq:lattice-derivatives},
\[
   |L_c(w)-\partial_p\tau_{p(s)}(w)|\le C r_0^{4-d}/M.
\]
At this same parameter \(\partial_p\tau_p=\Delta R s^2\Pi_s/(1-p)\), so~\eqref{eq:local-derivative} and the radial continuum density of Section~\ref{sec:local-limit} give
\[
   \lim_{r_0\to\infty} r_0^{d-4}\partial_p\tau_{p(s)}(w)
   = C_\chi^{-1} M^{2-d/2}(g*g)(e_1/\sqrt M)
   = C_\chi^{-1}\int_0^\infty t e^{-t/M}K_t(e_1)\,dt .
\]
In the second equality substitute \(t=M v\) in the integral defining \(g*g\) with variable \(v\). Let \(M\to\infty\) by monotone convergence.
Substitution of \(1/(4at)\) gives the finite integral in~\eqref{eq:L}, since \(d>4\).

\medskip\noindent\textbf{Normalization of the derivative.}\enspace The critical derivative in Blanc-Renaudie and Hutchcroft \cite[Theorem~1.15]{BH} is given by the same pivotal sum.
To check equality with the left derivative here, couple by labels.
Each connection indicator at \(p\uparrow p_c\) converges almost surely to its critical value by finite witnesses, since almost surely no label equals \(p_c\). This gives convergence also for distinctness.
For fixed \(w\) the terms of the sum after~\eqref{eq:lattice-derivatives} are dominated by \(\tau_c(z)\tau_c(z+w-e)\), summable by Cauchy--Schwarz.
The limit therefore equals the closed pivotal sum at \(p_c\) divided by \(1-p_c\).

Write \(A_{\mathrm{BH}}G_{\mathrm{BH}}(x)\sim\tau_c(x)\) for their amplitude times their Green function.
By~\eqref{eq:local-limit} this product is asymptotic to \(h(x)=\int_0^\infty K_t(x)\,dt=c_d|x|^{2-d}\) at infinity.
With counting measure on the lattice,
\begin{equation}\label{eq:102a}
   A_{\mathrm{BH}}^2 G_{\mathrm{BH}}^{*2}(w)
   \sim \tau_c^{*2}(w)
   \sim |w|^{4-d}\int_{\mathbb{R}^d}h(y)h(e_1-y)\,dy
   =|w|^{4-d}\frac{\Gamma_{\mathrm{Eu}}(d/2-2)}{16\pi^{d/2}a^2}.
\end{equation}
Indeed both lattice functions being convolved are bounded by \(C k_2\). For \(R=|w|\to\infty\), after multiplication by \(R^{d-4}\) the two balls of radius \(\eta R\) at the endpoints cost \(O(\eta^2+R^{-2})\) for \(0<\eta<1/3\), and \(|y|>MR\) costs \(O(M^{4-d})\) for \(M>2\) by dyadic summation.
Along any subsequence where \(w/R\) converges, the remaining rescaled sum converges by uniform asymptotics away from the endpoints and Riemann summation.
The excluded spheres have measure zero, and rotation invariance makes the limiting full integral independent of direction.
Let \(\eta\downarrow0\) and \(M\uparrow\infty\). Tonelli and \(K_t*K_v=K_{t+v}\) give \(\int_0^\infty tK_t(e_1)\,dt\), evaluated above.
Thus their multiplier \(p_c^{-1}G_{\mathrm{piv}}\) of the left side in~\eqref{eq:102a} agrees with our \(C_\chi^{-1}\), giving
\[
               G_{\mathrm{piv}}=\frac{p_c}{C_\chi}
                         =\frac{\Delta p_c R_\infty}{1-p_c}.
\]
This identifies the coefficient independently of the normalization chosen for the Green function.
The factor \(p_c\) in the correction in~\eqref{eq:W3} comes from \(dp_\theta/d\theta=p_c/S\).

\subsection{Two estimates with a restricted displacement}\label{sec:correction-2}

Return to the torus.
Choose \(m_n=\lfloor n/\log n\rfloor\) and \(B_n=\{z:|z|\le m_n\}\) for all sufficiently large \(n\). Then \(|B_n|/V\to0\) and \(S m_n^{4-d}\to0\) since \(4-2d/3<0\). In~\eqref{eq:100}--\eqref{eq:101} the functions are now torus functions at \(p=p_\theta\), \(\theta\in J_0\). Uniformly for these times and signed unit vectors \(e\), writing \(h=w-e\), and uniformly over \emph{all} torus shifts \(j\), we have
\begin{equation}\label{eq:restricted}
   \begin{aligned}
   \sum_{z\in B_n}\big[b(z)\tau(z+h)+\tau(z)b(z+h)\big]&=o(1),\\
   \sum_{z\in B_n,x}L(z,x)L(z+h,x+j)&=o(1).
   \end{aligned}
\end{equation}
The first bound also holds with either \(b\) replaced by \(J*b\). In fact~\eqref{eq:window-bound} gives \(b,J*b\le C(k_4+S^{-1})\) and \(\tau\le C(k_2+S^{-2})\). The spatial product sums to at most \(C k_6(h)\) by the lattice convolution and the bounded number of lifts, as in Section~\ref{sec:counts-1}.
The other contributions are bounded by \(C(n^4/S^2+n^2/S+|B_n|/V)\), using \(\sum k_i\le C n^i\) for \(i=2,4\). This proves the first assertion.

For the second, define \(L_0\) by replacing all three factors in \(L\) by \(k_2\). Expanding the upper bounds~\eqref{eq:window-bound} gives
\begin{equation}\label{eq:104}
   L(z,x)\le C\big[L_0(z,x)
   + S^{-2}(k_4(z)+k_4(x)+k_4(x-z))+S^{-3}\big].
\end{equation}
Terms with two constant factors cost \(O(S^{-4}n^2)\le O(S^{-3})\). The squared \(\ell^2\)-norm of the middle term, summed over all \(z,x\), is at most \(C S^{-1}\sum_z k_4(z)^2=o(1)\). Indeed shell summation gives \(O(n)\) for that sum at \(d=7\), \(O(\log n)\) at \(d=8\) and \(O(1)\) for \(d\ge9\). The constant term has squared norm \(O(1)\) globally and \(O(|B_n|/V)=o(1)\) on \(B_n\times\mathbb{T}_{n,d}\), also after either shift in~\eqref{eq:restricted}.

For the remaining term \(L_0\) the squared mass is uniformly bounded and its tail in the first variable is uniformly small.
To verify this let \(\Lambda(u,v)=\sum_{a\in\mathbb{Z}^d} k_2(a)k_2(u-a)k_2(v-a)\) on the lattice.
By~\eqref{eq:101} with zero shifts and \(\tau=k_2\) we have \(\sum_{u,v}\Lambda(u,v)^2=\sum_a(k_2*k_2)(a)^3<\infty\) since \(3(d-4)>d\). Tonelli justifies the equality for these nonnegative functions.
Lift \(a\) centrally in \(L_0\), and lift both differences centrally as well.
Then \(L_0(z,x)\) is bounded by the sum of \(\Lambda(z+ni,x+ni')\) for \(i,i'\in\{-1,0,1\}^d\), by extending each sum in \(a\). Hence
\[
   \sup_n\sum_{|z|>R,x}L_0(z,x)^2
   \le C_d\sum_{|u|>R,v}\Lambda(u,v)^2\to0 .
\]
The unrestricted version follows by omitting the distance condition.
Since \(|h|\to\infty\), at least one of \(|z|,|z+h|\) exceeds \(R\) for every \(z\) eventually at each fixed \(R\). Apply Cauchy--Schwarz on these two regions, send \(R\to\infty\), and use the small restricted norms of the other terms of~\eqref{eq:104}.
This proves~\eqref{eq:restricted}.

\subsection{Splitting the jumps}\label{sec:correction-3}

Use the original uniform-label coupling.
In a state at parameter \(p_\theta\), list each oriented joining edge \(u,u+e\) between distinct components \(A,B\), with \(u\in A\). Its contribution in that orientation to the jump of \(D_n\) is \(H_{AB}(w)/S\). Split this into
\[
   a_{u,e}= S^{-1}\sum_{z\in B_n}\mathbf{1}_{\{u+z\in A,\ u+z+w\in B\}},
   \qquad d_{u,e}=H_{AB}(w)/S-a_{u,e}.
\]
Set both to zero on internal edges.
Write \(\sum_{\to}\) for the sum over oriented joining edges.
Each unordered edge has hazard \(p_c/[S(1-p_\theta)]\) in \(\theta\)-time.
The two orientations of a given edge occur together in the jump.
Its contribution to the jump of \(Q_n\) is \(P_{AB}\) per orientation.

We claim
\begin{equation}\label{eq:far}
         \sup_{\theta\in J_0}E\, S^{-1}\sum_{\to}|d_{u,e}-P_{AB}|\to0.
\end{equation}
For \(X_A,X_B\ge\eta>0\), use
\(|d_{u,e}-P_{AB}|\le |H_{AB}(w)/S-P_{AB}|+a_{u,e}\).
The first term after summation, division by \(S\) and expectation tends to zero by the large-pair proof of~\eqref{eq:92}, which required only \(|w|\to\infty\). For the second, on \(X_A\ge\eta\) use the extra weight \(|A|/(\eta S^2)\). Translating \(u\) to 0, attaching this size mark to the first arm, and bounding the distinct second cluster by a fresh copy gives
\[
   \frac1S E\sum_{\to}a_{u,e}\mathbf{1}_{\{X_A\ge\eta\}}
   \le \frac{V\chi_{\mathbb{T}}}{\eta S^4}
               \sum_e\sum_{z\in B_n} b(z)\tau(z+w-e)=o(1)
\]
by~\eqref{eq:78a}, \eqref{eq:restricted}. The presence of \(X_B\ge\eta\) alone gives the same conclusion using the other summand in~\eqref{eq:restricted}.

For \(X_A<\eta\) or \(X_B<\eta\), the \(P_{AB}\) contribution is \(O(\sqrt\eta)\) as in Section~\ref{sec:counts-2}.
For the \(d_{u,e}\) term first impose \(X_A<\eta\). Repeat~\eqref{eq:93} with \(z\notin B_n\). The constant \(S^{-2}\) in the second arm again gives \(O(\sqrt\eta)\). Against \(k_2(z+w-e)\), the constant in the first arm contributes \(O(n^2/S)\), and the spatial product contributes at most \(C S m_n^{4-d}\). In fact on any shell \(R\le |z|<2R\), \(R\ge1\), the sum of any translate of \(k_2\) is at most \(C R^2\), by summing inside its ball of radius \(R\) and using the upper bound \(R^{2-d}\) on at most \(C R^d\) other sites.
Multiply by \(C R^{2-d}\) for the first factor and sum dyadically.
For \(X_B<\eta\) expose the second cluster first, giving the product \(\tau(z)\tau_{\mathrm{sm}}(z+w-e)\) on the \emph{same} domain \(z\notin B_n\). The constant in \(\tau(z)\) then gives \(O(\sqrt\eta)\), and the same two spatial estimates apply.
Thus the upper limit in~\eqref{eq:far} is at most \(C\sqrt\eta\) for each \(0<\eta\le1\), proving the claim.

The conditional rate of accumulation of the \(a\)-part of the count is
\begin{equation}\label{eq:106}
   G_n(\theta)=\frac{p_c}{S(1-p_\theta)}\sum_{\to}a_{u,e}
   =\frac{p_c}{S^2(1-p_\theta)}
         \sum_{u}\sum_e\sum_{z\in B_n}\mathbf{1}_{\{A_e(z,w)\text{ translated to }u\}}.
\end{equation}
In this formula \(G_n\) is evaluated in the right-continuous state. In jump integrals we use its pre-jump value, which gives the same Lebesgue integral.

\begin{lemma}[Affine approximation of the increments]\label{lem:affine}
Put \(B_n^*(t)=D_n(w,t)-Q_n(t)\) on \(J_0=[t_0,t_1]\), and write \(\operatorname{TV}_{J_0}\) for total variation on this interval.
For every deterministic sequence \(|w|\to\infty\),
\begin{equation}\label{eq:107}
   E\,\operatorname{TV}_{J_0}(G_n)=o(1),\qquad
   \sup_{\theta\in J_0}
   \left|\frac{d}{d\theta}E(D_n-Q_n)-E G_n(\theta)\right|=o(1).
\end{equation}
For any deterministic \(t_*\in J_0\),
\begin{equation}\label{eq:affine}
   E\sup_{t\in J_0}
   \left| B_n^*(t)-B_n^*(t_0)-(t-t_0)G_n(t_*)\right|=o(1).
\end{equation}
The conclusion is uniform over \(t_*\) and remains valid with any other deterministic starting point in \(J_0\) in place of \(t_0\).
\end{lemma}

\begin{proof}
The second estimate in~\eqref{eq:107} follows from~\eqref{eq:far} by summing the jump rates over oriented edges.
For the first, the smooth prefactor in~\eqref{eq:106} has derivative \(O(S^{-3})\). The expectation of the sum of indicators is at most \(V\sum_e b(w-e)\), by BK, so the continuous contribution is \(O_{J_0}(k_4(w)+S^{-1})=o(1)\). For the jumps of the indicators use~\eqref{eq:100} summed over \(z\in B_n\) and \(e\), which is \(o(1)\) per site and unit \(p\) by~\eqref{eq:restricted}.
Multiplying by the bound on the prefactor, the number of sites and \(dp_\theta/d\theta=p_c/S\) costs \(O(V/S^3)=O(1)\). This proves~\eqref{eq:107}, including uniformity for any subinterval.

The actual accumulated \(a\)-part has fluctuations tending to zero around its integrated rate.
To see this, orient the edge that opens as \(u,u+e\). If it joins distinct clusters, its increment is \(a_{u,e}+a_{u+e,-e}\), bounded in square by twice the sum of the two squares.
At any fixed \(\theta\), the expected rate of the sum of squared increments is at most
\begin{equation}\label{eq:108}
   \frac{C V}{S^3}\sum_e\sum_{z,x\in B_n} L(z,x)L(z+w-e,x+w-e)=o(1).
\end{equation}
Indeed the two displacement tails relative to \(u\) are \(z,x\), and their heads relative to \(u+e\) are \(z+w-e,x+w-e\). Use two three-arm bounds in distinct clusters.
To see the last limit, the proof of~\eqref{eq:restricted} applies to \emph{any} shift \(j\) in the second variable, in particular \(j=w-e\). Only the first displacement is restricted there, and dropping the restriction on \(x\) only increases this bound.
This distinction between the two shifts in~\eqref{eq:100} and~\eqref{eq:108} is needed when counting repeated contacts.

Let \(A_n(t)\) sum these nonnegative \(a\)-increments in \((t_0,t]\), and set \(M_n(t)=A_n(t)-\int_{t_0}^t G_n(v)\,dv\). At each fixed \(n\), conditioning on the revealed labels through the current time, unrevealed labels are independent and uniform above the current threshold.
Over an interval of length \(h\) the conditional probability of two or more openings is \(O_n(h^2)\), and the conditional probability of a specified unopened edge being the sole opening is \(p_c h/[S(1-p_\theta)]+O_n(h^2)\), uniformly on the compact interval.
The conditional first moment of the increment of \(M_n\) is \(O_n(h^2)\), and the conditional second moment equals \(h\) times the current rate of squared increments plus \(O_n(h^2)\). All quantities at fixed \(n\) are bounded on this interval.

Subdividing and summing conditional means gives the martingale identity by taking the mesh to zero.
Summing second moments, using orthogonality of martingale differences and bounded piecewise continuity of the rates, gives \(E M_n(t_1)^2=o(1)\) by~\eqref{eq:108}.
On finite time grids, stopping at the first crossing of level \(l>0\) in absolute value and using conditional Jensen gives
\(P(\max |M_n|>l)\le E M_n(t_1)^2/l^2\). Use nested dense grids and right continuity, then integrate the minimum of this bound and one over \(l>0\). Thus \(E\sup_{J_0}|M_n|\le 2(E M_n(t_1)^2)^{1/2}=o(1)\).

The remaining jumps of \(B_n^*-A_n\) have expected total absolute sum \(o(1)\) by~\eqref{eq:far} and the edge hazards.
Thus the left side of~\eqref{eq:affine} is bounded by
\[
   E\,\operatorname{TV}_{J_0}(B_n^*-A_n)
   +E\sup_{J_0}|M_n|
   +|J_0|\,E\,\operatorname{TV}_{J_0}(G_n)=o(1).
\]
Changing the starting point costs at most a factor of two by the triangle inequality.
\end{proof}

\subsection{Two observations below criticality}\label{sec:correction-4}

For fixed \(K>1\) denote the entrance time by \(t_K=S(p_{n,K}-p_c)/p_c\), so \(t_K\to-C_\chi K/p_c\). Combining~\eqref{eq:projection}, \eqref{eq:58}, \eqref{eq:102} and \(E Q_n(t_K)\le 1/K\) gives
\begin{equation}\label{eq:110}
   |E Z_n(w,t_K)|\le C/K+C K^2 k_6(w).
\end{equation}
Indeed \(S^2 s/V=1/K\) and \(S^2(p_c-p_{n,K})^2\le C K^2\) by~\eqref{eq:10}, for sufficiently large \(n\) at each \(K\). All constants in~\eqref{eq:110} and the next variance estimate are independent of \(K\).

At the same entrance we improve~\eqref{eq:97} by discarding pairs of connections that already have disjoint witnesses. We obtain
\begin{equation}\label{eq:count-variance}
   \operatorname{Var} D_n(w,t_K)
   \le 2 S\sum_x\tau(x)b(x+w)^2
   \le C\big[S b_d(w)+n^2/S+K^{-5}\big],
\end{equation}
where \(\tau=\tau_{\mathbb{T},p_{n,K}}\) and \(b=\tau*\tau\). For each second tail \(y\) the disjoint-occurrence probability of \(0\leftrightarrow w\) and \(y\leftrightarrow y+w\) is at most \(\tau(w)^2\) by BK. If both events hold without disjoint witnesses, all four sites lie in one cluster.
Take a minimal tree, attach zero-length leaves as necessary and resolve into a binary tree as in Section~\ref{sec:entrance-data-1}.
The resolution pairing \(0,w\) and \(y,y+w\) at separate branch vertices would give two edge-disjoint paths for the original events, even if the central edge had length zero.
Thus only the other two resolutions can occur.
The last two sums of~\eqref{eq:97} give the first bound of~\eqref{eq:count-variance}.

For the second bound use
\[
                          (k_2*k_4^2)(w)\le C b_d(w)
\]
where the square is pointwise.
On the lattice put \(r=1+|w|\ge4\) and take \(x\) as the argument of \(k_4^2\). For \(|x|\le r/2\), the bound is \(C r^{2-d}\) times a sum bounded by \(C r,C\log(2r),C\) in dimensions \(7,8,\ge9\), respectively.
For \(r/2<|x|\le2r\) it is at most \(C r^{8-2d} r^2\) by summing \(k_2\) on a ball of radius \(3r\). Beyond \(2r\) the dyadic bound is \(C\sum_{j\ge1}(2^j r)^{10-2d}\), finite and bounded by \(C r^{10-2d}\) since \(d>6\). The fixed remaining ball is covered by increasing the constant.
The torus follows by summing over boundedly many lifts as in Section~\ref{sec:counts-1}, since the functions of radius on the right decrease for \(r\ge1\). Now use \(b^2\le C(k_4^2+s^4/V^2)\), \(\tau\le C(k_2+s/V)\), \(\sum k_4^2\le\sum k_2\le C n^2\), and \(\sum\tau\le s\). This gives \(C S[b_d(w)+(s/V)n^2+s^5/V^2]\) and proves~\eqref{eq:count-variance}.

\subsection{Identification and the mixed absolute error}\label{sec:correction-5}

Fix \(t_*\in I\) and \(K\) large enough for \(t_{2K}<t_K<\inf I\) eventually.
Choose a deterministic compact \(J_0\) containing both times and \(I\) for all sufficiently large \(n\) at this \(K\). Its length can depend on \(K\). By~\eqref{eq:affine},
\begin{equation}\label{eq:112}
   E\left|(t_K-t_{2K})(G_n(t_*)-p_c S L_c(w))
            -Z_n(w,t_K)+Z_n(w,t_{2K})\right|=o_n(1).
\end{equation}
Taking expectations of the signed expression and using~\eqref{eq:110}, \(k_6(w)\to0\) and \(t_K-t_{2K}\to C_\chi K/p_c\), we have
\[
   \limsup_n |E G_n(t_*)-p_c S L_c(w)|\le C/K^2.
\]
The left side is independent of \(K\). Sending \(K\to\infty\) and applying~\eqref{eq:107} on \(I\) proves the derivative assertion in~\eqref{eq:W3}.
For every fixed \(K\) this derivative convergence also holds on the enlarged \(J_0\), since the argument applies to every fixed interval.
Integrating from \(t_K\) through \(I\) and applying~\eqref{eq:110} bounds the upper limit of \(\sup_I|E Z_n|\) by \(C/K\). Send \(K\to\infty\) once more.

For the mean estimate underlying~\eqref{eq:W4}, use the pointwise inequality
\[
   \left|\left|a_{u,e}+d_{u,e}-P_{AB}\right|-a_{u,e}\right|
                      \le |d_{u,e}-P_{AB}|.
\]
Summing over oriented joining edges, dividing by \(S\) and using~\eqref{eq:far} gives the mixed absolute sum in~\eqref{eq:W4} equal in expectation to \((1-p_\theta) E G_n(\theta)/p_c+o(1)\), uniformly on \(I\). By the preceding identification and~\eqref{eq:107} this gives the conclusion with expectation taken before the outer absolute value.
Section~\ref{sec:correction-6} controls its fluctuations.

Finally assume \(S b_d(w)\to0\). By~\eqref{eq:count-variance}, the square root of the variance of \(D_n(w,t_K)\) has upper limit at most \(C K^{-5/2}\). The mean absolute deviation of \(Q_n(t_K)\) is at most \(2/K\) by nonnegativity.
Thus
\(\limsup_n E|Z_n(w,t_K)|\le C(K^{-1}+K^{-5/2})\)
by~\eqref{eq:110}. Applying the triangle inequality to~\eqref{eq:112} now gives
\(\limsup_n E|G_n(t_*)-p_c S L_c(w)|\le C/K^2\).
Send \(K\to\infty\) to obtain convergence in \(L^1\). For each fixed large \(K\), \eqref{eq:affine} on \(J_0\) with starting point \(t_K\) then yields
\[
   \limsup_n E\sup_{t\in I}|Z_n(w,t)|\le C(K^{-1}+K^{-5/2}).
\]
Here the fixed length \(|J_0|\) multiplies a term tending to zero before \(K\) increases.
This proves~\eqref{eq:W5}.
At \(r\sim t S^{1/(d-4)}\) one has \(S b_d(w)\to0\) since \(b_d(w)=o(r^{4-d})\). By~\eqref{eq:L}, \eqref{eq:W2} for \(Q_n\) and~\eqref{eq:W3}, the derivative of \(E D_n\) then converges uniformly to
\[
   F'(\theta)+
   \frac{p_c\,\Gamma_{\mathrm{Eu}}(d/2-2)}{16\pi^{d/2}a^2 C_\chi}
   t^{4-d}.
\]
This shows why the distance hypothesis matters for the uncorrected estimate.

\subsection{Path increments for all growing displacements}\label{sec:correction-6}

For slowly growing displacements, the term \(S b_d(w)\) in~\eqref{eq:count-variance} can diverge.
Lemma~\ref{lem:affine} reduces the problem for increments to the fluctuation of a single random slope.
The restriction to \(z\in B_n\) in~\eqref{eq:106} is important for this step.

\begin{lemma}[Concentration of the conditional rate]\label{lem:slope}
For every deterministic sequence \(|w|\to\infty\) and fixed compact interval \(I\),
\begin{equation}\label{eq:slope-variance}
                         \sup_{\theta\in I}\operatorname{Var}G_n(\theta)=o(1).
\end{equation}
\end{lemma}

\begin{proof}
All estimates below are uniform in \(\theta\in I\). Write \(I_\alpha\) for the event indicator in~\eqref{eq:106} indexed by \(\alpha=(u,e,z)\), and let \(T_0'=\sum_\alpha I_\alpha\), where \(u\) ranges over the torus, \(e\) over signed units and \(z\) over \(B_n\). On \(I_\alpha=1\) denote the two root clusters by \(A_\alpha,B_\alpha\) and their union by \(F_\alpha\). For convenience take \(F_\alpha=\varnothing\) otherwise.
By~\eqref{eq:106} it suffices to bound \(\operatorname{Var} T_0'=o(S^4)\). In the double sum of events split according to how many clusters their two unordered pairs have in common.
We give bounds for each possibility.

\medskip\noindent\textbf{Zero common clusters.}\enspace For any deterministic deletion \(F\) let \(P^F(I_\beta=1)\) denote the probability on the induced complement, with the event set to false if a required site is absent.
There is a deterministic \(\epsilon_n\to0\) such that
\begin{equation}\label{eq:114}
   \sum_\beta |P^F(I_\beta=1)-P(I_\beta=1)|\le \epsilon_n |F|.
\end{equation}
Delete one vertex \(v\) at a time.
If a required site of \(\beta=(u,e,z)\) is \(v\), the event probability before deletion is at most \(\tau(z)\tau(z+w-e)\). There are at most four possible translations \(u\) for given \(e,z\). Thus the sum of these errors is \(O(\sum_e b(w-e))=o(1)\) by~\eqref{eq:window-bound}.
In all other events, force incident edges of \(v\) closed one by one.
For each such edge compare its open and closed states in the product sample of the remaining bits, with previous deletions still in force.
The probability of a change is bounded by the diagrams of~\eqref{eq:100} for \emph{that edge}, without the hazard factor.
Indeed, orient the comparison from closed to open, split the two arms as for~\eqref{eq:100}, and dominate each path probability in the existing subgraph by the unrestricted one.
For clarity, for a fixed edge with endpoints \(v,v+e'\) and direction \(e\) in the event, write \(x=v-u\). The first creation term for this orientation at \(z\) is at most
\(\tau(x)\tau(z-x-e')\tau(z+w-e)\).
Summing over \(u\) gives \(b(z-e')\tau(z+w-e)\). For creation of the other arm one gets \(\tau(z)b(z+w-e-e')\). The destruction bound summed over \(u\) is \(\sum_x L(z,x)L(z+w-e,x+e'-e)\). Also use the opposite orientation.
By~\eqref{eq:restricted} and its proof, including the bounded shifts of \(b\), all these bounds sum to \(o(1)\) over \(z,e\), independently of the already deleted vertices.
There are at most \(\Delta\) incident edges.
The triangle inequality proves~\eqref{eq:114}.

Exposing just the two clusters of the first event, the sum of joint probabilities for zero common clusters is exactly
\[
   \sum_\alpha E\left[I_\alpha\sum_\beta P^{F_\alpha}(I_\beta=1)\right].
\]
The only bonds required for the second event on disjoint clusters are in the fresh exterior, with all boundary bonds already closed.
By~\eqref{eq:114} the excess over \((E T_0')^2\) is at most \(\epsilon_n\sum_\alpha E[I_\alpha |F_\alpha|]\). Attaching one size mark in either cluster and using BK gives
\[
   \sum_\alpha E[I_\alpha |F_\alpha|]
   \le V\chi_{\mathbb{T}}\sum_e\sum_{z\in B_n}
       [b(z)\tau(z+w-e)+\tau(z)b(z+w-e)]=o(VS)
\]
by~\eqref{eq:restricted}. This proves the required upper bound \(o(S^4)\) on the excess.

\medskip\noindent\textbf{One common cluster.}\enspace Fix both directions and which side of each event belongs to the common cluster.
After translation the two connections within this cluster have endpoints \(0,s\) and \(y,y+t\). Here \(s,t\) denote displacements only in this argument.
For an event with direction \(e\), if the common cluster is the first one, its displacement ranges over \(B_n\), and the other displacement is obtained by adding \(w-e\). If it is the second one, its displacement ranges over \(B_n+w-e\), with the other displacement obtained by adding \(e-w\). Thus write \(s\in D_1,\ t\in D_2\), with \(|D_i|=|B_n|\), and the other displacements as \(s+h_1,t+h_2\), where \(|h_i|\to\infty\). For fixed directions and choices of sides the change of variables from the two translations and offsets is bijective, keeping the first common root as an overall translation.

The two other clusters are distinct from each other and from the common cluster. By BK, after removing the factor \(V\) for translation, the joint sum is at most
\[
   \sum_{s\in D_1,t\in D_2}\tau(s+h_1)\tau(t+h_2)
             \sum_y P(0,s,y,y+t\text{ all connected}).
\]
The three binary trees for the inner sum as in~\eqref{eq:97} bound it by
\[
   \chi_{\mathbb{T}} b(s)b(t)
   +\sum_x\tau(x)b(x+s)\,[b(x+t)+b(x-t)] .
\]
Indeed in the crossed pairings \(x\) is the difference of the two branch points, summation over \(y\) gives \(b(x\pm t)\), and summation over the first branch point gives \(b(x+s)\). Define
\[
   U_i(x)=\sum_{z\in D_i}\tau(z+h_i)b(z+x)
   \le C\big(k_6(x-h_i)+n^4/S^2+n^2/S+|B_n|/V\big).
\]
This follows from~\eqref{eq:window-bound} as in the first part of~\eqref{eq:restricted}, which uses only the cardinality of the restricted domain.
In particular \(\sup_x U_i(x)\le C\) and \(U_i(0)\to0\). The first tree therefore costs \(\chi_{\mathbb{T}}U_1(0)U_2(0)=o(S)\). Each crossed tree costs at most \(C\sum_x\tau(x)U_1(x)=o(S)\). For the last estimate, inside a fixed ball of radius \(R\) about \(h_1\) use \(\tau\le1\) and boundedness of \(U_1\), giving \(O_R(1)\). Outside the ball use \(U_1(x)\le C[(1+R)^{6-d}+o(1)]\) and \(\chi_{\mathbb{T}}\le CS\), then take \(R\to\infty\). Multiplying by \(V\) and summing the finitely many choices gives \(o(S^4)\).

\medskip\noindent\textbf{Two common clusters.}\enspace We first establish the unweighted fifth moment bound
\begin{equation}\label{eq:115}
   \sup_{v\in\mathbb{T}_{n,d}} E\sum_{A\ne B}\big(H_{AB}(v)/S\big)^5
                    + E\sum_{A\ne B}\big(N_{AB}/S\big)^5\le C.
\end{equation}
For a single displacement translate the first of five tails to zero.
The five heads are translated by the same vector, hence have the same relative positions.
Distinctness and BK bound the expectation by
\[
   (V/S^5)\sum_{z_1,\ldots,z_4}
         P(0,z_1,\ldots,z_4\text{ all connected})^2 .
\]
Bound the probability by the finite sum of binary tree diagrams with five labelled leaves as in~\eqref{eq:70}.
By Cauchy--Schwarz it suffices to bound the sum of squares for each shape by \(C S^2\). The three internal vertices form a path, with respectively two, one and two incident leaves.
On squaring, let \(x,y,z\) be the differences between corresponding internal vertices in the two copies.
The sum of squares of this diagram over all relative leaf positions equals
\[
                 \sum_{x,y,z} b(x)^2 b(y)b(z)^2 b(x-y)b(z-y).
\]
To see this also sum the first leaf position and divide by \(V\) by translation invariance.
Each leaf sum gives \(b\) at the difference of its parent vertices.
With the three differences fixed, sum the two outer vertices in the first copy to give \(b(x-y)\) and \(b(z-y)\), leaving \(V\) choices for the middle vertex.
The identity follows, including repeated leaf positions.
H\"older gives \(\sum_x b(x)^2 b(x-y)\le\sum_x b(x)^3\le C\) by~\eqref{eq:window-bound}, and the same for \(z\). The remaining sum is \(\sum_y b(y)=\chi_{\mathbb{T}}^2\le CS^2\), as desired.
The fixed number of directions and \((\sum_e a_e)^5\le\Delta^4\sum_e a_e^5\) for nonnegative \(a_e\) prove~\eqref{eq:115}.

For an ordered component pair let \(T_{AB}\) count the terms \(I_\alpha=1\) with these clusters in that order.
Then \(T_{AB}=\sum_{u,u+e:A\to B} S a_{u,e}\), so \(T_{AB}\le N_{AB}H_{AB}(w)\). The contribution with both clusters shared is at most \(2 E\sum_{A\ne B}T_{AB}^2\), since reversing the order gives a cross product bounded by the average of the two squares.
For \(Y=N_{AB}/S\le M\) use Cauchy--Schwarz over the joining bonds,
\[
   S^{-4} T_{AB}^2\le (M/S)\sum_{u,u+e:A\to B} a_{u,e}^2 .
\]
The expected sum on these pairs is \(o(1)\) for fixed \(M\), by the two-tree estimate in~\eqref{eq:108}, which bounds \(S^{-1}E\sum_{\to}a_{u,e}^2\) directly.
On \(Y>M\), put \(Y_w=H_{AB}(w)/S\) and use
\[
   S^{-4} T_{AB}^2\le Y^2 Y_w^2\le M^{-1}Y^3 Y_w^2\le M^{-1}(Y^5+Y_w^5).
\]
Apply~\eqref{eq:115} and then let \(M\to\infty\). This finishes the two-cluster case and proves~\eqref{eq:slope-variance} since \(V=S^3\).
\end{proof}

\begin{proof}[Proof of \eqref{eq:W4} and \eqref{eq:W6}]
By~\eqref{eq:107} and~\eqref{eq:W3}, \(\sup_{\theta\in I}|E G_n(\theta)-p_c S L_c(w)|\to0\).
Adding the square root of the bound in Lemma~\ref{lem:slope} gives
\begin{equation}\label{eq:slope-L1}
   \sup_{\theta\in I} E|G_n(\theta)-p_c S L_c(w)|\to0.
\end{equation}
For the mixed sum \(\mathcal{D}_n=\sum_{A\ne B}(N_{AB}/S)|H_{AB}(w)/S-P_{AB}|\), the inequality following~\eqref{eq:112} gives
\[
   E|\mathcal{D}_n-(1-p_\theta) S L_c(w)|
   \le S^{-1}E\sum_{\to}|d_{u,e}-P_{AB}|
         +\frac{1-p_\theta}{p_c} E|G_n(\theta)-p_c S L_c(w)|.
\]
The first term tends uniformly to zero by~\eqref{eq:far} and the second by the slope bound, proving~\eqref{eq:W4}.
Fix \(t_*\in I\) and let \(R_n(t)=B_n^*(t)-B_n^*(t_*)-(t-t_*)G_n(t_*)\).
The initial value cancels when we take differences. In particular,
\[
 \begin{aligned}
 E\sup_{t,t'\in I}|Z_n(w,t)-Z_n(w,t')|
 &\le 2E\sup_{t\in I}|R_n(t)|\\
 &\quad+|I|\,E|G_n(t_*)-p_c S L_c(w)|.
 \end{aligned}
\]
Both terms tend to zero by Lemma~\ref{lem:affine} and~\eqref{eq:slope-L1}.
\end{proof}

In particular, at every such sequence of displacements, for any deterministic \(t_0\in I\) the process
\[
   \big(\mathbf{X}_n(t),\,
   D_n(w,t)-D_n(w,t_0)-p_c(t-t_0)S L_c(w)\big)_{t\in I}
\]
converges jointly in \(J_1\) to
\(\big(\mathcal{X}(t),\|\mathcal{X}(t)\|_2^2-\|\mathcal{X}(t_0)\|_2^2\big)_{t\in I}\).
The difference between the second coordinate and \(Q_n(t)-Q_n(t_0)\) tends to zero in expected uniform norm by~\eqref{eq:W6}.
The assertion follows by~\eqref{eq:P}, the continuity argument in Section~\ref{sec:counts-4}, and almost sure continuity of the limiting mass path at the deterministic time \(t_0\). This proves the convergence of corrected increments in Theorem~\ref{th:correction}.
We finish the proof with the maximal version of~\eqref{eq:W4}.

\subsection{A maximal estimate for the mixed sum}\label{sec:correction-7}

\begin{proposition}[Maximal mixed error]\label{prop:maximal}
Under the hypotheses of Theorem~\ref{th:correction}, for each deterministic \(|w|\to\infty\),
\begin{equation*}\tag{W4+}\label{eq:W4plus}
   E\sup_{\theta\in I}\left|
   \sum_{A\ne B}\frac{N_{AB}}{S}
         \left|\frac{H_{AB}(w)}S-P_{AB}\right|-(1-p_\theta)S L_c(w)
   \right|\longrightarrow0.
\end{equation*}
In particular the correction to this random conditional rate holds also at arbitrary observation times in \(I\) chosen from the coupled process.
\end{proposition}

\begin{proof}
Write \(p_+=\max_{\theta\in I}p_\theta\), \(\tau_+=\tau_{\mathbb{T},p_+}\), and \(b_+=\tau_+^{*2}\). All suprema below use the original label coupling.
The main step strengthens~\eqref{eq:far} to
\begin{equation}\label{eq:115a}
                 E\sup_{\theta\in I} S^{-1}
                    \sum_{\to}|d_{u,e}-P_{AB}|=o(1).
\end{equation}
We need a bound on connections made while a component is small. For a root \(u\) and a cutoff \(m>0\), let
\[
   \mathcal{A}_u=\bigcup_{0\le p\le p_+:\,|C_p(u)|<m} C_p(u),\qquad
   f_m(z)=P(u+z\in\mathcal{A}_u).
\]
The union is empty if the index set is empty. Otherwise it is the largest of a finite nested family. Thus
\[
   f_m\le\tau_+,\qquad
   \sum_z f_m(z)\le E\min(|C_{p_+}(u)|,m)\le C\sqrt m\qquad(0<m\le S^2).
\]
For any vertices \(u,v,x,y\), including coincidences, one has
\begin{equation}\label{eq:first-hit}
   \begin{aligned}
   &P\{\exists p\le p_+:\ x\in C_p(u),\ |C_p(u)|<m,\,
               y\in C_p(v),\ C_p(v)\ne C_p(u)\}\\
   &\hspace{45mm}\le f_m(x-u)\tau_+(y-v).
   \end{aligned}
\end{equation}
Here \(p\) ranges over nonnegative probabilities.
To prove this take the first time \(t\) that \(u\) reaches \(x\), equal to zero if \(x=u\). For any deterministic set \(A\) containing \(u,x\), compute the first connection time \(t_A\) using just the edges inside \(A\), setting it to infinity if there is no internal path.
The event \(t\le p_+, C_t(u)=A\) is exactly the event that \(t_A\le p_+\), every vertex of \(A\) is internally reached then, and all boundary labels exceed \(t_A\). Indeed no earlier path could have left \(A\) under these conditions, and conversely any path at \(t\) from \(u\) lies in \(C_t(u)\). This event only uses edges incident to \(A\).

On the event on the left of~\eqref{eq:first-hit}, the realized set \(A\) has size below \(m\), and \(v,y\) are connected off \(A\) by time \(p_+\). For each such \(A\) the latter probability is bounded by \(\tau_+(y-v)\) in the independent exterior.
Sum over the disjoint possibilities for \(A\). Their probabilities sum to \(f_m(x-u)\) by nesting.
This proves~\eqref{eq:first-hit} without conditioning on a future size restriction in the exterior.

For \(m=\eta S^2,\ 0<\eta\le1\), first bound the part of~\eqref{eq:115a} with \(X_A<\eta\). For \(P_{AB}\), expand the two masses as sums over \(x,y\), take the supremum of each indicator separately and apply~\eqref{eq:first-hit} with \(v=u+e\). The expectation is at most
\[
   \frac{\Delta V}{S^5}\left(\sum_z f_m(z)\right)\chi_{\mathbb{T}}(p_+)
   \le C\sqrt\eta .
\]
For \(d_{u,e}\) take \(x=u+z,\ y=x+w\) and sum over \(z\notin B_n\). The bound is
\[
   \frac{V}{S^2}\sum_e\sum_{z\notin B_n} f_m(z)\tau_+(z+w-e)
   \le C\big(\sqrt\eta+n^2/S+S m_n^{4-d}\big).
\]
Indeed the \(S^{-2}\) part of the second factor uses \(\sum f_m\). Against \(k_2(z+w-e)\) use \(f_m\le\tau_+\) and the shell summation in Section~\ref{sec:correction-3}.
For \(X_B<\eta\) exchange the roles of the roots and endpoints in~\eqref{eq:first-hit}.
The product becomes \(\tau_+(z) f_m(z+w-e)\) on the same domain.
Use the constant part of the first factor against the sum of \(f_m\), and the identical shell bound on the spatial product.
This covers the union of the two small-size events even when the small component grows past the cutoff later.

For the other pairs we need
\[
   \sup_{w'} E\sup_{\theta\in I}\sum_{A\ne B}(Y_{w'})_{AB}^3
          + E\sup_{\theta\in I}\sum_{A\ne B}Y_{AB}^3\le C_I,\qquad Y=N/S .
\]
Expand the first sum over ordered triples of tails.
Whenever a triple contributes at any time, there are disjoint open witnesses at \(p_+\) joining the three tails and joining the three heads, respectively.
A given triple corresponds to at most one ordered component pair at each time.
Hence the supremum of the sum is bounded by the sum of these disjoint-occurrence indicators divided by \(S^3\). BK and~\eqref{eq:91a} at \(p_+\) give the bound including repeated tails.
The second assertion follows by convexity over directions.
Similarly \(\sup_I\sum P^3\le Q_n(\max I)^3\) has bounded mean by~\eqref{eq:78a}.

On \(X_A,X_B\ge\eta\), the part of \(\sum Y|Y_w-P|\) with \(Y\le M\) is bounded by \(M\eta^{-2}\sum P|Y_w-P|\) at every time.
Its expected supremum tends to zero by~\eqref{eq:propagation}.
For \(Y>M\), use \(Y(Y_w+P)\le C M^{-1}(Y^3+Y_w^3+P^3)\) and the preceding maximal moment bound, then let \(M\to\infty\). It remains to control \(a_{u,e}\) on large pairs.
Multiply its summand by \(|A|/(\eta S^2)\). For each choice of the extra vertex in \(A\), the two connections in that cluster and the connection in \(B\) have disjoint witnesses between the two clusters at \(p_+\) whenever the summand occurs at some time.
BK for the two clusters and the three-arm bound for the first therefore give
\[
   E\sup_{\theta\in I} S^{-1}\sum_{\to}a_{u,e}\mathbf{1}_{\{X_A\ge\eta\}}
   \le \frac{V\chi_{\mathbb{T}}(p_+)}{\eta S^4}
        \sum_e\sum_{z\in B_n} b_+(z)\tau_+(z+w-e)=o(1)
\]
by~\eqref{eq:restricted} for each fixed \(\eta\). The inequality
\(|d_{u,e}-P_{AB}|\le |(Y_w)_{AB}-P_{AB}|+a_{u,e}\)
now gives~\eqref{eq:115a} by taking the upper limit in \(n\), then \(\eta\downarrow0\).

Finally fix \(t_*\in I\). By~\eqref{eq:107} and~\eqref{eq:slope-L1},
\[
   E\sup_I|G_n-p_c S L_c(w)|
   \le E\,\operatorname{TV}_I(G_n)+E|G_n(t_*)-p_c S L_c(w)|=o(1).
\]
Apply the pointwise absolute-value inequality in Section~\ref{sec:correction-5} before taking the supremum.
The expected supremum in~\eqref{eq:W4plus} is bounded by the left side of~\eqref{eq:115a} plus \(p_c^{-1} E\sup_I|G_n-p_c S L_c(w)|\). This proves the proposition.
\end{proof}

\begin{corollary}[Sharp displacement threshold]\label{cor:tracking}
Under~\eqref{eq:T}, among sequences \(|w|\to\infty\), each of the following conclusions on a fixed nondegenerate interval \(I\) holds exactly when \(S(1+|w|)^{4-d}\to0\).

\begin{enumerate}
\item The absolute path estimate~\eqref{eq:W} holds.
\item The derivative of \(E D_n\) converges uniformly to \(F'\).
\item The uncentered mixed sum in~\eqref{eq:W4} tends to zero in expected supremum over \(I\).
\end{enumerate}
\end{corollary}
\begin{proof}
Sufficiency follows from Section~\ref{sec:counts} for the first two claims and from~\eqref{eq:W4plus} and~\eqref{eq:L} for the third. For necessity, \eqref{eq:W3} gives
\[
  \begin{aligned}
   E[D_n(w,\theta)-S^2\tau_c(w)-Q_n(\theta)]&=p_c\theta S L_c(w)+o(1),\\
   \partial_\theta E D_n(w,\theta)&=F'(\theta)+p_c S L_c(w)+o(1)
  \end{aligned}
\]
uniformly on \(I\). Subtracting the first identity at the two endpoints, or using the second directly, forces \(S L_c(w)\to0\) under the respective conclusion.
The same follows from~\eqref{eq:W4} and \(1-p_c>0\) under the third conclusion.
Apply~\eqref{eq:L}.
\end{proof}

\section{Lower bounds and necessity at the entrance}\label{sec:lower-bound}

Assume~\eqref{eq:T} and use one of the arrays \((Z,c)\) in~\eqref{eq:E}.
We consider two parameter sets \(\mathcal{J}\). In the subcritical case take \(\mathcal{J}=\{p(s)\}\) with \(n^2=o(s)\), \(s=o(S)\). In the window case take \(\mathcal{J}=[p_c-D/S,p_c+D/S]\) for any fixed \(D>0\), and set \(s=S\) as a scale in this section only.
Write
\[
  \begin{gathered}
   p_-=\min\mathcal{J},\qquad p_+=\max\mathcal{J},\qquad \Lambda=L_d(n),\\
   K=S/s,\qquad \xi=V\Lambda/s^4,\qquad \beta=\min(1,\sqrt{\xi}).
  \end{gathered}
\]
For \(p\in\mathcal{J}\) define the nonnegative random variables
\[
   B_j(p)=K^{4j-2}\sum_{A\ne B} P_{AB}(Z_{AB}-cP_{AB})_+^j,
   \qquad j=1,2 ,
\]
using the components at \(p\) in the label coupling.

\begin{proposition}[Persistence of positive errors]\label{prop:persistence}
There are \(c_*,\delta_*>0\) such that for all large \(n\),
\begin{equation}\label{eq:B1}
   P\left\{\inf_{p\in\mathcal{J}}B_1(p)\ge c_*\beta,\,
             \inf_{p\in\mathcal{J}}B_2(p)\ge c_*\xi\beta\right\}
                   \ge\delta_* .
\end{equation}
The constants can depend on \(d,D\) and the array type.
For growing displacements the threshold for \(n\) can depend on the sequence.
In particular both lower bounds hold in expectation with \(c_*\) replaced by \(c_*\delta_*\). For the window, \(\xi=\Lambda/S\to0\).
\end{proposition}

\begin{proof}
We first find many contacts under a law weighted by two cluster sizes at a lower density.
We then transfer bounded ranges of sizes and contacts to the left endpoint by changing density only on the edges queried in the exploration.
A second moment estimate and the persistence of selected contacts will give the simultaneous bounds.

For a small fixed \(0<\eta<1\) set
\begin{equation}\label{eq:116}
   v=\eta\min\{s,(V\Lambda)^{1/4}\},\qquad q=p(v).
\end{equation}
Thus \(v^2/s^2=\eta^2\beta\), \(v^4/V\le\Lambda\), \(v\to\infty\), \(v=o(S)\), and \(q<p_-\) eventually by~\eqref{eq:amplitudes}.
In dimension seven \(v=\eta n^2\) eventually.
In dimension eight \(v/n^2\to\infty\) and \(v\le n^2(\log n)^{1/4}\). All constants required to choose \(\eta\) will be independent of fixed \(\eta\), with large-\(n\) thresholds allowed to depend on it.

For \(Z=N/S\) choose \(u=e_1\). For the two other arrays let \(u\) be their specified displacement.
At density \(q\) set \(A=C(0)\), \(B=C(u)\) and use the finite measures
\[
  \begin{aligned}
   \mu^T_v(H)&=v^{-1}E_q[|A|H],\\
   \nu^T_{v,u}(H)&=v^{-2}E_q[\mathbf{1}_{\{A\ne B\}}|A||B|H(A,B)] .
  \end{aligned}
\]
Each has mass at most one by exploration and exposure. We first prove that for some \(b,\delta>0\) independent of fixed \(\eta\),
\begin{equation}\label{eq:117}
   \nu^T_{v,u}\{H_{AB}(u)\ge b\,\ell\}\ge\delta,\qquad
   \ell=
   \begin{cases}
    \sqrt v & d=7,\\
    \log n & d=8,\\
    1 & d\ge9 .
   \end{cases}
\end{equation}
For \(d\ge9\) the mass of \(\nu^T_{v,u}\) converges to \(f>0\) for unit \(u\), or to 1 for growing \(u\), by the signed estimates in Section~\ref{sec:propagation-4} at \(v\) (here \(n^2=o(v)\)).
Indeed translation identifies this mass with \((S/v)^2 E_q\sum P Y_u\) for the displacement array, including \(u=e_1\) when the selected array is the total bond count.
The count is at least one on distinctness.
We prove~\eqref{eq:117} for the other dimensions in Sections~\ref{sec:lower-bound-1}--\ref{sec:lower-bound-3}.

\subsection{Tilted mass in balls}\label{sec:lower-bound-1}

Throughout Sections~\ref{sec:lower-bound-1}--\ref{sec:lower-bound-3}, \(d=7,8\). Put \(t=\max(n^2,v)\) and, using the torus \(k_i\) of Section~\ref{sec:counts}, set
\[
   J_0=k_2+t/V,\qquad F_0=k_4+t^2/V,\qquad D_0=k_6+t^3/V .
\]
Then \(\tau=\tau_{\mathbb{T},q}\le C J_0,\ \tau^{*2}\le C F_0,\ \tau^{*3}\le C D_0\) by domination at \(p(t)\), \eqref{eq:decay} and~\eqref{eq:58}.
Also \(J_0*F_0\le C D_0\) by the power convolutions, \(\sum k_i=O(n^i)\) and \(t\ge n^2\). The single tilt has mass \(1-O(v^3/V)=1-o(1)\) by~\eqref{eq:projection}, including when \(v<n^2\).

Let \(m(x)=\mu^T_v(x\in A)\), \(m_2(x,y)=\mu^T_v(x,y\in A)\). Globally on the torus,
\begin{equation}\label{eq:118}
   \begin{aligned}
   m(x)&\le C F_0(x),\\
   m_2(x,y)&\le C[F_0(x)F_0(y)+F_0(x)F_0(x-y)+F_0(y)F_0(x-y)] .
   \end{aligned}
\end{equation}
For the first inequality attach the mark as in~\eqref{eq:5}.
For the second, the three binary tree resolutions with the free size mark give sums over a branch site of products of two single and one double connection function on the arms to \(0,x,y\). Summing the free mark costs at most \(v\). Expand the bounds \(C J_0,C F_0\). For the purely spatial term write \(R_0,r_0\) for one plus the largest and smallest pairwise distances.
One arm has one plus length at least \(R_0/2\). According as it is the double or a single arm, summing the other two by convolution gives at most \(C R_0^{4-d}r_0^{4-d}\) or \(C R_0^{2-d} r_0^{6-d}\). Both are covered by the right side.
With one constant arm the bounds for the other two are \(C(t^2/V)k_4(h)\) or \(C(t/V)k_6(h)\) at their endpoint difference \(h\). Use \(k_6\le C t k_4\). With two or more constant arms the bound is \(C t^4/V^2\), by summing the remaining arm or the constant.
This proves~\eqref{eq:118}.

Let \(B_R\) be the torus ball of radius \(R\) about zero and take
\[
   r=\begin{cases}\lfloor\sqrt v/16\rfloor& d=7,\\
                    \lfloor\sqrt n\rfloor& d=8.\end{cases}
\]
For \(1\le R\le 2r\), \(\sum_{B_R} m\le C R^4\) by~\eqref{eq:118}, since \(t^2 R^{d-4}/V\le C\). We claim, for a fixed sufficiently large \(R_*\),
\begin{equation}\label{eq:119}
                   \sum_{B_R} m\ge c_1 R^4\qquad(R_*\le R\le r).
\end{equation}
For an earlier susceptibility \(a\le v\), in the label coupling let \(A_a=C_{p(a)}(0)\). The last-exit proof of~\eqref{eq:26b} on the torus gives for any nonnegative rooted statistic \(Y\) determined by the earlier cluster
\[
   v^{-1}E[|A|Y(A_a)]\le C a^{-1} E[|A_a|Y(A_a)] .
\]
Indeed the later exterior susceptibility is at most \(v\) and a boundary bond is added with probability at most \(C/a\). This estimate applies even for \(a<n^2\).

Take \(a=\lambda R^2\) with \(0<\lambda<1\) fixed small and \(R_*\) large enough for \(a\ge s_*\). Under the later tilt the measure of \(|A_a|\le h a^2\) is at most \(C\sqrt h\) by~\eqref{eq:78}.
On the other hand
\[
   a^{-1} E[|A_a|\,|A_a\setminus B_R|]
   \le a^{-1} E_{\mathbb{Z}^d}[|C(0)|\,|C(0)\setminus B_R^{\mathbb{Z}^d}|]
   \le \sum_{|x|>R}\tau_{p(a)}^{*2}(x)\le C a^3/R^2 .
\]
The first inequality uses the accepted exploration at \(p(a)\), since every lift of an outside residue lies outside the lattice ball.
The last two use~\eqref{eq:5}, \eqref{eq:diffusivity} and symmetry.
By the comparison of tilts and Markov's inequality, the later tilted measure of \(|A_a\setminus B_R|>h a^2/2\) is at most \(C\lambda/h\). Choose \(h\) and then \(\lambda\) so the two exceptional measures sum to less than \(1/2\). On the remaining set the later cluster contains at least \(h\lambda^2 R^4/2\) sites in \(B_R\). This proves~\eqref{eq:119} since the later tilt has mass \(1-o(1)\).

In dimension seven Cauchy--Schwarz on \(B_r\) now gives a lower bound \(c r^{8-d}\) on \(\sum_{B_r}m^2\).
In dimension eight choose \(a_0>1\) with \(C/a_0^4<c_1/2\) in the upper ball bound.
For \(A_R=B_R\setminus B_{R/a_0}\), the upper and lower bounds on the two balls give
\[
   \sum_{x\in A_R}m(x)^2
   \ge \frac{1}{|A_R|}\left(\sum_{x\in A_R}m(x)\right)^2
   \ge \frac{(c_1 R^4/2)^2}{C R^8}\ge c>0
\]
whenever \(\max(R_*,a_0)\le R\le r\).
Taking \(R=r a_0^{-j}\) gives order \(\log n\) disjoint annuli because \(r=\lfloor\sqrt n\rfloor\).
In both dimensions we have proved
\begin{equation}\label{eq:annuli}
                           \sum_{B_r}m^2\ge c_0\ell.
\end{equation}

\subsection{Removing the first cluster from the second sample}\label{sec:lower-bound-2}

Let \(N_h(A,B)=\sum_{z\in B_h}\mathbf{1}_{\{z\in A,\ z+u\in B\}}\).
For the product of the two tilted measures rooted at \(0,u\), translation invariance gives the exact identity
\[
   E_{\mathrm{prod}}N_r(A,B)=\sum_{z\in B_r}m(z)^2\ge c_0\ell
\]
by~\eqref{eq:annuli}.
To obtain the same order on two distinct components of a single configuration, we must bound both the loss of tilt and the loss of contacts on deleting \(A\).
We will use
\begin{equation}\label{eq:121}
   E_{\mathrm{prod}}N_{2r}^2\le C\ell^2,\qquad
   \sup_y\sum_{z\in B_{2r}} F_0(z-y)^2\le C\ell,\qquad
   \|F_0 D_0\|_2\le C.
\end{equation}
For the middle bound sum \(k_4^2\) within distance \(4r\) of its center, and bound it by \(C r^{8-2d}\) on the remaining \(O(r^d)\) sites.
The constant term costs \(O(r^d t^4/V^2)=O(\ell)\). Squaring~\eqref{eq:118} and summing gives the first bound by independence and the middle bound.
For the last bound \(\sum (k_4 k_6)^2\le C\) as \(3d>20\). In dimension seven \(F_0,D_0\) are bounded by constant multiples of their spatial terms.
In dimension eight the other three squared norms are bounded by
\(C[(t^3/V)^2\log n+(t^2/V)^2 n^4+t^{10}/V^3]\), which is bounded for \(t\le n^2(\log n)^{1/4}\). Here the norm is the counting-measure square norm.

In the second sample delete the sites of \(A\), obtaining \(B^-\), and put \(q_-=|B^-|/|B|\). As in~\eqref{eq:comparison},
\[
   E_{\nu^T_{v,u}}N_r=E_{\mathrm{prod}}[q_- N_r(A,B^-)],\qquad
   E_{\mathrm{prod}}(1-q_-)\le \tau^{*3}(u)\le C D_0(u).
\]
Indeed~\eqref{eq:9} holds with torus susceptibility at most \(v\). Inserting the factor \(q_-\) costs at most \(C\ell\sqrt{D_0(u)}\) by~\eqref{eq:121}.
The second moment bound of~\eqref{eq:121} also holds under \(\nu^T_{v,u}\).

If \(z+u\in B\setminus B^-\), a simple path to that site in the second sample visits some \(y\in A\). Under its tilt the measure of the path event through \(y\) is at most
\begin{equation}\label{eq:122}
   \tau(y-u)\tau^{*2}(z+u-y)+\tau^{*2}(y-u)\tau(z+u-y).
\end{equation}
Attach the free size mark to the path at its first meeting when coming from the mark, and split the path at that meeting and at \(y\). Summing the free arm costs at most \(v\), and the meeting site lies on one of the two indicated portions.
This gives~\eqref{eq:122} by BK, including zero arms.

Multiply~\eqref{eq:122} by~\eqref{eq:118} for \(m_2(z,y)\) and sum over \(z\in B_r\) and all \(y\). For the first term of~\eqref{eq:122}, the brackets containing \(F_0(y)\) cost at most \(C\ell (F_0*J_0)(u)\) by Cauchy--Schwarz in \(z\) and~\eqref{eq:121}.
For the remaining product \(F_0(z)F_0(z-y)\), put \(x=z-y\), extend \(z\) to the torus and sum it first.
The resulting bound is
\[
   C\sum_x F_0(x)F_0(x+u)(F_0*J_0)(x+u)
   \le C\|F_0\|_2\|F_0D_0\|_2=o(\ell).
\]
Here \(\|F_0\|_2^2\le C(n+t^4/V)=O(n)\) in dimension seven and \(O(\log n+t^4/V)=O(\log n)\) in dimension eight.
The little-oh holds at each fixed \(\eta\). For the second term of~\eqref{eq:122} change \(y\) to \(z-y\) and \(u\) to \(-u\), which preserves the bracket in~\eqref{eq:118}.
We obtain
\begin{equation}\label{eq:123}
   E_{\nu^T_{v,u}}N_r
   \ge [c_0-C\sqrt{D_0(u)}-C D_0(u)]\ell-o(\ell).
\end{equation}
Since \(t^3/V\to0\), this yields at least \(c_0\ell/2\) eventually for growing \(u\), and also for \(u=j e_1\) with a sufficiently large fixed \(j\) independent of \(\eta\).

\subsection{Reduction to unit displacements}\label{sec:lower-bound-3}

For the fixed \(j\) restrict~\eqref{eq:123} to \(2j<|z|\le r\), losing \(O_j(1)\). On each summand the two parallel segments \(0\) to \(j e_1\) and \(z\) to \(z+j e_1\) have initial vertices in the first cluster and final vertices in the second one.
Modify each in turn as in~\eqref{eq:8}.
Take the last vertex of the current first cluster on that segment, then the first subsequent vertex of the current second cluster.
Force every intervening edge except the final one.
The second cluster stays unchanged since no forced edge touches it.
The first increases and the two remain distinct.
Both resulting contacts have direction \(e_1\), with tails \(q_1e_1,z+q_2e_1\), \(0\le q_i<j\). The product of sizes can only increase.

For fixed segment choices the restricted pushforward before weighting has density at most \(p_*^{-2j}\). Translate the first new tail to zero.
At fixed choices \(z\mapsto z+(q_2-q_1)e_1\) is injective and has image in \(B_{2r}\). Sum the finitely many choices to get
\[
   E_{\nu^T_{v,j e_1}}N_r\le O_j(1)+C_j E_{\nu^T_{v,e_1}}N_{2r}.
\]
Thus the rightmost expectation is at least \(c_j\ell\) eventually, also for every unit direction by symmetry.
For either type of \(u\), the lower expectation, \eqref{eq:121}, and Cauchy--Schwarz on the set where \(N_{2r}\) exceeds half the lower expectation give~\eqref{eq:117}, since the total measure is at most one and \(H_{AB}(u)\ge N_{2r}\). The constants in~\eqref{eq:117} are uniform in the indicated sense.

\subsection{Changing density on the explored bonds}\label{sec:lower-bound-4}

We restrict the contact counts from above as well as below.
At \(q=p(v)\) let \(K_v=U_2\) be the periodized second convolution.
By~\eqref{eq:decay}, \eqref{eq:58}, and shell summation,
\[
   K_v(z)\le C\big(k_4(z)+v^2/V\big),\qquad
   \sum_z K_v(z)^2\le C(\Lambda+v^4/V)\le C'\Lambda.
\]
For any nonnegative \(g\) on the torus the two tree bounds with one free size mark in each distinct cluster give
\begin{equation}\label{eq:123a}
   \int\sum_{x\in A,\,y\in B}g(y-x)\,d\nu^T_{v,u}
   \le\sum_{x,y} K_v(x)K_v(y-u)g(y-x)
   \le C\Lambda\|g\|_1 .
\end{equation}
Indeed each rooted connection with a size mark costs at most \(v K_v\) by~\eqref{eq:5} and periodization, and the two witnesses are disjoint.
In the last step fix \(y-x\) and use Cauchy--Schwarz.
With \(g=\mathbf{1}_{\{u\}}\) this bounds the integral of \(H_{AB}(u)\). Also
\(\int(|A|+|B|)\,d\nu^T_{v,u}\le C v^2\) by~\eqref{eq:70} and exposure.
For the \(|A|\) contribution expose \(A\) first, use expected exterior size at most \(v\) and \(E_q|A|^2\le C v^3\), then reverse for \(|B|\).

Take \(C_0,C_1\) large enough, independently of \(\eta\), that by~\eqref{eq:117} and Markov's inequality
\[
   \begin{aligned}
   \mathcal{H}(A,B)&=\{A\ne B,\ |A|+|B|\le C_0 v^2,\,
                      b\ell\le H_{AB}(u)\le C_1\Lambda\},\\
   \nu^T_{v,u}(\mathcal{H})&\ge\delta/2 .
   \end{aligned}
\]
All these inequalities are imposed at one density.
We need a function of the two sets describing survival from \(p_-\) to \(p_+\). For deterministic disjoint sets \(A,B\) define \(\psi(A,B)\) by contracting the two sets separately.
Use independent exterior bonds at density \(p_+\) and independent bonds on their combined boundaries at density
\[
                      \alpha=(p_+-p_-)/(1-p_-)\le C_D/S .
\]
Keep parallel bonds separate and count a direct bond just once.
Let \(\psi(A,B)\) be the probability that the sets remain separate and that both terminal descendants have size at most \(C_2 v^2\), counting all original vertices.
Here \(C_2\ge C_0\) is a constant to be fixed.
In the subcritical case \(\psi=1\) on \(\mathcal{H}\). In the window this is the conditional probability of the indicated event given only the two components at \(p_-\), by Section~\ref{sec:propagation-2}.
At \(q\) we will integrate the same deterministic function of sets, without conditioning the process at \(q\) on any future information.

A simple path between the contracted sets either uses a direct edge, or uses two boundary bonds and an exterior path.
With \(\tau_+=\tau_{\mathbb{T},p_+}\), the probability of merger in this construction is at most
\[
   \alpha N_{AB}+\alpha^2\sum_{x\in A,y\in B}\sum_{e,e'}\tau_+(y+e'-x-e).
\]
In the second sum only actual exterior endpoints are needed, so extension to all directions bounds the cost, including exterior paths of length zero.
Apply~\eqref{eq:123a} with \(g\) the indicator of unit displacements and with translates of \(\tau_+\). Since \(\chi_{\mathbb{T}}(p_+)\le C_D S\) by~\eqref{eq:78a}, the integral of this probability against \(\nu^T_{v,u}\) is \(O_D(\Lambda/S)=o(1)\). On distinctness, the expected size of the first descendant with the indicator of distinctness inserted is at most
\[
   |A|(1+\Delta\alpha\chi_{\mathbb{T}}(p_+))\le C_D |A|
\]
by the exit argument of~\eqref{eq:descendants} with \(B\) deleted.
The same holds for \(B\). On \(\mathcal{H}\) the probability of excessive size on distinctness is therefore at most \(C_D C_0/C_2\). Choose \(C_2\) large enough to make this at most \(\delta/8\). Since the total tilted mass is at most one, eventually
\[
   \int \mathbf{1}_{\mathcal{H}}\psi(A,B)\,d\nu^T_{v,u}\ge\delta/4 .
\]
Now fix \(\eta\) small enough that
\begin{equation}\label{eq:123b}
                          c C_2^2 v^4/V\le b\ell/2 .
\end{equation}
In dimension seven \(v^4/(V\ell)=\eta^{7/2}\) eventually, and otherwise \(v^4/(V\ell)\le\eta^4\). The choice precedes the limit in \(n\).

Explore the clusters of \(0,u\) in a fixed deterministic order, never querying an edge twice and querying only edges incident to a discovered vertex.
Stop when both clusters are determined.
A terminal transcript with \(a\) open and \(m-a\) closed answers has probability \(z^a(1-z)^{m-a}\) under density \(z\), since each query uses a fresh bit.
Set
\[
   W=\frac{|A||B|}{v^2}\mathbf{1}_{\mathcal{H}(A,B)}\psi(A,B)
\]
on distinctness and zero otherwise.
This function of the transcript is the same at all densities.
Its support has \(m\le\Delta C_0 v^2\). Put \(p=p_-\), let \(L_{q,p}\) be the likelihood ratio of the transcript laws, and set
\[
   B_0=q^2/p+(1-q)^2/(1-p)=1+(p-q)^2/[p(1-p)],\qquad
   q'=\frac{q^2}{p B_0}\le q .
\]
The inequality follows by taking odds. Cauchy--Schwarz with weight \(W\) gives
\begin{equation}\label{eq:change-density}
   (\delta/4)^2\le (E_q W)^2
   \le E_p W\, E_p[W L_{q,p}^2]
   = E_p W\, E_{q'}[W B_0^m]
   \le C\,E_p W .
\end{equation}
Indeed the square of a transcript probability at \(q\) divided by its probability at \(p\) equals \(B_0^m(q')^a(1-q')^{m-a}\). Also \(p-q\le C_D/v\) by~\eqref{eq:10}, and \(p\) stays bounded away from zero and one, so \(B_0^m\) is bounded on the support.
Finally \(E_{q'}W\le1\) by exposure on distinctness and \(\chi_{\mathbb{T}}(q')\le\chi(q)=v\). The support restriction and the nonnegative weight suffice for the change of density.

\subsection{Second moment and persistence throughout the window}\label{sec:lower-bound-5}

At \(p_-\) give each ordered distinct component pair \(a,b'\) the weight
\[
   w_{ab'}=\frac{|a||b'|H_{ab'}(u)}{Vv^2}\mathbf{1}_{\mathcal{H}(a,b')},\qquad
   U=\sum_{a\ne b'} w_{ab'} .
\]
Write \(U'\) for the sum restricted to pairs whose descendants at \(p_+\) remain distinct and both have size at most \(C_2v^2\). The letter \(b'\) denotes a component, while \(b\) in~\eqref{eq:117} is a positive constant.
Translating the tail in each displacement count to zero and conditioning on the two component sets gives
\begin{equation}\label{eq:125}
                E U'= E_{p_-}W\ge c_3>0 .
\end{equation}
The conditioning here is performed separately for each pair. The law of the whole later partition conditional on the entire earlier one is unnecessary.

We claim \(E U^2\le C\) uniformly.
Put \(M=C_0 v^2\), which is at most \(S^2\) eventually.
For the size \(T\) of any rooted cluster at \(p_-\), including clusters in a deterministic induced subgraph, \eqref{eq:78} gives
\[
   E[T\mathbf{1}_{\{T\le M\}}]\le C v,\qquad
   E[T^3 \mathbf{1}_{\{T\le M\}}]\le C v^5 .
\]
Use \(E\min(T,M)\) for the first bound and multiply by \(M^2\) for the second.
Deletion decreases the capped size.
In any such graph the expected sum of the weights over its own ordered component pairs is bounded by \(C\). In fact expand the contacts over at most \(V\) tails.
For each tail expose the first cluster, then bound the truncated size at the other root in the remaining graph by the first estimate.
The two size costs are at most \(C v^2\) together, canceled by the normalization after summing the tails.
In particular \(E U\le C\).

Expand \(U^2\) according to the number of shared components.

\begin{itemize}

\item With no shared component expose the first two clusters.
In their fresh complement the expected sum for the second pair is at most \(C\) by the preceding estimate, so this part is at most \(C E U\).
\item With exactly one shared component, sum over two tails and fix which endpoint in each contact belongs to the common cluster.
For each of the four choices the two common endpoints can be parametrized by vertices \(x,y\), since either endpoint determines its tail.
Expose \(a=C(x)\), requiring \(y\in a\) and \(|a|\le M\). In the exterior the two other clusters are distinct.
Their two truncated sizes cost at most \(C v^2\) in expectation by successive exposure, with a zero contribution if a required root is absent.
Dropping the contact restrictions, this case costs at most
\[
   \frac{C v^2}{V^2v^4}\sum_{x,y}
          E[|C(x)|^2 \mathbf{1}_{\{y\in C(x),\,|C(x)|\le M\}}]
   \le C v^3/V .
\]
\item With two shared components the second pair is identical or reversed.
Each weight is bounded deterministically by \(C v^2\Lambda/V\) because of \emph{both} upper cutoffs in \(\mathcal{H}\). This part is at most \(2 C(v^2\Lambda/V)E U\).
\end{itemize}

We obtain
\begin{equation}\label{eq:126}
   E U^2\le C(1+v^3/V+v^2\Lambda/V)\le C' .
\end{equation}
Here \(v\le S\) and \(\Lambda=o(S)\). From~\eqref{eq:125} and \(0\le U'\le U\), Cauchy--Schwarz implies
\begin{equation}\label{eq:127}
   P\{U'\ge c_3/2\}\ge c_3^2/(4C').
\end{equation}

Fix any \(p\in\mathcal{J}\) on this event.
Every pair contributing to \(U'\) has distinct descendants \(A,B\) at \(p\), of sizes at most \(C_2v^2\). For any such descendant pair,
\[
   S Z_{AB}\ge H_{AB}(u)\ge b\ell,\qquad
   c S P_{AB}=c |A||B|/V\le b\ell/2
\]
by~\eqref{eq:123b}.
For bonds the first inequality retains just the direction \(e_1\). Hence \((Z_{AB}-cP_{AB})_+\ge Z_{AB}/2\) and it is also at least \(b\ell/(2S)\). Upon grouping by \(A,B\), each old contact belongs to a unique ordered pair of old components.
Thus
\[
   \sum_{(a,b')\mapsto(A,B)} |a||b'| H_{ab'}(u)
         \le |A||B|H_{AB}(u)\le |A||B| S Z_{AB}
\]
for the selected pairs. This also covers displacements of order two on the torus, since a contact is counted by its tail. Multiplying by the normalizations gives
\begin{equation}\label{eq:lower-bounds}
   B_1(p)\ge\frac{v^2}{2s^2} U',\qquad
   B_2(p)\ge \left(\frac S s\right)^4\frac{b\ell}{2S}
                    \frac{v^2}{2s^2} U'
            =\frac{b\ell}{4\Lambda}\,\xi\,\frac{v^2}{s^2}U'.
\end{equation}
For the second inequality use only the selected descendant pairs in the first bound.
The same \(U'\) works at every time.
Since \(v^2/s^2=\eta^2\beta\) and \(\ell/\Lambda\) is either \(1\) or \(\sqrt\eta\), \eqref{eq:127}--\eqref{eq:lower-bounds} prove~\eqref{eq:B1}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:entrance}] Suppose \(\xi\to0\) in the subcritical setting.
Corollary~\ref{cor:integral} and Proposition~\ref{prop:sufficiency} give both estimates in mean, hence in probability by Markov's inequality.
If \(\xi\) fails to tend to zero, restrict to a subsequence bounded below by a positive constant.
Equation~\eqref{eq:B1} rules out either convergence even in probability, since each absolute error dominates its positive part.
This gives both necessities separately.
In particular the first-moment obstruction in dimension eight follows from the mass retained in~\eqref{eq:123} and~\eqref{eq:change-density}.
\end{proof}

\medskip\noindent\textbf{The boundary in dimension eight.}\enspace
Take \(s=n^2(\log n)^{1/4}\). Then \(s^4/V=\log n\to\infty\), so the integrality argument of Proposition~\ref{prop:sufficiency} gives no obstruction.
Here \(\xi=\beta=1\), and~\eqref{eq:B1} gives, for each of the three arrays separately,
\[
  \liminf_{n\to\infty}
  P\left\{ \left(\frac{S}{s}\right)^2
     \sum_{A\ne B}P_{AB}|Z_{AB}-cP_{AB}|\ge c_*\right\}
     \ge \delta_*>0 .
\]
The logarithm in~\eqref{eq:E} thus remains necessary even for convergence in probability of the first absolute error.

\appendix
\section{Chains of distinct clusters}\label{sec:chains}

The same merger argument gives a differential hierarchy for a chain of distinct clusters.
We record it separately because it gives a fixed-order comparison with the expansion that deletes only the preceding cluster.

We return to the lattice notation \(s=\chi(p)\), \(t=-\Delta\log(1-p)\), \(u=\log s\). The derivative giving~\eqref{eq:6} has the following extension.
For \(j\ge0\), take a chain of \(j+1\) pairwise distinct clusters starting at 0.
A step from one cluster to the next uses an oriented nearest-neighbor bond of weight \(J\). Define the normalized endpoint transform \(M_j(k)\) by setting \(b_0=0,\ b_{i+1}=c_i+e_i\) for \(i<j\) and summing
\[
  \begin{aligned}
   M_j(k)={}&s^{-j-1}\sum_{c_0,\dots,c_j}\sum_{e_0,\dots,e_{j-1}}
    e^{ik\cdot c_j}\left(\prod_{i<j}J(e_i)\right)\\
   &\quad{}\times P_p\big(c_i\in C(b_i)\ (0\le i\le j),\ C(b_i)\text{ pairwise distinct}\big).
  \end{aligned}
\]
Here \(M_j(k)\) denotes a chain transform, distinct from the spatial moments in Section~\ref{sec:localization}.
Let \(E_j(k)\) be the same expression with the event indicator in the expectation multiplied by
\[
   \frac1s\sum_{0\le i<i'\le j}\sum_{v\in C(b_i),\ w\in C(b_{i'})}J(w-v).
\]
Thus \(M_0=h_s\), \(M_1(0)=R\), \(E_0=0\) and \(|M_j|\le1\) by BK. We have
\begin{equation}\label{eq:A1}
   R\partial_u M_j=(j+1)(M_{j+1}-R M_j)-E_j,\qquad
   |E_j|\le \binom{j+1}{2}G/s.
\end{equation}
Indeed an opening joining two clusters of a chain destroys its contribution.
In a chain in the merged state, look at the entrance and exit of the merged cluster, including the root and terminal mark for the end clusters.
If both sites were in one old cluster, its old term persists.
Otherwise the newly opened edge inserts a step of a longer chain in the old state.
Each longer chain contributes once per step, with its step weight equal to the rate.

For a destroyed chain and a specified extra contact between positions \(i<i'\), split the connections in those two clusters into three arms each.
This gives \(j+5\) factors of \(\tau\), of which \(i'-i+3\ge4\) are around the loop, with additional steps of law \(J\). A convolution of \(m\ge4\) such factors with any probability steps is bounded by \(s^{m-4}G\), since \(\|\tau^{*4}\|_\infty=G\). Summing the tree edges by their masses gives \(s^{j+1}G\) before division by \(s^{j+2}\). The same diagrams at the upper endpoint of a compact subcritical interval justify exhaustion as in Section~\ref{sec:preliminaries}.
Differentiating the normalization gives~\eqref{eq:A1}.

For \(h=h_s(k)>0\) use the formal series \(Z=\sum_{j\ge0}M_j z^j\), \(F=1/Z=\sum_{j\ge0}F_j z^j\), \(E=\sum_{j\ge0}E_j z^j\). Equation~\eqref{eq:A1} gives
\begin{equation}\label{eq:A2}
  \begin{aligned}
   R\partial_u Z&=(1-Rz)\partial_z Z-RZ-E,\\
   R\partial_u F_j&=(j+1)F_{j+1}-(j-1)RF_j+[z^j]EF^2 .
  \end{aligned}
\end{equation}
For every fixed \(j\) there is \(\beta_j>0\) such that uniformly on \(|k|\le s^{-1/4}\),
\begin{equation}\label{eq:A3}
   M_j(k)=R^j h^{j+1}+O_j(s^{-\beta_j}).
\end{equation}
To see this put \(U_j=R^j h^{j+1}\) and \(D_j=M_j-U_j\). By~\eqref{eq:30}, \eqref{eq:power-error}, \eqref{eq:power-saving} and Section~\ref{sec:amplitudes}, \(\partial_u h=h^2-h+O(s^{-b})\), \(\partial_u R=O(s^{-b})\), \(G/s=O(s^{-b})\) for some common \(b>0\). Therefore
\[
   \partial_u D_j=(j+1)D_{j+1}/R-(j+1)D_j+O_j(s^{-b}).
\]
All \(D_i\) at fixed order are uniformly Lipschitz in \(u\) by~\eqref{eq:A1} and the bounds on \(R,h\) and their derivatives.
Start with \(D_0=0\). If \(D_j=O_j(s^{-\beta_j})\), integrate over the last \(l=s^{-\beta_j/2}\) units of log susceptibility at the same frequency.
The frequency restriction persists backward.
Divide by \(l\) and replace \(D_{j+1}/R\) by its terminal value at cost \(O_j(l)\). This proves~\eqref{eq:A3} at order \(j+1\) with exponent \(\min(b,\beta_j/2)\).

In particular, on \(h_s(k)\ge\delta>0\), \eqref{eq:cutoff} and finite coefficient inversion give, for each fixed \(j\ge2\),
\begin{equation}\label{eq:A4}
   F_j=O_{j,\delta}(s^{-\gamma_j}),\qquad \gamma_j>0.
\end{equation}
Indeed the reciprocal of \(\sum U_jz^j\) is \(h^{-1}-Rz\), and each coefficient through order \(j\) depends Lipschitz continuously on the first \(j+1\) bounded coefficients with leading term at least \(\delta\). This estimate involves no interchange of an infinite series with the critical limit.

\subsection{Deletion of the preceding cluster}

The transform \(N_j\) below is the Fourier transform of the previous-cluster deletion coefficient in Blanc-Renaudie \cite[(1.4)]{BR}, normalized by \(s^{j+1}\Delta^j\). Here each step is averaged with \(J\). We compare this coefficient with the transform for pairwise distinct clusters.

Use the marked law of~\eqref{eq:phase} and independently choose a signed direction with law \(J\). In a sample \(A\), let \(X_A,e_A\) denote this mark and direction.
Here \(X_A\) is a lattice site.
We also use \(A\) for the root cluster of this sample.
Define
\[
   K(A,B)=e^{ik\cdot e_A}
   \mathbf{1}\{0\leftrightarrow X_B\text{ in sample }B
                           \text{ off } A-X_A-e_A\}.
\]
Write \(\phi(A)=e^{ik\cdot X_A}\). For independent samples \(A_0,\dots,A_j\) let
\[
   N_j=\mathbb E\left[\prod_{i=0}^j\phi(A_i)
                       \prod_{i=0}^{j-1} K(A_i,A_{i+1})\right].
\]
We claim the uniform comparison
\begin{equation}\label{eq:A5}
   N_0=M_0,\qquad N_1=M_1,\qquad
   |N_j-M_j|\le C(j+1)^2 G/s \quad(j\ge2).
\end{equation}
To prove this, work at fixed entrances and exits \(b_i,c_i\) with \(b_0=0,\ b_{i+1}=c_i+e_i\). Take independent configurations at each entrance and denote their unrestricted clusters there by \(A_i\), now in absolute coordinates.
Form \(B_i\) successively as the cluster at \(b_i\) off \(\bigcup_{q<i} B_q\), empty for deleted entrances.
Require \(c_i\in B_i\) for all \(i\). By successive exposure this gives the true distinct-chain integrand.
The comparison integrand requires \(c_i\) connected from \(b_i\) off \(A_{i-1}\) only (with \(A_{-1}\) empty).
Both imply every unrestricted internal connection.
Summing with \(J\) weights and dividing by \(s^{j+1}\) gives exactly the two transforms, with a terminal direction of total weight one.

If only the comparison succeeds, a connecting path avoiding \(A_{i-1}\) hits \(A_q\) for some \(q\le i-2\). At the hit use three arms in sample \(q\) to include that vertex, and split the path in \(i\) into two arms.
There are \(j+4\) factors \(\tau\), with \(i-q+2\ge4\) on the loop, so the normalized contribution for these indices is at most \(G/s\).

If only the true chain succeeds, a path realizing the true connection in sample \(i\) hits \(v\in A_{i-1}\setminus B_{i-1}\). In sample \(i-1\) choose a path realizing the true connection and attach \(v\) to it at \(w\) by a branch disjoint from this path.
That branch must hit a vertex \(z\in B_q\subset A_q\) for some \(q\le i-2\), since otherwise \(v\) would be in \(B_{i-1}\). Split the branch at \(z\), and in sample \(q\) use the three-arm bound for the connection including \(z\). Put \(a=w-z\). The route from \(z\) through the exit in \(q\) to \(w\) has two \(\tau\)'s in \(q\), one per intervening cluster and one in \(i-1\). The other route from \(w\) through the exit in \(i-1\) to \(v\) has two \(\tau\)'s and one \(J\). The branch gives \(\tau(w-z)\tau(v-z)\). Convolving in \(v\) gives the third factor in the sum below.
The unbranched portions before and after the loops carry \(q+1\) and \(j-i+1\) free factors of mass \(s\), respectively.
The bound is therefore
\[
  \begin{aligned}
   &s^{q+j-i+2}\sum_a\tau(a)
    (\tau^{*(i-q+1)}*J^{*(i-q-1)})(a)(\tau^{*3}*J)(a)\\
   &\qquad\le s^{q+j-i+2}T_c(0)\, s^{i-q-2} G=s^j T_c(0) G.
  \end{aligned}
\]
In the inequality we bounded \(\tau^{*3}*J\) by \(T_c(0)\) and convolved the other two factors at zero, using \(i-q+2\ge4\). All splittings use disjoint paths within each sample, so BK applies including zero-length pieces.
Summing over the pairs proves~\eqref{eq:A5}.

The comparison has a power error for each fixed order by~\eqref{eq:power-saving}. In particular~\eqref{eq:A3} also holds for \(N_j\).

\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\bibliographystyle{plain}
\bibliography{refs}
\end{document}